%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{prlblue}{HTML}{1F5AA6}
\definecolor{prlbluefill}{HTML}{DCEAF7}
\definecolor{prlpurple}{HTML}{5B3A82}
\definecolor{prlpurplefill}{HTML}{EEE7F5}
\definecolor{prlverm}{HTML}{D55E00}
\definecolor{prlslate}{HTML}{4A525D}

\newcommand{\papertitle}{Sufficient Conditions for a Two-Dimensional\\[0.14em]
  Metallic Optical Response at Imaginary Frequencies}
\newcommand{\pdfpapertitle}{Sufficient Conditions for a Two-Dimensional Metallic Optical Response at Imaginary Frequencies}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Sufficient conditions for a zero-temperature two-dimensional metallic optical response at imaginary frequencies in finite-range U(1) lattice systems},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{cylthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{cylrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{cylthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{cylrem}

\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.38\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{7.5mm}%
    \setlength{\rightmargin}{7.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.30\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ind}[1]{\mathbf 1_{#1}}

\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calH}{\mathcal H}
\newcommand{\calI}{\mathcal I}
\newcommand{\calM}{\mathcal M}
\newcommand{\calP}{\mathcal P}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{filtering}
\input{kernels}
\input{upper_window}
\input{transfer}
\input{obstruction}
\input{discussion}
\appendix
\input{verification}

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.0pt}{17.0pt}\selectfont\papertitle\par}
  \vspace{0.46\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We establish nonperturbative sufficient conditions that force a zero-temperature metallic optical response at imaginary frequencies in two dimensions, excluding both a nonzero Drude weight and an insulating quadratic suppression without assuming quasiparticles, a spectral gap, ground-state uniqueness, or any optical lower bound. Consider a finite-range, charge-conserving lattice interaction with integer on-site charges \(n_x\) on the infinite plane, having constant mean density \(\rho\) and a spacetime translation-invariant density correlator, approached by compatible periodic infinite cylinders of circumferences \(L_i \to \infty\) obeying \(L_{i+1} \le b L_i\) with state- and dynamics-preserving column shifts. First, a uniform low-energy projection bound \(\norm{P_{i,s}(n_x - \rho\,\Id)P_{i,s}} \le C s^2\) for the cylinder energy projections \(P_{i,s}\) onto \([0, s]\), holding below a fixed energy cutoff down to \(s = L_i^{-1}\) together with convergence of fixed local expectations, eliminates the Drude weight (\(\lim_{\nu \downarrow 0} F_\nu(u) = 0\)) and enforces a linear infrared upper bound \(F_\nu(u) \le B(u)\nu\) for each direction \(u\) on the full zero-momentum Peierls response \(F_\nu(u)\) (including the contact term), which coincides at every \(\nu > 0\) with the long-wavelength longitudinal limit. Second, if the cylinders also carry a uniform fractional-filling phase obstruction \(\abs{1 - \ee^{2\pi\ii \rho L_i}} \ge \eta > 0\), ensure along any subsequence that local measurement outcomes with vanishing plane probability also have vanishing cylinder probability on arbitrarily placed squares of side up to a fixed fraction of the circumference, and keep connected correlations of charge-neutral unitaries supported on bands wrapping the cylinder with their column translates uniformly below unity in magnitude at large circumferences for suitable fixed ratios of band width and separation to circumference, then the sum \(F_\nu(e_1) + F_\nu(e_2)\) along the coordinate axes cannot vanish faster than \(\nu\) as \(\nu \downarrow 0\): if \([F_\nu(e_1) + F_\nu(e_2)]/\nu \to 0\) along a sequence of inverse circumferences \(\nu = L_i^{-1}\), fluctuations of time-averaged, weighted excess charges on growing cylinder squares vanish, and comparing the fractional-filling phases across adjacent strip widths forces the resulting charge-neutral band unitaries to have asymptotically vanishing expectations and nearly maximal connected correlations with their translates. Consequently, \(0 < c_- \nu \le F_\nu(e_1) + F_\nu(e_2) \le c_+ \nu < \infty\) for all sufficiently small \(\nu > 0\), with the same two-sided linear scaling along each axis whenever \(F_\nu(e_1) = F_\nu(e_2)\) for all \(\nu > 0\). The main theorem and six companion results are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Nonperturbative constraints on zero-temperature quantum phases in two spatial dimensions traditionally move in two separate directions. Along one axis, the Lieb--Schultz--Mattis (LSM) theorem and its higher-dimensional extensions~\cite{Lieb1961,Oshikawa2000,Hastings2004,Nachtergaele2007} use \(U(1)\) charge integrality and translation symmetry to prove that fractional filling excludes a gapped unique ground state, leaving open symmetry breaking, topological degeneracy, superfluidity, and gapless metallic or critical phases. Along a second axis, motivated by universal resistance at the two-dimensional superconductor--insulator transition~\cite{Fisher1990,Cha1991}, proposals for zero-temperature Bose metals~\cite{Das1999,Phillips2003}, and low-temperature resistance saturation in anomalous metallic thin films~\cite{Ephron1996,Kapitulnik2019}, one characterizes a two-dimensional dissipative metal through the zero-momentum imaginary-frequency (Matsubara) Peierls response \(F_\nu(u)\) at \(\nu > 0\)~\cite{Kohn1964,Scalapino1993,Wallin1994}: a vanishing Drude weight \(D_u = \lim_{\nu \downarrow 0} F_\nu(u) = 0\) excludes a zero-frequency Drude component in the dynamical response (whereas the static transverse stiffness involves the opposite order of limits~\cite{Scalapino1993}), while a two-sided linear infrared envelope \(0 < a \le \tr F_\nu(0)/\nu \le b' < \infty\) rules out an insulating \(\mathcal{O}(\nu^2)\) response and matches a finite nonzero dissipative conductivity scale without invoking analytic continuation to real frequencies.

What structural conditions on a microscopic lattice system actually \emph{force} this metallic imaginary-frequency optical response without putting an optical lower bound in by hand? Hastings~\cite{Hastings2005} established conditions under which fractional filling in an insulator implies low-energy excitations and potential topological degeneracy; here we ask the complementary sufficiency question for a metallic dynamical response. Fractional filling alone cannot force such a response, because zero-temperature systems at fractional filling may break translation symmetry, form a superfluid with \(D_u > 0\), realize a topologically ordered insulator with long-range winding correlations, or even sit in a zero-current mixed ground state when the Hamiltonian vanishes. A rigorous sufficient criterion must therefore pair fractional filling with quantitative locality conditions that exclude a nonzero Drude response, insulating infrared trace scaling, and asymptotically perfect connected correlations of the specified neutral winding-band unitaries, while remaining weak enough to hold in gapless correlated metals where no spectral gap, quasiparticle description, or ground-state uniqueness is available.

In this paper, we formulate and prove such a sufficient criterion using the geometry of infinite cylinders \(\Z \times (\Z/L_i\Z)\) approaching the infinite plane \(\Z^2\). Infinite cylinders of growing circumference play a central role both in analytical flux-threading arguments~\cite{Oshikawa2000,Oshikawa2003} and in infinite-cylinder tensor-network studies resolving distinct flux sectors of correlated two-dimensional ground states~\cite{Cincio2013}. We show that four concrete hypotheses on the cylinder ground representations, together with spacetime translation invariance of the plane density correlator, force the full zero-temperature metallic optical signature in the plane: unconditional existence and equivalence of the uniform Peierls and longitudinal responses at every \(\nu > 0\), vanishing Drude weight in every real direction, and two-sided linear infrared bounds on the trace \(\tr F_\nu(0)\) at all sufficiently small \(\nu > 0\) (extending to both coordinate axes individually whenever the two axial responses coincide).

Figure~\ref{fig:overview} summarizes both the certified infrared optical envelope in the plane and the cylinder winding geometry that drives the lower bound.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Quantitative infrared trace envelope & first-upcrossing bridge
% Plot frame: x in [1.25, 7.95], y in [0.90, 5.55]
% Coordinates: X = log10(nu) in [-3, 0] -> x = 1.25 + 6.70*(X + 3)/3
%              Y = log10(tr F_nu) in [-3.5, 0.5] -> y = 0.90 + 4.65*(Y + 3.5)/4
% =========================================================================
\begin{scope}
  \clip (1.25,0.90) rectangle (7.95,5.55);
  \fill[white] (1.25,0.90) rectangle (7.95,5.55);

  % Certified metallic linear wedge a*nu <= tr F_nu(0) <= b'*nu for nu <= nu_0 = 0.35 (X = -0.456 -> x = 6.93)
  % Upper: b' = 1.8 (log10 = 0.255): X=-3 -> Y=-2.745 (y=1.78), X=-0.456 -> Y=-0.201 (y=4.74)
  % Interpolated floor: a = c_*/b = 0.273 (log10 = -0.564): X=-2.936 -> Y=-3.5 (x=1.39, y=0.90), X=-0.456 -> Y=-1.020 (y=3.78)
  \fill[prlbluefill]
    (1.25,1.78) -- (6.93,4.74) -- (6.93,3.78) -- (1.39,0.90) -- (1.25,0.90) -- cycle;
  \draw[prlblue,line width=1.1pt] (1.25,1.78) -- (6.93,4.74);
  \draw[prlblue,line width=1.1pt] (1.39,0.90) -- (6.93,3.78);
  \draw[prlslate,line width=0.55pt,densely dotted] (6.93,0.90) -- (6.93,4.74);

  % Excluded Drude / superfluid plateau (horizontal at Y = 0.08 -> y = 5.06)
  \draw[prlpurple,line width=0.95pt,densely dashed] (1.25,5.02) -- (6.93,5.02);
  % Excluded gapped insulator nu^2 scaling (slope 2: Y = 0.8 + 2X -> X=-2.15 -> x=3.15, y=0.90; X=-0.456 -> Y=-0.112 -> y=4.84)
  \draw[prlslate,line width=0.85pt,dash dot] (3.15,0.90) -- (6.93,4.84);

  % First-upcrossing staircase from cofinal points nu_i = 1/L_i (c_* = 0.60, ratio b = 2.2)
  % X_i = -2.74 (x=1.83, y=1.53), -2.40 (x=2.59, y=1.92), -2.06 (x=3.35, y=2.32),
  %       -1.72 (x=4.11, y=2.71), -1.38 (x=4.87, y=3.11), -1.04 (x=5.63, y=3.50), -0.70 (x=6.39, y=3.90)
  % Extends from left plot edge (step from X=-3.08 at y=1.13) to right cutoff nu_0 (x=6.93, y=3.90)
  \draw[prlverm,line width=0.95pt]
    (1.25,1.13) -- (1.83,1.13) -- (1.83,1.53) -- (2.59,1.53) -- (2.59,1.92) -- (3.35,1.92)
    -- (3.35,2.32) -- (4.11,2.32) -- (4.11,2.71) -- (4.87,2.71) -- (4.87,3.11) -- (5.63,3.11)
    -- (5.63,3.50) -- (6.39,3.50) -- (6.39,3.90) -- (6.93,3.90);
  \foreach \px/\py in {1.83/1.53, 2.59/1.92, 3.35/2.32, 4.11/2.71, 4.87/3.11, 5.63/3.50, 6.39/3.90} {
    \fill[prlverm] (\px,\py) circle (1.65pt);
  }

  % Concise annotations inside plot (well separated from (a), axes, and nu_0 line)
  \node[anchor=east,font=\scriptsize,text=prlpurple] at (6.80,5.24) {Drude plateau (\(D_u > 0\))};
  \node[anchor=west,font=\scriptsize,text=prlblue] at (1.52,3.45) {\(a\nu \le \tr F_\nu(0) \le b'\nu\)};
  \node[anchor=west,font=\scriptsize,text=prlslate] at (7.02,1.18) {\(\nu_0\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate] at (3.32,1.12) {Insulator (\(\propto \nu^2\))};

  % Borderless inline legend cleanly to the left of nu_0 = 6.93
  \draw[prlblue,line width=1.1pt] (4.16,2.14) -- (4.58,2.14);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlblue,inner sep=0pt]
    at (4.66,2.14) {Certified envelope};
  \draw[prlverm,line width=0.95pt] (4.16,1.82) -- (4.58,1.82);
  \fill[prlverm] (4.37,1.82) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlverm,inner sep=0pt]
    at (4.66,1.82) {\(\nu_i = L_i^{-1}\) bridge};
  \draw[prlslate,dash dot,line width=0.85pt] (4.16,1.50) -- (4.58,1.50);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate,inner sep=0pt]
    at (4.66,1.50) {Quadratic \(\nu^2\)};
\end{scope}

% 4-sided 0.7pt black frame with inward ticks on all 4 sides
\draw[black,line width=0.7pt] (1.25,0.90) rectangle (7.95,5.55);
\foreach \tx/\tl in {1.25/-3, 3.48/-2, 5.72/-1, 7.95/0} {
  \draw[black,line width=0.55pt] (\tx,0.90) -- (\tx,1.03);
  \draw[black,line width=0.55pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.90) {\(10^{\tl}\)};
}
\foreach \tx in {2.37,4.60,6.83} {
  \draw[black,line width=0.4pt] (\tx,0.90) -- (\tx,0.98);
  \draw[black,line width=0.4pt] (\tx,5.55) -- (\tx,5.47);
}
\foreach \ty/\tl in {1.48/-3, 2.64/-2, 3.81/-1, 4.97/0} {
  \draw[black,line width=0.55pt] (1.25,\ty) -- (1.38,\ty);
  \draw[black,line width=0.55pt] (7.95,\ty) -- (7.82,\ty);
  \node[left=2pt,font=\scriptsize] at (1.25,\ty) {\(10^{\tl}\)};
}
\foreach \ty in {0.90,2.06,3.22,4.39,5.55} {
  \draw[black,line width=0.4pt] (1.25,\ty) -- (1.33,\ty);
  \draw[black,line width=0.4pt] (7.95,\ty) -- (7.87,\ty);
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.31,5.51) {(a)};
\node[font=\footnotesize] at (4.60,0.28) {Imaginary frequency \(\nu\)};
\node[rotate=90,font=\footnotesize] at (0.14,3.22) {Trace response \(\tr F_\nu(0)\)};

% =========================================================================
% PANEL (b): Frameless pure-white cylinder winding geometry (APS Style C2)
% Area: x in [8.55, 15.65], y in [0.55, 5.55] (NO outer box)
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.45,5.51) {(b)};

\begin{scope}[shift={(8.65,1.05)}]
  % Cylinder top and bottom edges (infinite axis along j)
  \draw[prlslate,line width=0.8pt] (0.35,3.15) -- (6.05,3.15);
  \draw[prlslate,line width=0.8pt] (0.35,1.25) -- (6.05,1.25);
  % Left and right elliptical ends (subtle)
  \draw[prlslate!70,line width=0.65pt] (0.35,2.20) ellipse (0.19 and 0.95);
  \draw[prlslate!70,line width=0.65pt] (6.05,3.15) arc (90:-90:0.19 and 0.95);
  \draw[prlslate!45,line width=0.55pt,densely dashed] (6.05,3.15) arc (90:270:0.19 and 0.95);

  % First winding band |j| <= b0 (pale blue)
  \fill[prlbluefill] (1.10,1.25) rectangle (2.10,3.15);
  \draw[prlblue,line width=0.85pt] (1.10,1.25) -- (1.10,3.15);
  \draw[prlblue,line width=0.85pt] (2.10,1.25) -- (2.10,3.15);
  \draw[prlblue,line width=0.6pt,densely dotted] (1.60,1.25) -- (1.60,3.15);

  % Second translated winding band |j - m| <= b0 (pale plum)
  \fill[prlpurplefill] (4.05,1.25) rectangle (5.05,3.15);
  \draw[prlpurple,line width=0.85pt] (4.05,1.25) -- (4.05,3.15);
  \draw[prlpurple,line width=0.85pt] (5.05,1.25) -- (5.05,3.15);
  \draw[prlpurple,line width=0.6pt,densely dotted] (4.55,1.25) -- (4.55,3.15);
  % Adjacent cut m+1 (vermilion dashed line)
  \draw[prlverm,line width=0.85pt,densely dashed] (4.80,1.25) -- (4.80,3.15);

  % Movable square window B_{2r}(x) inside strip (vermilion outline)
  \draw[prlverm,line width=0.9pt,fill=white,fill opacity=0.72] (2.72,1.90) rectangle (3.36,2.54);
  \fill[prlverm] (3.04,2.22) circle (1.2pt);
  \node[font=\fontsize{6.2pt}{7.0pt}\selectfont,text=prlverm] at (3.04,1.62) {\(B_{2r}(x)\)};

  % Circumference arrow L cleanly inside space between left end and first band
  \draw[prlslate,line width=0.65pt,<->] (0.76,1.30) -- (0.76,3.10);
  \node[font=\scriptsize,text=prlslate,fill=white,inner sep=1.2pt] at (0.76,2.20) {\(L\)};

  % Band labels above cylinder
  \node[font=\scriptsize,text=prlblue] at (1.60,3.52) {\(U = \ee^{2\pi\ii(Q_{b_0}+B)}\)};
  \node[font=\scriptsize,text=prlpurple] at (4.55,3.52) {\(V_m = S_m U\)};
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlblue] at (1.60,0.92) {\(\abs{j}\le b_0\)};
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlpurple] at (4.55,0.92) {\(\abs{j-m}\le b_0\)};

  % Separation dimension arrow m = floor(a L) > 2 b0 + 2 R
  \draw[prlslate,line width=0.7pt,<->] (1.60,0.44) -- (4.55,0.44);
  \node[font=\scriptsize,text=prlslate,fill=white,inner sep=1.5pt] at (3.08,0.44) {\(m = \lfloor a L \rfloor\)};

  % Two-width phase relation below (compact two-line layout)
  \node[anchor=west,font=\fontsize{6.4pt}{7.6pt}\selectfont,text=prlslate,align=left] at (0.35,-0.32)
    {Adjacent widths \(m,\, m+1\):\; \(V_n^*\Omega_L \approx z^n U^*\Omega_L\)\\
     \(z = \ee^{2\pi\ii\rho L}\), \quad \(\abs{1 - z} \ge \eta\)};
\end{scope}
\end{tikzpicture}
\caption{Certified infrared optical envelope and cylinder winding geometry.
\textbf{(a)}~Log-log illustration of the two-sided metallic trace envelope \(a \nu \le \tr F_\nu(0) \le b' \nu\) for \(0 < \nu \le \nu_0\) (pale blue wedge; illustrative parameters \(c_* = 0.60\), ratio bound \(b = 2.2\), \(a = c_*/b\), \(b' = 1.8\), \(\nu_0 = 0.35\)). Unproved exterior regions are left white. Theorem~\ref{thm:main} rules out both a nonzero Drude plateau \(D_u > 0\) (plum dashed line) and an insulating \(\mathcal{O}(\nu^2)\) decay (slate dash-dotted line). The cofinal lower bound \(\tr F_{1/L_i}(0) \ge c_*/L_i\) at discrete samples \(\nu_i = L_i^{-1}\) (vermilion dots) extends across every inter-circumference gap \([L_i^{-1}, L_{i-1}^{-1}]\) by frequency monotonicity and first upcrossing (vermilion staircase), yielding the continuous lower envelope \(a \nu\).
\textbf{(b)}~Infinite cylinder \(\Z \times (\Z/L\Z)\) of circumference \(L\). Along any cofinal sequence with \(I(L_i) = L_i \tr F_{1/L_i}(0) \to 0\), localization to \(B_{4r+R}(x)\) and one-sided contiguity transfer the corresponding bounded rotation measurement effects for movable squares \(B_{2r}(x)\) (vermilion) to the cylinders; circumferential averaging and a single separation-independent band correction \(B\) then produce neutral winding unitaries \(U\) in \(\abs{j} \le b_0\) (pale blue) and \(V_n = S_n U\) at adjacent separations \(n = m, m + 1\) (pale plum / vermilion dashed) whose phase shift \(z = \ee^{2\pi\ii\rho L}\) forces \(\abs{\omega_L(U)} \to 0\) and \(\abs{\omega_L(U V_m^*) - \omega_L(U)\omega_L(V_m^*)} \to 1\), contradicting Hypothesis~\textup{(H4)}.}
\label{fig:overview}
\end{figure}

\subsection{Microscopic framework}\label{subsec:setup}

Throughout this paper, we set the lattice spacing, elementary charge unit, and \(\hbar\) to \(1\). We equip the square lattice \(\Z^2\) with the maximum norm
\begin{equation}\label{eq:dist}
  d_\infty(x, y) = \max\bigl(\abs{x_1 - y_1},\; \abs{x_2 - y_2}\bigr)
  \qquad (x, y \in \Z^2),
\end{equation}
and write \(I_r(j) = \{k \in \Z : \abs{k - j} \le r\}\) for a column interval, \(B_r(x) = I_r(x_1) \times I_r(x_2)\) for the closed lattice square of radius \(r \in \Nat\) centered at \(x\), and \(D_n = B_n(0)\) (so \(\abs{D_n} = (2n + 1)^2\)). Real directions \(u = (u_1, u_2) \in \R^2\) pair with lattice sites via \(u \cdot x = u_1 x_1 + u_2 x_2\), with coordinate axes \(e_1 = (1, 0)\) and \(e_2 = (0, 1)\). For any complex Hilbert space \(\calH\), let \(\calB(\calH)\) denote the \(C^*\)-algebra of bounded linear operators on \(\calH\), with commutator \([X, Y] = X Y - Y X\) and exponential rotation \(\mathrm{rot}(X, t) = \ee^{\ii t X}\) for \(X \in \calB(\calH)\) and \(t \in \R\).

To avoid assuming bounded global Hamiltonians, finite-dimensional global spaces, or a particular GNS construction, we represent each infinite quantum system directly through a unital \(*\)-representation of the bounded Borel functions on the nonnegative energy axis.

\needspace{7\baselineskip}
\begin{definition}[Ground-state energy representation]\label{def:energy}
A \emph{ground-state energy representation} on a complex Hilbert space \(\calH\) consists of a unit vector \(\Omega \in \calH\) (\(\norm{\Omega} = 1\)) and a map \(f \mapsto q(f) \in \calB(\calH)\) defined on all Borel-measurable functions \(f : \R \to \C\) that are bounded on \([0, \infty)\), satisfying the unital \(*\)-representation laws on \([0, \infty)\):
\begin{enumerate}
  \item \(q(f) = q(g)\) whenever \(f(E) = g(E)\) for all \(E \ge 0\);
  \item \(q(c) = c\,\Id\), \(q(f + g) = q(f) + q(g)\), \(q(f g) = q(f) q(g)\), and \(q(\overline{f}) = q(f)^*\);
  \item \(q(f)\Omega = f(0)\Omega\) for every admissible \(f\);
  \item \(\lim_{s \to \infty} q(\ind{(-\infty, s]}) v = v\) in norm for every \(v \in \calH\).
\end{enumerate}
We write \(P_s = q(\ind{(-\infty, s]})\) for the energy-cutoff projections of the given functional calculus (with \(P_s = 0\) for \(s < 0\); when the calculus is a normal Borel functional calculus of a nonnegative self-adjoint generator \(K\), these coincide with the spectral projections \(\ind{[0, s]}(K)\) and in particular \(P_0 = \ind{\{0\}}(K)\)), \(U(t) = q(E \mapsto \ee^{\ii t E})\) for the unitary time group, \(\tau_t(X) = U(t) X U(t)^*\) for the Heisenberg dynamics, and \(\omega(X) = \ip{\Omega}{X\Omega}\) for the ground-state expectation.
\end{definition}

Notice that property~(4) imposes no rate of spectral exhaustion, countable-additive normality of \(q\) is not assumed beyond strong exhaustion at infinity, and property~(3) permits arbitrary zero-energy degeneracy: \(P_0 \calH\) need not be one-dimensional.

To treat the infinite plane \(\Z^2\) and infinite cylinders \(\Z \times (\Z/L\Z)\) in one notation, let \(L \in \Nat\) with \(L = 0\) denoting the plane and \(L > 0\) denoting a cylinder of circumference \(L\) lifted to coordinates \((j, y) \in \Z^2\) (periodicity modulo \(L\) in \(y\) is imposed separately in the cylindrical wrap structure below). A radius \(r \in \Nat\) is \emph{cuttable} at circumference \(L\) if \(L = 0\) or \(2 r < L\). Given site charge operators \(n_x \in \calB(\calH)\) and anchored interaction terms \(h_z \in \calB(\calH)\) of range \(R \in \Nat\), define for any subset \(S \subseteq \Z^2\) the unital algebraic \(*\)-subalgebra
\begin{equation}\label{eq:patch}
  \calA(S) = \operatorname{alg}_\C^*\bigl(\Id,\; \{n_x : x \in S\},\; \{h_z : B_R(z) \subseteq S\}\bigr) \subseteq \calB(\calH),
\end{equation}
generated algebraically by the identity, the charges inside \(S\), and the interaction terms whose entire range box \(B_R(z)\) lies inside \(S\) (terms crossing the boundary of \(S\) are excluded, and no norm closure is taken). Set \(\calA_{x, r} = \calA(B_r(x))\) and \(H_{x, r} = \sum_{z \in B_r(x)} h_z\).

\begin{definition}[Local charge-conserving lattice system]\label{def:sheet}
A \emph{local lattice system} of circumference \(L \in \Nat\), range \(R \in \Nat\), and bound \(J \ge 1\) consists of a ground-state energy representation \((\calH, \Omega, q)\) together with families \(\{n_x\}_{x \in \Z^2}\) and \(\{h_z\}_{z \in \Z^2}\) in \(\calB(\calH)\) such that:
\begin{enumerate}
  \item \(n_x^* = n_x\), \(h_z^* = h_z\), \(\norm{n_x} \le J\), and \(\norm{h_z} \le J\) for all \(x, z \in \Z^2\);
  \item \(\ee^{2\pi\ii n_x} = \Id\) and \([n_x, n_y] = 0\) for all \(x, y \in \Z^2\);
  \item \([h_z, n_y] = 0\) whenever \(d_\infty(z, y) > R\) and either \(d_\infty(z, y)\) is cuttable or \(\abs{z_1 - y_1} > R\);
  \item \([h_z, h_w] = 0\) whenever \(d_\infty(z, w) > 2 R\) and either \(d_\infty(z, w)\) is cuttable or \(\abs{z_1 - w_1} > 2 R\);
  \item \([h_z, \sum_{x \in B_R(z)} n_x] = 0\) for every anchor \(z \in \Z^2\);
  \item \(\dim_\C \calA(S) < \infty\) for every finite set \(S \subset \Z^2\);
  \item for every \(x \in \Z^2\), every \(r \in \Nat\) with \(r + R\) cuttable, and every \(X \in \calA_{x, r}\), the map \(t \mapsto \tau_t(X)\) is norm-differentiable at \(t = 0\) with
  \begin{equation}\label{eq:heisenberg}
    \left.\frac{\dd}{\dd t} \tau_t(X)\right|_{t = 0} = \bigl[\ii H_{x, r + R},\; X\bigr].
  \end{equation}
\end{enumerate}
\end{definition}

Grouping finitely many local interaction terms per unit cell at a common anchor fits Definition~\ref{def:sheet}, and neutral auxiliary degrees of freedom are automatically allowed because \(\calA(S)\) is generated by \(\{n_x, h_z\}\) rather than requiring a specific tensor-product basis.

For a cylinder (\(L > 0\)), define the column charge sum, column interaction sum, and winding-band algebra
\begin{equation}\label{eq:cylinder-bands}
  N_j = \sum_{y = 0}^{L - 1} n_{(j, y)}, \qquad
  H_j = \sum_{y = 0}^{L - 1} h_{(j, y)}, \qquad
  \calA_{\mathrm{band}}(j, r) = \calA\bigl(\{x \in \Z^2 : x_1 \in I_r(j)\}\bigr).
\end{equation}
A \emph{cylindrical wrap structure} on a system with \(L > 0\) consists of periodicity \(n_{(j, y + L)} = n_{(j, y)}\) and \(h_{(j, y + L)} = h_{(j, y)}\) for all \(j, y \in \Z\), the even-circumference antipodal commutation endpoint \([h_x, n_y] = 0\) whenever \(d_\infty(x, y) > R\) and \(2 d_\infty(x, y) = L\), and a family of \(*\)-automorphisms \(\{S_m\}_{m \in \Nat}\) of \(\calB(\calH)\) satisfying for all \(m \in \Nat\), \(j \in \Z\), \(r \in \Nat\), \(t \in \R\), and \(X \in \calB(\calH)\):
\begin{equation}\label{eq:wrap-cov}
\begin{aligned}
  S_m(N_j) &= N_{j + m}, & S_m(H_j) &= H_{j + m}, &
  S_m\bigl(\calA_{\mathrm{band}}(j, r)\bigr) &\subseteq \calA_{\mathrm{band}}(j + m, r), \\
  \omega_L\bigl(S_m(X)\bigr) &= \omega_L(X), &
  S_m\bigl(\tau_t(X)\bigr) &= \tau_t\bigl(S_m(X)\bigr).
\end{aligned}
\end{equation}
Notice that \(S_m\) is not assumed to commute with circular translations (permutations or reflections within columns, such as magnetic or glide translations, are allowed), nor is a group law \(S_{m + n} = S_m \circ S_n\) assumed.

A \emph{plane--cylinder system} consists of common parameters \(R \in \Nat\), \(J \ge 1\), \(\rho \in \R\), a plane system (\(L = 0\)) on a Hilbert space \(\calH\) with expectation \(\omega\), a sequence of positive circumferences \(L_i \in \Nat_{>0}\) with \(L_i \to \infty\) and bounded consecutive ratios
\begin{equation}\label{eq:ratios}
  L_{i + 1} \le b L_i \qquad (\forall i \in \Nat)
\end{equation}
for some constant \(b \ge 1\) (monotonicity of \(\{L_i\}\) is not required), a cylinder system with wrap structure at each \(L_i\) on its own Hilbert space \(\calH_i\) with expectation \(\omega_{L_i}\) and energy-cutoff projections \(P_{L_i, s}\), and for every \(i, x, r\) with \(2 r < L_i\) a unital \(*\)-homomorphism \(\iota_{i, x, r} : \calA_{x, r} \to \calB(\calH_i)\) sending \(n_y \mapsto n_y^{(i)}\) for all \(y \in B_r(x)\) and \(h_z \mapsto h_z^{(i)}\) whenever \(B_R(z) \subseteq B_r(x)\). The Hilbert spaces \(\calH\) and \(\calH_i\) need not be isomorphic, and \(\iota_{i, x, r}\) need not be injective; local gauge changes may be absorbed into \(\iota_{i, x, r}\).

\subsection{Optical observables}\label{subsec:observables}

In the plane, define the centered density operator and vector \(d_x(\rho) = n_x - \rho\,\Id\) and \(v_x = (n_x - \rho)\Omega\). We say that the plane density correlator is \emph{spacetime translation-invariant} if
\begin{equation}\label{eq:uniform}
  \ip{v_x}{U(t) v_y} = \ip{v_0}{U(t) v_{y - x}}
  \qquad (\forall x, y \in \Z^2,\; \forall t \in \R).
\end{equation}
Importantly, \eqref{eq:uniform} imposes no separate translation invariance on current--current correlations and no time-reversal symmetry.

For a real direction \(u \in \R^2\) and positive imaginary frequency \(\nu > 0\), write \(d_x = u \cdot x\) and introduce the two spectral multipliers on \([0, \infty)\)
\begin{equation}\label{eq:multipliers}
  G_\nu(E) = \frac{2 E}{E^2 + \nu^2}, \qquad
  W_T(E) = \frac{2 E}{1 + (T E)^2}, \qquad
  W_{\nu^{-1}}(E) = \nu^2 G_\nu(E).
\end{equation}
We define three optical quantities in the plane. First, the \emph{density-moment response} is
\begin{equation}\label{eq:F-def}
  F_\nu(u) = -\frac{1}{2} \sum_{x \in \Z^2} (u \cdot x)^2 D_{W_{1/\nu}}(x),
  \qquad
  D_f(x) = \RePart \ip{v_0}{q(f) v_x}.
\end{equation}
Second, for any real profile \(f : \Z^2 \to \R\), restricted to \(D_n\) in the following sums, put \(Q_n(f) = \sum_{x \in D_n} f_x n_x\), current \(J_n(f) = [H_{0, n + R}, -\ii Q_n(f)]\), and contact term \(T_n(f) = [\ii Q_n(f), J_n(f)]\), and form the finite-volume Kubo test~\cite{Kubo1957} and longitudinal probe at \(p \ne 0\):
\begin{align}
  \mathcal{K}_\nu(n, f) &= \RePart \omega\bigl(T_n(f)\bigr) - \RePart \ip{J_n(f)\Omega}{q(G_\nu) J_n(f)\Omega}, \label{eq:kubo-def} \\
  \mathcal{L}_n(\nu, u, p) &= \frac{\mathcal{K}_\nu\bigl(n, x \mapsto \cos(p d_x)\bigr) + \mathcal{K}_\nu\bigl(n, x \mapsto \sin(p d_x)\bigr)}{\abs{D_n}\, p^2}. \label{eq:probe-def}
\end{align}
Third, driven directly at zero momentum by a uniform Peierls field along \(u\), define at each anchor \(z \in \Z^2\) the local dipole, local current, and local contact operator
\begin{equation}\label{eq:peierls-ops}
  P_z(u) = \sum_{x \in B_R(z)} (d_x - d_z) n_x, \qquad
  J_z(u) = \bigl[h_z, -\ii P_z(u)\bigr], \qquad
  T_z(u) = \bigl[\ii P_z(u), J_z(u)\bigr],
\end{equation}
and the per-area uniform Peierls test on \(D_n\) (with \(J_{D_n}(u) = \sum_{z \in D_n} J_z(u)\)):
\begin{equation}\label{eq:peierls-def}
  \calP_n(\nu, u) = \frac{1}{\abs{D_n}}\Biggl(
    \sum_{z \in D_n} \RePart \omega\bigl(T_z(u)\bigr)
    - \RePart \ip{J_{D_n}(u)\Omega}{q(G_\nu) J_{D_n}(u)\Omega}
  \Biggr).
\end{equation}
Write \(\tr F_\nu(0) = F_\nu(e_1) + F_\nu(e_2)\) for the trace of the symmetric zero-momentum response tensor at imaginary frequency \(\nu > 0\). Charge stiffness can also be probed through the ground-state energy curvature under a boundary phase twist~\cite{Kohn1964,ShastrySutherland1990}, while optical \(f\)-sum rules constrain the total integrated spectral weight and Kohn formulas isolate the zero-frequency Drude weight~\cite{WatanabeOshikawa2020}; here we work directly with the full imaginary-frequency Peierls response~\eqref{eq:peierls-def} (including the contact term) at \(\nu > 0\).

We also introduce the compact six-fold time average that serves as our central analytical tool. Put \(\alpha = \ee^{-1}\), \(m_0 = 1 - \ee^{-1}\), and for any continuous operator trajectory \(f : \R \to \calB(\calH)\) and \(T \in \R\), define
\begin{equation}\label{eq:damp-roll}
  \beta_T(f) = \frac{1}{1 - \ee^{-1}} \int_0^1 \ee^{-s} f(s T)\,\dd s,
  \qquad
  \calB_T(X) = \beta_T^6\bigl(t \mapsto \tau_t(X)\bigr)(0),
\end{equation}
where \(\beta_T^0(f) = f\) and \((\beta_T^{k + 1} f)(t) = \beta_T(s \mapsto (\beta_T^k f)(t + s))\). For \(T > 0\), the iterated weight is supported on \([0, 6 T]\) and strictly positive on \((0, 6 T)\), and its Fourier transform never vanishes on the real line. Time-filtered local operators also play a central role in quasiadiabatic continuation~\cite{HastingsWen2005} and rigorous spectral flow along gapped paths~\cite{Bachmann2012}; unlike those constructions, the compact average~\eqref{eq:damp-roll} acts at a single fixed Hamiltonian and requires no spectral gap.

\subsection{Cylinder hypotheses}\label{subsec:hypotheses}

Our four cylinder hypotheses for a plane--cylinder system are as follows.

\begin{definition}[Cylinder hypotheses \textup{(H1)--(H4)}]\label{def:hypotheses}
A plane--cylinder system satisfies the \emph{low-energy control condition} \textup{(H2)} if:
\begin{itemize}
  \item[\textbf{(H2)}] \emph{Low-energy density compression and local convergence:} there exist \(s_0 > 0\) and \(C \ge 0\) such that for every \(i \in \Nat\), every site \(x \in \Z^2\), and every \(s \in [L_i^{-1}, s_0]\),
  \begin{equation}\label{eq:H2}
    \bigl\lVert P_{L_i, s}\bigl(n_x^{(i)} - \rho\,\Id\bigr) P_{L_i, s} \bigr\rVert \le C s^2,
  \end{equation}
  and for every fixed \(x \in \Z^2\), \(r \in \Nat\), and \(X \in \calA_{x, r}\), \(\omega_{L_i}(\iota_{i, x, r}(X)) \to \omega(X)\) as \(i \to \infty\).
\end{itemize}
It satisfies the \emph{full cylinder sufficiency hypotheses} \textup{(H1)--(H4)} if in addition the plane satisfies~\eqref{eq:uniform} and \(\omega(n_x) = \rho\) for all \(x \in \Z^2\), and:
\begin{itemize}
  \item[\textbf{(H1)}] \emph{Fractional filling per column:} there exists \(\eta > 0\) such that for every \(i \in \Nat\),
  \begin{equation}\label{eq:H1}
    \bigl\lvert 1 - \ee^{2\pi\ii \rho L_i} \bigr\rvert \ge \eta.
  \end{equation}
  \item[\textbf{(H3)}] \emph{One-sided contiguity on movable squares:} there exists \(\delta > 0\) such that for every strictly increasing subsequence \(\sigma : \Nat \to \Nat\) and every sequence of self-adjoint effects \(E_n \in \calA_{x_n, r_n}\) satisfying \(2 r_n + 1 \le \delta L_{\sigma(n)}\), \(2 r_n < L_{\sigma(n)}\), and \(0 \le \RePart\ip{v}{E_n v} \le \norm{v}^2\) for all \(v \in \calH\),
  \begin{equation}\label{eq:H3}
    \lim_{n \to \infty} \RePart \omega(E_n) = 0
    \implies
    \lim_{n \to \infty} \RePart \omega_{L_{\sigma(n)}}\bigl(\iota_{\sigma(n), x_n, r_n}(E_n)\bigr) = 0.
  \end{equation}
  \item[\textbf{(H4)}] \emph{Non-maximal winding-band correlations:} there exist \(d > 0\) and \(a > 4 d\) such that, setting \(b_i = \lfloor d L_i \rfloor\), \(m_i = \lfloor a L_i \rfloor\), and band charge \(Q_{\mathrm{band}, i} = \sum_{j \in I_{b_i}(0)} N_j^{(i)}\),
  \begin{equation}\label{eq:H4}
    \limsup_{i \to \infty}
    \sup_{U \in \mathcal{U}_i}
    \bigl\lvert \omega_{L_i}\bigl(U S_{m_i}(U)^*\bigr) - \omega_{L_i}(U)\omega_{L_i}\bigl(S_{m_i}(U)^*\bigr) \bigr\rvert < 1,
  \end{equation}
  where \(\mathcal{U}_i\) is the set of unitary operators \(U \in \calA_{\mathrm{band}}^{(i)}(0, b_i)\) commuting with \(Q_{\mathrm{band}, i}\).
\end{itemize}
\end{definition}

Note that the uniform plane expectation \(\omega(n_x) = \rho\) is stated explicitly for clarity, even though the full condition~\textup{(H2)} (including convergence of fixed local expectations) already implies \(P_0 v_x = 0\) (Theorem~\ref{thm:density-transfer}) and hence \(\omega(n_x - \rho) = \ip{\Omega}{P_0 v_x} = 0\). Similarly, once \(2 R < L_i\), termwise charge conservation guarantees that every operator in \(\calA_{\mathrm{band}}^{(i)}(0, b_i)\) commutes automatically with \(Q_{\mathrm{band}, i}\) (Section~\ref{subsec:factorization}). In~\eqref{eq:H4}, the supremum over \(U\) is taken at each circumference before the \(\limsup\), and no separate correlation bound at displacement \(m_i + 1\) is assumed.

\needspace{10\baselineskip}
\subsection{Main theorems}\label{subsec:main}

We now state our principal sufficiency theorem together with the four self-contained structural theorems that isolate each major ingredient.

\begin{theorem}[Metallic optical response at imaginary frequencies]\label{thm:main}
Consider a plane--cylinder system satisfying the full cylinder hypotheses \textup{(H1)--(H4)} of Definition~\ref{def:hypotheses}. Then in the infinite plane:
\begin{enumerate}
  \item \emph{Zero-momentum and longitudinal equivalence:} For every \(\nu > 0\) and every direction \(u \in \R^2\), the uniform Peierls limit exists and equals the density moment, \(\lim_{n \to \infty} \calP_n(\nu, u) = F_\nu(u)\). Moreover, for each \(p \ne 0\) the bulk limit \(B(\nu, u, p) = \lim_{n \to \infty} \mathcal{L}_n(\nu, u, p)\) exists, and \(\lim_{p \to 0} B(\nu, u, p) = F_\nu(u)\).
  \item \emph{Vanishing Drude weight:} For every real direction \(u \in \R^2\),
  \begin{equation}\label{eq:drude-zero}
    D_u := \lim_{\nu \downarrow 0} F_\nu(u) = 0.
  \end{equation}
  \item \emph{Two-sided linear infrared trace bounds:} There exist constants \(0 < a \le b' < \infty\) such that for all sufficiently small \(\nu > 0\),
  \begin{equation}\label{eq:trace-linear}
    a \nu \le \tr F_\nu(0) = F_\nu(e_1) + F_\nu(e_2) \le b' \nu.
  \end{equation}
  \item \emph{Axial bounds under equal diagonal responses:} If \(F_\nu(e_1) = F_\nu(e_2)\) for all \(\nu > 0\) (in particular, whenever the symmetric response tensor is isotropic), then for each \(v \in \{e_1, e_2\}\) one has \((a/2)\nu \le F_\nu(v) \le (b'/2)\nu\) for all sufficiently small \(\nu > 0\), and consequently
  \begin{equation}\label{eq:axial-linear}
    0 < \liminf_{\nu \downarrow 0} \frac{F_\nu(v)}{\nu}
    \le \limsup_{\nu \downarrow 0} \frac{F_\nu(v)}{\nu} < \infty
    \qquad (v \in \{e_1, e_2\}).
  \end{equation}
\end{enumerate}
\end{theorem}

The next theorem isolates the unconditional plane-only identification of the optical kernel, requiring neither cylinders nor low-energy compression.

\begin{theorem}[Unconditional planar optical kernel]\label{thm:uniform-kernel}
Let a plane local lattice system (\(L = 0\)) satisfy spacetime translation invariance~\eqref{eq:uniform} of its centered density correlator at parameter \(\rho \in \R\). Then for every \(\nu > 0\) and every \(u \in \R^2\), the density moment~\eqref{eq:F-def} converges absolutely, the uniform Peierls limit \(\lim_{n \to \infty} \calP_n(\nu, u)\) exists and equals \(F_\nu(u)\), the bulk longitudinal limit \(B(\nu, u, p) = \lim_{n \to \infty} \mathcal{L}_n(\nu, u, p)\) exists for every \(p \ne 0\) with \(\lim_{p \to 0} B(\nu, u, p) = F_\nu(u)\), and for all \(0 < \nu \le \mu\) and every \(u \in \R^2\),
\begin{equation}\label{eq:F-order}
  0 \le F_\nu(u) \le F_\mu(u).
\end{equation}
\end{theorem}

The third theorem separates the two independent consequences of low-energy compression~\textup{(H2)} alone: a one-site low-energy estimate in the plane (with full zero-energy annihilation) and uniform fourth-moment control on cylinders for arbitrary area-normalized density profiles.

\begin{theorem}[Consequences of low-energy density compression]\label{thm:density-transfer}
Consider a plane--cylinder system satisfying \textup{(H2)} alone (without \textup{(H1)}, \textup{(H3)}, \textup{(H4)}, or~\eqref{eq:uniform}).
\begin{enumerate}
  \item \emph{Plane one-site estimate:} There exists \(C_0 \ge 0\) such that for every site \(x \in \Z^2\) and every \(s > 0\),
  \begin{equation}\label{eq:plane-low}
    \norm{P_s v_x} \le C_0 s^2, \qquad P_0 v_x = 0.
  \end{equation}
  \item \emph{Uniform cylinder fourth moments:} For every \(a_0 \ge 0\) and \(c > 0\), there exists \(B \ge 0\) such that for all sufficiently large \(i \in \Nat\), every finite subset \(D \subset \Z^2\), and every real profile \(f : \Z^2 \to \R\) with \(\sum_{x \in D} \abs{f_x} \le a_0 L_i^2\), the six-fold filtered operator \(Y = \calB_{c L_i}\bigl(\sum_{x \in D} f_x (n_x^{(i)} - \rho\,\Id)\bigr)\) obeys
  \begin{equation}\label{eq:fourth-moment}
    \RePart \omega_{L_i}(Y^4) \le B.
  \end{equation}
\end{enumerate}
\end{theorem}

The fourth theorem shows that the linear infrared upper bound and vanishing Drude weight hold in the plane purely from~\eqref{eq:uniform} and the one-site vector bound~\eqref{eq:plane-low}, with no cylinder geometry or filling obstruction.

\begin{theorem}[Cylinder-free infrared upper bound]\label{thm:upper}
Let a plane local lattice system (\(L = 0\)) satisfy~\eqref{eq:uniform} and \(\norm{P_s v_x} \le C_0 s^2\) for all \(x \in \Z^2\) and \(s > 0\) (for some \(C_0 \ge 0\)). Then \(D_u = \lim_{\nu \downarrow 0} F_\nu(u) = 0\) for every \(u \in \R^2\), and for each direction \(u \in \R^2\) there exists \(B(u) > 0\) such that
\begin{equation}\label{eq:upper-linear}
  0 \le F_\nu(u) \le B(u)\nu \qquad (\forall \nu \in (0, 1]).
\end{equation}
\end{theorem}

Finally, the core algebraic obstruction at the heart of the lower bound stands independently as a quantitative Hilbert-space inequality that requires neither completeness nor unit norms on the translated vectors.

\begin{theorem}[Quantitative two-width phase obstruction]\label{thm:two-widths}
Let \(\calH\) be a complex inner-product space, let \(\Omega, x, y, w \in \calH\), \(z \in \C\), \(m \in \Nat\), and \(\eta > 0\) satisfy \(\norm{\Omega} = \norm{x} = \abs{z} = 1\), \(\abs{1 - z} \ge \eta\), and \(\ip{\Omega}{y} = \ip{\Omega}{w} = \ip{\Omega}{x}\). Setting \(e = \norm{y - z^m x}\) and \(b = (e + \norm{w - z^{m + 1} x}) / \eta\), one has
\begin{equation}\label{eq:two-widths}
  \abs{\ip{\Omega}{x}} \le b,
  \qquad
  \bigl\lvert \abs{\ip{x}{y} - \ip{x}{\Omega}\ip{\Omega}{y}} - 1 \bigr\rvert \le e + b^2.
\end{equation}
\end{theorem}

Along the circumference sequence, combining Theorems~\ref{thm:density-transfer}--\ref{thm:two-widths} with \textup{(H1)}, \textup{(H3)}, and \textup{(H4)} yields the cofinal lower bound \(c_* \le L_i \tr F_{1/L_i}(0)\) for some \(c_* > 0\) and all sufficiently large \(i\) (Theorem~\ref{thm:cofinal}), which first-upcrossing interpolation across~\eqref{eq:ratios} upgrades to~\eqref{eq:trace-linear}.

\subsection{Outline}\label{subsec:outline}

Section~\ref{sec:filtering} establishes finite-speed operator propagation from~\eqref{eq:heisenberg}, analyzes the six-fold compact time filter \(\calB_T\), and proves Theorem~\ref{thm:density-transfer}. Section~\ref{sec:kernels} establishes rapid spatial summability and row-sum neutrality for both density kernels \(W_T\) and \(L_T\), proves uniform \(T^{k-3}\) polynomial moment bounds for the compact-time kernel \(L_T\) under the one-site low-energy bound, derives the longitudinal Ward identity, and establishes direct equivalence with the uniform Peierls response (Theorem~\ref{thm:uniform-kernel}). Section~\ref{sec:upper-window} proves the cylinder-free linear upper bound (Theorem~\ref{thm:upper}) via inverse-frequency halving and constructs the piecewise-quartic square window whose filtered plane variance vanishes uniformly whenever \(T \tr F_{1/T}(0) \to 0\). Section~\ref{sec:transfer} uses one-sided contiguity \textup{(H3)}, bounded measurement effects constructed from unitary rotations, and the cylinder fourth moment~\eqref{eq:fourth-moment} to transfer vanishing square fluctuations to the cylinders. Section~\ref{sec:obstruction} averages the movable square windows around the cylinder, builds a single separation-independent band correction \(B\), proves exact \(2\pi\) phase factorization without half-band commutation, proves Theorem~\ref{thm:two-widths} and the cofinal trace lower bound, and completes Theorem~\ref{thm:main} via first-upcrossing interpolation. Section~\ref{sec:discussion} discusses the physical interpretation, illustrative failure mechanisms for individual hypotheses, and scope limitations. Appendix~\ref{app:verification} summarizes the accompanying Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/bm-cylinder-z-lean}, Zenodo DOI \url{https://doi.org/10.5281/zenodo.25695899}) and provides the complete theorem and module concordance.

%% file: filtering.tex
\section{Compact Time Filtering of Local Dynamics}\label{sec:filtering}

To pass rigorously between infinite-volume ground dynamics, finite-range local algebras, and low-energy spectral subspaces without assuming bounded global Hamiltonians or pure-point spectra, we establish two foundational estimates: operator-norm spatial localization from the time-zero Heisenberg equation~\eqref{eq:heisenberg}, and high-energy off-diagonal shell suppression for the six-fold iterated exponential average \(\calB_T\). Together they prove Theorem~\ref{thm:density-transfer}.

\subsection{Finite-speed propagation from the local Heisenberg equation}\label{subsec:propagation}

For any local lattice system of range \(R \in \Nat\) and bound \(J \ge 1\) (Definition~\ref{def:sheet}), define the local skew-adjoint generator \(G_{x, r} = \ii H_{x, r} = \ii \sum_{z \in B_r(x)} h_z\) and the finite-box evolution
\begin{equation}\label{eq:local-evolve}
  \tau_t^{x, r}(X) = \ee^{t G_{x, r}} X \ee^{-t G_{x, r}}
  \qquad (t \in \R,\; X \in \calB(\calH)).
\end{equation}
Because \(\calA(S)\) is finite-dimensional for finite \(S\) and \(G_{x, r} \in \calA_{x, r + R}\), the trajectory \(t \mapsto \tau_t^{x, r}(X)\) remains inside \(\calA_{x, r + R}\) whenever \(X \in \calA_{x, r + R}\), and is preserved verbatim under the local gluing homomorphism \(\iota_{i, x, r + R}\) whenever the enlarged radius \(r + R\) is cuttable.

Following standard finite-speed propagation estimates~\cite{Lieb1972,NachtergaeleSims2006} (see also Ref.~\cite{Nachtergaele2018} for lattice fermions), we introduce for any parameter \(M \ge J\) the coordination count \(N_R = (4 R + 1)^2\) and the Lieb--Robinson velocity
\begin{equation}\label{eq:lr-speed}
  v_R(M) = 2 M N_R \ee^{2 R} = 2 M (4 R + 1)^2 \ee^{2 R}.
\end{equation}

\begin{proposition}[Operator-norm localization of infinite-volume dynamics]\label{prop:localize}
Let \(x \in \Z^2\), \(k \le r\) in \(\Nat\), \(M \ge J\), and suppose \(2(r + 2 R)\) is cuttable at circumference \(L\) (always true in the plane \(L = 0\); on a cylinder, \(4(r + 2 R) < L\)). For every \(X \in \calA_{x, k}\) with \(\norm{X} \le M\) and every \(t \ge 0\),
\begin{equation}\label{eq:localize-bound}
  \bigl\lVert \tau_t(X) - \tau_t^{x, r}(X) \bigr\rVert
  \le \mathcal{E}_{R, k, r}(M, t)
  := \bigl(2(r + 2 R) + 1\bigr)^2\, 2 M^2 t\,
     \exp\bigl(v_R(M) t - r + k + 2 R\bigr).
\end{equation}
Consequently, for every \(T \ge 0\) and every \(n \in \Nat\), writing \(\calB_{T, n}^{x, r}(X) = \beta_T^n(t \mapsto \tau_t^{x, r}(X))(0)\),
\begin{equation}\label{eq:localize-blur}
  \bigl\lVert \beta_T^n(t \mapsto \tau_t(X))(0) - \calB_{T, n}^{x, r}(X) \bigr\rVert
  \le \mathcal{E}_{R, k, r}(M, n T).
\end{equation}
\end{proposition}

\begin{proof}
We first bound the commutator \([\ii h_y, \tau_t^{x, r}(X)]\) for every anchor \(y \in B_{r + 2 R}(x)\). Consider the finite index set \(W = B_{r + 2 R}(x)\) with active anchor subset \(P = B_r(x) \subseteq W\), skew-adjoint generators \(X_y = \ii h_y\) (\(\norm{X_y} \le M\)), neighborhood sets \(N(y) = \{z \in P : d_\infty(z, y) \le 2 R\}\) of cardinality at most \(\abs{B_{2 R}(y)} = (4 R + 1)^2 = N_R\), and distance function \(d(y) = d_\infty(y, x) - (k + 2 R)\). Whenever \(d(y) > 0\), every site of \(B_R(y)\) lies strictly outside \(B_k(x)\) (and \(d_\infty(y, x) \le r + 2 R\) lies within one cuttable lift because \(2(r + 2 R)\) is cuttable), so \([X_y, X] = 0\) by Definition~\ref{def:sheet}(3)--(4). Moreover, if \(z \in P \setminus N(y)\), then \(d_\infty(z, y) > 2 R\) and \(d_\infty(z, y) \le d_\infty(z, x) + d_\infty(x, y) \le 2(r + 2 R)\) is cuttable, so \([X_z, X_y] = 0\), while for \(z \in N(y)\) the triangle inequality gives \(d(y) \le d(z) + 2 R\).

Let \(G = \sum_{z \in P} X_z = G_{x, r}\) and form the interaction-frame generator \(G_y = \sum_{z \in P \setminus N(y)} X_z\), which commutes with \(X_y\). Defining \(F_y(s) = \ee^{-s G_y} [X_y, \tau_s^{x, r}(X)] \ee^{s G_y}\), conjugation preserves operator norms and cancels the contributions indexed by \(P \setminus N(y)\) in the derivative:
\begin{equation}\label{eq:frame-deriv}
  F_y'(s) = \ee^{-s G_y} \sum_{z \in N(y)} \bigl[X_y, [X_z, \tau_s^{x, r}(X)]\bigr] \ee^{s G_y}.
\end{equation}
Taking norms yields \(\norm{F_y'(u)} \le 2 M \sum_{z \in N(y)} \norm{F_z(u)}\). Integrating from \(0\) to \(s\), multiplying by \(\ee^{d(y)}\), using \(d(y) - d(z) \le 2 R\) for \(z \in N(y)\), and setting \(g(s) = \max_{y \in W} \ee^{d(y)} \norm{F_y(s)}\) (which is continuous on \([0, \infty)\) with initial bound \(g(0) \le 2 M^2\) since \(F_y(0) = 0\) whenever \(d(y) > 0\)) yields the integral inequality
\begin{equation*}
  g(s) \le 2 M^2 + v_R(M) \int_0^s g(u)\,\dd u \qquad (s \ge 0).
\end{equation*}
By the integral form of Gr\"onwall's inequality, \(g(s) \le 2 M^2 \ee^{v_R(M) s}\), which gives
\begin{equation}\label{eq:term-cone}
  \bigl\lVert [\ii h_y, \tau_s^{x, r}(X)] \bigr\rVert
  \le 2 M^2 \exp\bigl(v_R(M) s - d_\infty(y, x) + k + 2 R\bigr)
  \qquad (y \in B_{r + 2 R}(x),\; s \ge 0).
\end{equation}

Next, consider the Duhamel path \(s \mapsto \tau_{t - s}(\tau_s^{x, r}(X))\) on \([0, t]\). At each \(s \in [0, t]\), \(Y(s) = \tau_s^{x, r}(X)\) lies in \(\calA_{x, r + R}\), and since \(r + 2 R \le 2(r + 2 R)\) is cuttable, the time-zero Heisenberg equation~\eqref{eq:heisenberg} differentiates \(u \mapsto \tau_u(Y(s))\) in norm at \(u = 0\) with derivative \([G_{x, r + 2 R}, Y(s)]\). Because unitary conjugation \(\tau_{t - s}\) is isometric and continuous on the local orbit, differentiating \(s \mapsto \tau_{t - s}(Y(s))\) yields
\begin{equation}\label{eq:duhamel-diff}
  \bigl\lVert \tau_t(X) - \tau_t^{x, r}(X) \bigr\rVert
  \le \int_0^t \bigl\lVert [G_{x, r} - G_{x, r + 2 R}, \tau_s^{x, r}(X)] \bigr\rVert\,\dd s.
\end{equation}
The difference \(G_{x, r + 2 R} - G_{x, r}\) sums \(\ii h_y\) over the collar \(B_{r + 2 R}(x) \setminus B_r(x)\), which has at most \(\abs{B_{r + 2 R}(x)} = (2(r + 2 R) + 1)^2\) anchors, each at distance \(d_\infty(y, x) \ge r\). Substituting~\eqref{eq:term-cone} into~\eqref{eq:duhamel-diff} proves~\eqref{eq:localize-bound}. Finally, because \(\beta_T\) is a probability average on \([0, T]\), iterating \(n\) times averages over \([0, n T]\), and monotonicity of \(\mathcal{E}_{R, k, r}(M, \cdot)\) gives~\eqref{eq:localize-blur}.
\end{proof}

Notice that~\eqref{eq:duhamel-diff} differentiates the full evolution solely along the local orbit \(\tau_s^{x, r}(X) \in \calA_{x, r + R}\) and never invokes norm differentiability of an unbounded global Hamiltonian.

\subsection{Off-diagonal shell suppression}\label{subsec:compact-filter}

Define the resolvent and single-step compact filter multiplier for \(T, E \in \R\):
\begin{equation}\label{eq:res-pulse}
  r_T(E) = \frac{1}{1 - \ii T E}, \qquad
  p_T(E) = \frac{1 - \ee^{-1} \ee^{\ii T E}}{(1 - \ee^{-1})(1 - \ii T E)}.
\end{equation}
Both \(r_T\) and \(p_T\) are bounded Borel functions on \(\R\). Since \(\ee^{-1} \le 1/2\) (so \(1 - \ee^{-1} \ge 1/2\) and \(1 + \ee^{-1} \le 3(1 - \ee^{-1})\)), the triangle and reverse triangle inequalities give
\begin{equation}\label{eq:pulse-bounds}
  1 \le \bigl(1 + (T E)^2\bigr) \abs{p_T(E)}^2 \le 9
  \qquad (\forall T, E \in \R),
\end{equation}
whence \(\abs{p_T(E)} \le 3\), \(\abs{T E}\,\abs{p_T(E)} \le 3\), and \(\abs{p_T(E)}^2 \ge 1/2\) whenever \((T E)^2 \le 1\).

For any bounded-energy cutoff \(b \ge 0\), put \(D_b = q(E \mapsto E\,\ind{(-\infty, b]}(E))\), the bounded truncated energy generator on \(P_b \calH\). Then \(t \mapsto U(t) P_b\) is norm-differentiable with derivative \(\ii U(t) D_b\). Multiplying the integral defining \(\beta_T\) on the left by \(P_b\), integrating the bounded-energy exponential weight explicitly, and letting \(b \to \infty\) via strong exhaustion (Definition~\ref{def:energy}(4)) shows that for any operator \(X \in \calB(\calH)\) with norm-continuous orbit \(t \mapsto \tau_t(X)\) and any \(T \in \R\) and \(n \in \Nat\),
\begin{equation}\label{eq:blur-vac}
  \beta_T^n(t \mapsto \tau_t(X))(0)\Omega = q(p_T^n) X \Omega.
\end{equation}

To control matrix elements between excited spectral subspaces (not just acting on \(\Omega\)), write \(Q_{a, b} = P_b - P_a\) for the spectral shell projection onto \((a, b]\) (\(0 < a \le b\)).

\begin{lemma}[Off-diagonal shell suppression]\label{lem:shell-gap}
Suppose \(t \mapsto \tau_t(X)\) is norm-continuous. Let \(T > 0\), \(r \ge 0\), and \(b \ge a \ge \max(2 r, 0)\) with \(a > 0\). Then for every \(n \in \Nat\),
\begin{equation}\label{eq:shell-gap}
  \bigl\lVert Q_{a, b}\, \beta_T^n(t \mapsto \tau_t(X))(0)\, P_r \bigr\rVert
  \le \left(\frac{8}{T a}\right)^n \bigl\lVert Q_{a, b} X P_r \bigr\rVert.
\end{equation}
\end{lemma}

\begin{proof}
It suffices to prove the case \(n = 1\) and iterate, because \(Q_{a, b}\) and \(P_r\) commute with \(U(t)\) and hence with \(\beta_T\). Put \(Y = Q_{a, b} X P_r\) and \(Z = Q_{a, b} \beta_T(t \mapsto \tau_t(X)) P_r = \beta_T(t \mapsto \tau_t(Y))\). Since \(P_b Y = Y\) and \(Y P_r = Y\), the map \(t \mapsto \tau_t(Y)\) is norm-differentiable everywhere with derivative \(\ii(D_b \tau_t(Y) - \tau_t(Y) D_r)\). Integrating by parts in \(\int_0^1 \ee^{-s} \frac{\dd}{\dd s} \tau_{s T}(Y)\,\dd s\) yields
\begin{equation}\label{eq:ibp-block}
  T\bigl(\ii(D_b Z - Z D_r)\bigr) - Z = \frac{\ee^{-1} \tau_T(Y) - Y}{1 - \ee^{-1}}.
\end{equation}
Since \(\norm{\tau_T(Y)} = \norm{Y}\), \(\norm{Z} \le \norm{Y}\), and \((1 + \ee^{-1})/(1 - \ee^{-1}) \le 3\), the triangle inequality gives
\begin{equation}\label{eq:comm-block}
  \norm{D_b Z - Z D_r} \le \frac{4}{T} \norm{Y}.
\end{equation}
On the other hand, \(Q_{a, b} Z = Z\) implies \(a \norm{Z} \le \norm{D_b Z}\) (multiplying \(D_b Z\) on the left by \(q(E \mapsto \ind{(a, \infty)}(E) a/E)\), which has norm at most \(1\)), while \(\norm{Z D_r} \le r \norm{Z}\). Combining these bounds with~\eqref{eq:comm-block} gives \((a - r)\norm{Z} \le (4/T)\norm{Y}\). Because \(a \ge 2 r\), we have \(a - r \ge a/2\), and dividing by \(a/2\) produces \(\norm{Z} \le (8/(T a))\norm{Y}\).
\end{proof}

Lemma~\ref{lem:shell-gap} uses only operator norms and bounded Borel calculus; no eigenbasis, compactness, or multiplicity bound enters anywhere.

\subsection{Dyadic spectral exhaustion}\label{subsec:fourth-transfer}

We now show how a two-sided low-energy compression bound \(\norm{P_s X P_s} \le C_X s^2\) for all \(s \ge r > 0\) governs both the column norm \(\norm{\calB_T(X) P_r}\) and the fourth moment \(\norm{\calB_T(X)^2 \Omega}^2\) through dyadic shell telescoping. First, if \(\norm{P_s X P_s} \le C_0 s^2\) on \([r, s_0]\) and \(\norm{X} \le M_X\), then enlarging the constant to \(C_X = \max(C_0, M_X / s_0^2)\) extends the bound to all \(s \ge r\), since \(\norm{P_s X P_s} \le M_X \le (M_X / s_0^2) s^2\) for \(s \ge s_0\).

\begin{proposition}[Dyadic shell bounds for six-fold averages]\label{prop:dyadic-fourth}
Let \(X \in \calB(\calH)\) have norm-continuous orbit \(t \mapsto \tau_t(X)\) and satisfy \(\norm{P_s X P_s} \le C_X s^2\) for all \(s \ge r > 0\) (with \(C_X \ge 0\)). Let \(T > 0\) and \(M_0 \ge 0\) satisfy \(M_0 T r \ge 8\). Setting
\begin{equation}\label{eq:apron-fourth}
  A_0(C_X, M_0) = 4 C_X (1 + M_0^6), \qquad
  A_4(C_X, M_0) = 4 A_0(C_X, M_0)^2 + 16 A_0(C_X, M_0) C_X M_0^6,
\end{equation}
the operator \(B = \calB_T(X)\) satisfies
\begin{equation}\label{eq:col-fourth}
  \norm{B P_r} \le A_0(C_X, M_0) r^2,
  \qquad
  \norm{B^2 \Omega} \le A_4(C_X, M_0) r^4.
\end{equation}
\end{proposition}

\begin{proof}
We use a general dyadic exhaustion principle: if a map \(f : \R \to V\) into a normed space satisfies \(f(s) \to v\) as \(s \to \infty\), \(\norm{f(2 r)} \le C_1\), and \(\norm{f(2 a) - f(a)} \le M_1 (r / a)\) for all \(a \ge 2 r\), then induction along \(a_j = 2^j (2 r)\) yields \(\norm{f(a_j)} \le C_1 + M_1 (1 - 2^{-j})\) and passing to \(j \to \infty\) gives \(\norm{v} \le C_1 + M_1\).

For the first bound in~\eqref{eq:col-fourth}, fix any \(v \in \calH\) and set \(f(s) = P_s B P_r v\), which converges to \(B P_r v\) by strong exhaustion. Below \(2 r\), averaging is contractive in operator norm (\(\norm{\calB_T(Z)} \le \norm{Z}\)) and \(P_{2 r} X P_r = (P_{2 r} X P_{2 r}) P_r\), so \(\norm{P_{2 r} B P_r} \le \norm{P_{2 r} X P_r} \le 4 C_X r^2\). On each dyadic shell \((a, 2 a]\) with \(a \ge 2 r\), Lemma~\ref{lem:shell-gap} (with \(n = 6\)) and \(\norm{Q_{a, 2 a} X P_r} \le \norm{P_{2 a} X P_r} \le 4 C_X a^2\) give
\begin{equation}\label{eq:shell-term-1}
  \norm{Q_{a, 2 a} B P_r}
  \le \left(\frac{8}{T a}\right)^6 (4 C_X a^2)
  \le \left(M_0 \frac{r}{a}\right)^6 (4 C_X a^2)
  \le 4 C_X M_0^6 r^2 \cdot \frac{r}{a},
\end{equation}
since \(8 / (T a) \le M_0 (r / a)\) and \((r / a)^6 a^2 = r^2 (r / a)^4 \le r^2 (r / a)\) for \(r \le a\). Applying dyadic exhaustion to \(f(s) = P_s B P_r v\) yields \(\norm{B P_r v} \le (4 C_X + 4 C_X M_0^6) r^2 \norm{v}\), proving the first inequality in~\eqref{eq:col-fourth}. Since \(P_r \Omega = \Omega\), this also gives \(\norm{B \Omega} \le A_0 r^2\), and moreover for every \(s \ge r\) the same argument with \(r\) replaced by \(s\) (since \(M_0 T s \ge M_0 T r \ge 8\)) yields \(\norm{B P_s} \le A_0 s^2\).

For the second bound in~\eqref{eq:col-fourth}, apply dyadic exhaustion to \(f(s) = B P_s B \Omega\), which tends to \(B^2 \Omega\) because \(B\) is bounded and \(P_s B \Omega \to B \Omega\). At \(s = 2 r\),
\begin{equation*}
  \norm{B P_{2 r} B \Omega} \le \norm{B P_{2 r}} \norm{B \Omega} \le (4 A_0 r^2)(A_0 r^2) = 4 A_0^2 r^4.
\end{equation*}
On each shell \((a, 2 a]\) with \(a \ge 2 r\), write \(Q_{a, 2 a} B \Omega = P_{2 a} Q_{a, 2 a} B P_r \Omega\). Using \(\norm{B P_{2 a}} \le 4 A_0 a^2\) and~\eqref{eq:shell-term-1},
\begin{equation*}
  \norm{B Q_{a, 2 a} B \Omega}
  \le (4 A_0 a^2)\left(\frac{8}{T a}\right)^6 (4 C_X a^2)
  \le 16 A_0 C_X M_0^6 r^4 \cdot \frac{r}{a},
\end{equation*}
because \((r / a)^6 a^4 = r^4 (r / a)^2 \le r^4 (r / a)\). Dyadic exhaustion therefore yields \(\norm{B^2 \Omega} \le (4 A_0^2 + 16 A_0 C_X M_0^6) r^4 = A_4 r^4\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density-transfer}]
By \textup{(H2)} and the large-\(s\) extension with \(M = J + \abs{\rho} \ge \norm{n_x^{(i)} - \rho\,\Id}\), there exists \(C \ge 0\) such that every cylinder satisfies \(\norm{P_{L_i, s}(n_x^{(i)} - \rho\,\Id) P_{L_i, s}} \le C s^2\) for all \(i\), \(x\), and \(s \ge L_i^{-1}\).

For part~(2), given \(a_0 \ge 0\) and \(c > 0\), restrict to the tail where \(2 R < L_i\). For any finite set \(D \subset \Z^2\) and real profile \(f\) with \(\sum_{x \in D} \abs{f_x} \le a_0 L_i^2\), the self-adjoint operator \(X = \sum_{x \in D} f_x (n_x^{(i)} - \rho\,\Id)\) has norm-continuous orbit (as a finite sum of local terms) and obeys \(\norm{P_{L_i, s} X P_{L_i, s}} \le (a_0 C L_i^2) s^2\) for all \(s \ge L_i^{-1}\). Applying Proposition~\ref{prop:dyadic-fourth} with \(r = L_i^{-1}\), \(T = c L_i\), \(C_X = a_0 C L_i^2\), and \(M_0 = 8 / c\) (so \(M_0 T r = 8\)) yields
\begin{equation*}
  \norm{Y^2 \Omega_i} \le A_4(a_0 C L_i^2, 8 / c) L_i^{-4} = A_4(a_0 C, 8 / c),
\end{equation*}
since \(A_4(\lambda C_1, M_0) = \lambda^2 A_4(C_1, M_0)\). Because \(Y^* = Y\), we obtain \(\RePart \omega_{L_i}(Y^4) = \norm{Y^2 \Omega_i}^2 \le A_4(a_0 C, 8 / c)^2\), independent of \(i\), \(D\), and \(f\).

For part~(1), fix a site \(x \in \Z^2\) and a time \(T > 0\). For any tolerance \(\varepsilon > 0\), Proposition~\ref{prop:localize} supplies a cutoff radius \(r \in \Nat\) with \(\mathcal{E}_{R, 0, r}(M, 6 T) < \varepsilon / 3\). Let \(X_{\mathrm{loc}} = \calB_{T, 6}^{x, r}(n_x - \rho\,\Id) \in \calA_{x, r + R}\). Because \(X_{\mathrm{loc}}^* X_{\mathrm{loc}} \in \calA_{x, r + R}\) is a single fixed local observable and \(\iota_{i, x, r + R}\) commutes with the localized finite-box evolution and six-fold integral, local convergence in \textup{(H2)} together with \(L_i \to \infty\) produces an index \(i\) with \(L_i \ge T\), \(4(r + 2 R) < L_i\), and
\begin{equation*}
  \norm{X_{\mathrm{loc}} \Omega} \le \bigl\lVert \iota_{i, x, r + R}(X_{\mathrm{loc}}) \Omega_i \bigr\rVert + \frac{\varepsilon}{3}.
\end{equation*}
Applying~\eqref{eq:localize-blur} on both the plane and cylinder \(L_i\), and applying Proposition~\ref{prop:dyadic-fourth} on cylinder \(L_i\) to the single centered charge \(n_x^{(i)} - \rho\,\Id\) with \(r_{\mathrm{en}} = T^{-1} \ge L_i^{-1}\) and \(M_0 = 8\) (so \(M_0 T r_{\mathrm{en}} = 8\)), yields
\begin{equation*}
  \bigl\lVert \calB_T(n_x - \rho\,\Id)\Omega \bigr\rVert \le A_0(C, 8) T^{-2} + \varepsilon.
\end{equation*}
Letting \(\varepsilon \downarrow 0\) and substituting~\eqref{eq:blur-vac} gives \(\norm{q(p_T^6) v_x} \le A_0(C, 8) T^{-2}\). Given \(s > 0\), set \(T = s^{-1}\); on \([0, s]\) we have \((T E)^2 \le 1\), so~\eqref{eq:pulse-bounds} implies \(\abs{p_T(E)}^6 \ge 2^{-3} = 1/8\). Hence \(\norm{P_s v_x} \le 8 \norm{q(p_T^6) v_x} \le C_0 s^2\) with \(C_0 = 8 A_0(C, 8)\). Finally, since \(P_0 = P_0 P_s\) for all \(s > 0\), \(\norm{P_0 v_x} \le \norm{P_s v_x} \le C_0 s^2 \to 0\) as \(s \downarrow 0\), forcing \(P_0 v_x = 0\).
\end{proof}

%% file: kernels.tex
\section{Uniform Peierls Response from Density Kernels}\label{sec:kernels}

Throughout this section we work in the infinite plane (\(L = 0\)). Alongside the Ward multiplier \(W_T(E) = 2 E / (1 + (T E)^2)\), we introduce the compact-time spectral multiplier
\begin{equation}\label{eq:lamp-def}
  L_T(E) = 2 E \abs{p_T(E)}^{12} \qquad (T > 0,\; E \in \R),
\end{equation}
and study the real-space density correlators \(D_f(x) = \RePart \ip{v_0}{q(f) v_x}\) for \(f \in \{W_T, L_T\}\). A function \(D : \Z^2 \to \R\) is \emph{rapidly summable} if its \(k\)-th radial moment
\begin{equation}\label{eq:radial-moment}
  \calM_k(D) := \sum_{x \in \Z^2} \bigl(1 + d_\infty(0, x)\bigr)^k \abs{D(x)} < \infty
\end{equation}
converges for every integer \(k \ge 0\). Establishing rapid summability and exact row-sum neutrality \(\sum_{x \in \Z^2} D_f(x) = 0\) allows us to pass the volume limit and the long-wavelength limit \(p \to 0\) cleanly and to identify the zero-momentum uniform Peierls limit (Theorem~\ref{thm:uniform-kernel}).

\subsection{Real-time commutator functionals}\label{subsec:commutator-func}

For any two vectors \(u, w \in \calH\), consider the real-linear functional on admissible bounded Borel functions \(g : \R \to \C\),
\begin{equation}\label{eq:signal}
  \calI_{u, w}(g) = \ImPart \ip{u}{q(g) w}.
\end{equation}
For any real-valued admissible \(f\), \(\calI_{u, w}(\ii f) = \RePart \ip{u}{q(f) w}\); in particular, \(\calI_{v_x, v_y}(\ii f) = \RePart \ip{v_x}{q(f) v_y}\). When \(u = X \Omega\) and \(w = Y \Omega\) with self-adjoint operators \(X, Y\), the value on \(e_t(E) = \ee^{\ii t E}\) is the ground-state expectation of a real-time commutator:
\begin{equation}\label{eq:signal-comm}
  \calI_{X\Omega, Y\Omega}(e_t)
  = \ImPart \ip{X\Omega}{U(t) Y\Omega}
  = \frac{1}{2\ii}\,\omega\bigl([X, \tau_t(Y)]\bigr).
\end{equation}
Indeed, \(\ip{X\Omega}{U(t) Y\Omega} = \omega(X \tau_t(Y))\) while its complex conjugate is \(\omega(\tau_t(Y) X)\) because \(X^* = X\) and \(Y^* = Y\). Notice that reversing the sign of \(t\) simply interchanges \(X\) and \(Y\) up to sign:
\begin{equation}\label{eq:time-reverse}
  \calI_{X\Omega, Y\Omega}(e_{-t}) = -\calI_{Y\Omega, X\Omega}(e_t),
\end{equation}
so negative times are controlled without time-reversal symmetry.

The Ward multiplier admits finite-time approximations with an exponentially small remainder, while the compact multiplier admits an exact finite-time representation. To justify interchanging the Borel calculus \(q\) with finite-time integration without assuming countable-additive normality, we insert the cutoff projection \(P_b\) on the second leg, differentiate and integrate the norm-continuous bounded-energy group \(t \mapsto U(t) P_b\) against the exponential weight on \([0, 1]\) (with any other bounded multiplier commuting past \(P_b\)), and let \(b \to \infty\) via strong exhaustion (Definition~\ref{def:energy}(4)). For every admissible \(g\) and every \(T \in \R\), this gives the averaging identity
\begin{equation}\label{eq:signal-avg}
  \calI_{u, w}(p_T g) = \frac{1}{1 - \ee^{-1}} \int_0^1 \ee^{-s}\, \calI_{u, w}(e_{s T} g)\,\dd s
\end{equation}
whenever \(w = X\Omega\) has a norm-continuous orbit \(t \mapsto \tau_t(X)\).

On the one hand, the resolvent \(r_T(E) = (1 - \ii T E)^{-1}\) satisfies the exact one-step shift identity
\begin{equation}\label{eq:res-step}
  \ii T W_T(E) = r_T(E) - r_{-T}(E),
  \qquad
  r_T(E) = (1 - \ee^{-1}) p_T(E) + \ee^{-1} \ee^{\ii T E} r_T(E).
\end{equation}
Iterating the second relation \(n\) times writes \(r_T\) as a probability-weighted combination of finite-time averages supported in \([0, n T]\) (and \(r_{-T}\) in \([-n T, 0]\)) plus a remainder bounded in modulus by \(\ee^{-n}\). Consequently, for any real-linear combination \(\calI\) satisfying~\eqref{eq:signal-avg} and \(\abs{\calI(g)} \le M_0 \sup_{E \ge 0} \abs{g(E)}\) (for instance \(\calI = \calI_{u, w}\) with \(M_0 = \norm{u}\norm{w}\), or a difference \(\calI = \calI_{u_1, w_1} - \calI_{u_2, w_2}\) with additive constant \(M_0 = \norm{u_1}\norm{w_1} + \norm{u_2}\norm{w_2}\)), whenever \(\abs{\calI(e_t)} \le c\) for all \(\abs{t} \le n T\), one obtains
\begin{equation}\label{eq:ward-signal-bound}
  T \abs{\calI(\ii W_T)} \le 2\bigl(c + \ee^{-n} M_0\bigr).
\end{equation}
On the other hand, writing \(w_{T, k}(E) = p_{-T}(E)^6 p_T(E)^k = \overline{p_T(E)}^6 p_T(E)^k\), the algebraic identity \((1 - \ii T E) p_T(E) = (1 - \ee^{-1})^{-1}(1 - \ee^{-1} \ee^{\ii T E})\) yields
\begin{equation}\label{eq:lamp-id}
  \ii T L_T(E)
  = 2\left(w_{T, 6}(E) - \frac{w_{T, 5}(E) - \ee^{-1} \ee^{\ii T E} w_{T, 5}(E)}{1 - \ee^{-1}}\right).
\end{equation}
Since each factor \(p_T\) averages over \([0, T]\) and each factor \(p_{-T}\) averages over \([-T, 0]\), every term in~\eqref{eq:lamp-id} is supported strictly inside the compact time window \([-12 T, 12 T]\), and \((1 - \ee^{-1})^{-1} \le 2\) gives
\begin{equation}\label{eq:lamp-signal-bound}
  T \abs{\calI(\ii L_T)} \le 10 c
\end{equation}
whenever \(\abs{\calI(e_t)} \le c\) for all \(\abs{t} \le 12 T\). Moreover, applying~\eqref{eq:ward-signal-bound} (with \(c = 0\) and \(n \to \infty\)) and~\eqref{eq:lamp-signal-bound} (with \(c = 0\)) to the difference \(\calI = \calI_{v_x, v_y} - \calI_{v_0, v_{y - x}}\) (whose value on every \(e_t\) vanishes by spacetime translation invariance~\eqref{eq:uniform}, with additive bound \(M_0 = \norm{v_x}\norm{v_y} + \norm{v_0}\norm{v_{y - x}}\)) transfers translation invariance from the real-time correlator to both spectral kernels:
\begin{equation}\label{eq:kernel-stationary}
  \RePart \ip{v_x}{q(f) v_y} = D_f(y - x)
  \qquad (f \in \{W_T, L_T\},\; T > 0).
\end{equation}

\subsection{Spatial decay of density kernels}\label{subsec:rapid-moments}

Now combine~\eqref{eq:signal-comm},~\eqref{eq:time-reverse}, and Proposition~\ref{prop:localize}. Let \(X \in \calA_{x, k}\) and \(Y \in \calA_{y, k}\) be self-adjoint operators with \(\norm{X}, \norm{Y} \le M\) (\(M \ge J\)), and let \(d = d_\infty(x, y)\). Put
\begin{equation}\label{eq:width-cost}
  w_R(M) = 4\bigl(v_R(M) + 1\bigr), \qquad
  C_{R, k}(M) = (4 R + 3)^2\, 2 M^2 \ee^{k + 2 R + 1}.
\end{equation}
Whenever \(d \ge 2(k + 3 R + 1)\) and \(w_R(M)\abs{t} \le d\), cutting the forward evolution of \(Y\) at radius \(r = \lfloor d / 2 \rfloor\) keeps \(B_{r + R}(y)\) disjoint from \(B_k(x)\), so \([X, \tau_t^{y, r}(Y)] = 0\). By~\eqref{eq:signal-comm},~\eqref{eq:time-reverse}, and~\eqref{eq:localize-bound},
\begin{equation}\label{eq:im-far}
  \abs{\calI_{X\Omega, Y\Omega}(e_t)}
  \le M C_{R, k}(M) (1 + d)^3 \ee^{-d/4}
  \qquad \bigl(d \ge 2(k + 3 R + 1),\; w_R(M)\abs{t} \le d\bigr).
\end{equation}

\begin{proposition}[Spatial decay and moment bounds for density kernels]\label{prop:rapid-moments}
Let a plane local lattice system (\(L = 0\)) satisfy~\eqref{eq:uniform}, and fix \(T > 0\).
\begin{enumerate}
  \item For both \(f = W_T\) and \(f = L_T\), the kernel \(D_f\) is rapidly summable, satisfies \(D_f(-x) = D_f(x)\), and has vanishing row sum:
  \begin{equation}\label{eq:row-zero}
    \sum_{x \in \Z^2} D_f(x) = 0.
  \end{equation}
  \item Suppose in addition that \(\norm{P_s v_x} \le C_0 s^2\) for all \(x \in \Z^2\) and \(s > 0\) (for some \(C_0 \ge 0\)). Then for every \(T > 0\) and every \(x, y \in \Z^2\),
  \begin{equation}\label{eq:lamp-near}
    \abs{\RePart \ip{v_x}{q(L_T) v_y}} \le \frac{10\bigl(8 \cdot 3^6 C_0\bigr)^2}{T^5},
  \end{equation}
  and for every integer \(k \ge 2\) there exists \(B_k \ge 0\) (independent of \(T\)) such that
  \begin{equation}\label{eq:uniform-moments}
    \calM_k\bigl(D_{L_T}\bigr) = \sum_{x \in \Z^2} \bigl(1 + d_\infty(0, x)\bigr)^k \abs{D_{L_T}(x)}
    \le B_k T^{k - 3} \qquad (\forall T \ge 1).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For \(f = W_T\) at distance \(d = d_\infty(0, x) \ge 2(3 R + 1)\), choose \(n = \lfloor d / (w_R(M) T) \rfloor\) in~\eqref{eq:ward-signal-bound} (with \(M = J + \abs{\rho}\)). Then \(w_R(M) n T \le d\), so~\eqref{eq:im-far} bounds the commutator error by \(O((1 + d)^3 \ee^{-d/4})\) while the resolvent tail \(\ee^{-n}\) decays as \(\ee \cdot \exp(-d / (w_R(M) T))\). For \(f = L_T\), when \(d \ge (2(3 R + 1) + 12 w_R(M)) T\) (for \(T \ge 1\), or \(d \ge \max(2(3 R + 1), 12 w_R(M) T)\) for general \(T > 0\)), \(w_R(M) \cdot 12 T \le d\) and~\eqref{eq:lamp-signal-bound} together with~\eqref{eq:im-far} give the exponential tail \(10 T^{-1} M C_{R, 0}(M)(1 + d)^3 \ee^{-d/4}\). Both kernels therefore have exponential spatial decay at every fixed \(T > 0\) and are rapidly summable. Symmetry \(D_f(-x) = D_f(x)\) follows from~\eqref{eq:kernel-stationary} and self-adjointness of \(q(f)\).

To prove~\eqref{eq:row-zero}, consider the total centered box charge \(Q_r = \sum_{x \in D_r} (n_x - \rho\,\Id)\) on \(D_r\) for \(r > R\). By termwise charge conservation (Definition~\ref{def:sheet}(5)), every interaction term \(h_z\) with \(z \in D_{r - R}\) commutes with \(Q_r\), so \([Q_r, \tau_t^{0, r - R}(n_0 - \rho\,\Id)] = 0\). For \(t \ge 0\), Proposition~\ref{prop:localize} bounds \(\abs{\calI_{Q_r \Omega, v_0}(e_t)}\) by \(\abs{D_r} M \mathcal{E}_{R, 0, r - R}(M, t)\). For \(t < 0\),~\eqref{eq:uniform} and the reflection bijection \(x \mapsto -x\) of \(D_r\) give \(\calI_{Q_r \Omega, v_0}(e_t) = -\calI_{Q_r \Omega, v_0}(e_{-t})\), yielding the identical bound. Choosing \(n = \lfloor (r - R) / (w_R(M) T) \rfloor\) for \(W_T\) (or fixed \(12 T\) for \(L_T\)), the polynomial factor \(\abs{D_r} = (2 r + 1)^2\) is overwhelmed by exponential decay in \(r\), so \(\sum_{x \in D_r} D_f(x) = \calI_{Q_r \Omega, v_0}(\ii f) \to 0\) as \(r \to \infty\). By absolute summability, \(\sum_{x \in \Z^2} D_f(x) = 0\).

(2) First observe that for any admissible function \(g : \R \to \C\) with \(\abs{g(E)} \le M'\) and \((T E)^3 \abs{g(E)} \le M'\) on \([0, \infty)\), decomposing \(q(g) v_x\) into \(P_{2/T}\) and dyadic shells \((a, 2 a]\) (\(a \ge 2/T\)) yields
\begin{equation*}
  \norm{q(g) v_x} \le M'(4 C_0 / T^2) + \sum_{j = 0}^\infty \frac{M'}{(T \cdot 2^{j+1}/T)^3}\, 4 C_0 (2^{j+1}/T)^2
  = 8 M' C_0 / T^2.
\end{equation*}
For \(3 \le n \le 6\),~\eqref{eq:pulse-bounds} implies \(\abs{p_T(E)}^n \le 3^6\) and \((T E)^3 \abs{p_T(E)}^n \le 3^6\), so \(\norm{q(p_T^n) v_x} \le 8 \cdot 3^6 C_0 T^{-2}\). By Cauchy--Schwarz, each of the three terms in~\eqref{eq:lamp-id} satisfies \(\abs{\calI_{v_x, v_y}(w_{T, n} e_t)} \le (8 \cdot 3^6 C_0)^2 T^{-4}\), and~\eqref{eq:lamp-id} gives~\eqref{eq:lamp-near}.

Finally, for \(T \ge 1\), split the sum in~\eqref{eq:radial-moment} at the box \(D_{\lceil c_1 T \rceil}\) with \(c_1 = 2(3 R + 1) + 12 w_R(M)\). Inside the box there are at most \(4 (c_1 + 2)^2 T^2\) sites, each with \((1 + d_\infty(0, x))^k \le ((c_1 + 2) T)^k\) and \(\abs{D_{L_T}(x)} \le 10(8 \cdot 3^6 C_0)^2 T^{-5}\), contributing at most \(O(T^{k - 3})\). Outside the box,~\eqref{eq:lamp-signal-bound} and~\eqref{eq:im-far} bound \(\abs{D_{L_T}(x)}\) by \(T^{-1}\) times a fixed rapidly summable function, contributing at most \(O(T^{-1}) \le O(T^{k - 3})\) since \(k \ge 2\) and \(T \ge 1\).
\end{proof}

\subsection{Longitudinal Ward identity}\label{subsec:ward}

For any rapidly summable neutral kernel \(D : \Z^2 \to \R\) (\(\sum_z D(z) = 0\)) and direction \(u \in \R^2\), define the directional second-moment functional
\begin{equation}\label{eq:moment-func}
  \calM(D, u) = -\frac{1}{2} \sum_{z \in \Z^2} (u \cdot z)^2 D(z).
\end{equation}
Thus \(F_\nu(u) = \calM(D_{W_{1/\nu}}, u)\).

\begin{lemma}[Energy-cutoff Ward identity]\label{lem:longitudinal}
Let a plane system (\(L = 0\)) satisfy~\eqref{eq:uniform}. For every \(\nu > 0\), every \(n \in \Nat\), and every real profile \(f : \Z^2 \to \R\),
\begin{equation}\label{eq:ward-form}
  \mathcal{K}_\nu(n, f)
  = \RePart \ip{w_n(f)}{q(W_{1/\nu}) w_n(f)}
  = \sum_{x, y \in D_n} f_x f_y D_{W_{1/\nu}}(y - x),
\end{equation}
where \(w_n(f) = \sum_{x \in D_n} f_x v_x\). Consequently, for every \(u \in \R^2\) and \(p \ne 0\),
\begin{equation}\label{eq:probe-limit}
  \lim_{n \to \infty} \mathcal{L}_n(\nu, u, p)
  = \frac{1}{p^2} \sum_{z \in \Z^2} \cos(p\, u \cdot z)\, D_{W_{1/\nu}}(z),
  \qquad
  \lim_{p \to 0} \lim_{n \to \infty} \mathcal{L}_n(\nu, u, p) = F_\nu(u).
\end{equation}
Furthermore, if \(f_1, f_2, f_3 : \R \to \R\) are admissible bounded Borel functions whose kernels \(D_{f_j}\) are translation-invariant, rapidly summable, and neutral, and if \(f_1(E) \le c_2 f_2(E) + c_3 f_3(E)\) for all \(E \ge 0\), then
\begin{equation}\label{eq:moment-order}
  \calM(D_{f_1}, u) \le c_2 \calM(D_{f_2}, u) + c_3 \calM(D_{f_3}, u) \qquad (\forall u \in \R^2).
\end{equation}
In particular, \(F_\nu(u) \ge 0\) and \(F_\nu(u) \le F_\mu(u)\) whenever \(0 < \nu \le \mu\).
\end{lemma}

\begin{proof}
Set \(X = Q_n(f) \in \calA_{0, n}\) and \(Y = [H_{0, n + R}, X]\), so \(J_n(f) = -\ii Y\) and \(T_n(f) = [\ii X, -\ii Y]\). Since \(X\) and \(H_{0, n + R}\) are self-adjoint, \(\RePart \omega(T_n(f)) = 2 \RePart \ip{X\Omega}{Y\Omega}\), while the phase \(-\ii\) drops out of the quadratic form \(\ip{J_n(f)\Omega}{q(G_\nu) J_n(f)\Omega} = \ip{Y\Omega}{q(G_\nu) Y\Omega}\). By~\eqref{eq:heisenberg}, \(t \mapsto P_s \tau_t(X)\Omega = P_s U(t) X\Omega\) has derivative at \(t = 0\) equal both to \(\ii P_s Y\Omega\) and to \(\ii D_s X\Omega\), whence \(P_s Y\Omega = D_s X\Omega\) for every \(s \ge 0\). On the spectral subspace \(P_s \calH\), the algebraic identity \(2 E - E^2 G_\nu(E) = 2 E \nu^2 / (E^2 + \nu^2) = W_{1/\nu}(E)\) yields
\begin{equation*}
  2 \RePart \ip{P_s X\Omega}{P_s Y\Omega}
  - \RePart \ip{P_s Y\Omega}{q(G_\nu) P_s Y\Omega}
  = \RePart \ip{P_s X\Omega}{q(W_{1/\nu}) P_s X\Omega}.
\end{equation*}
Letting \(s \to \infty\) via strong exhaustion proves the first equality of~\eqref{eq:ward-form}, because \(W_{1/\nu}(0) = 0\) allows subtracting \(\sum_{x \in D_n} f_x \rho\,\Omega\) from \(X\Omega\) without changing the quadratic form. The second equality follows from~\eqref{eq:kernel-stationary}.

Summing~\eqref{eq:ward-form} over \(f_x = \cos(p\, u \cdot x)\) and \(f_x = \sin(p\, u \cdot x)\) gives the real trigonometric factor \(\cos(p\, u \cdot (y - x))\). Reindexing by \(z = y - x\) weights each displacement \(z \in \Z^2\) by the overlap ratio \(\abs{D_n \cap (D_n - z)} / \abs{D_n} \in [0, 1]\), which converges to \(1\) as \(n \to \infty\). Dominated convergence against \(\abs{D_{W_{1/\nu}}(z)}\) yields the first limit in~\eqref{eq:probe-limit}. By neutrality~\eqref{eq:row-zero}, we may subtract \(1\) from \(\cos(p\, u \cdot z)\); since \(\abs{(\cos(p\, u \cdot z) - 1)/p^2} \le (u \cdot z)^2 / 2\) and \(D_{W_{1/\nu}}\) has finite second moment, dominated convergence as \(p \to 0\) gives the second limit in~\eqref{eq:probe-limit}.

The exact same bulk and small-\(p\) limits evaluate \(\calM(D_{f_j}, u)\) as the iterated limit of the positive-preserving finite quadratic forms \(\RePart \ip{w_n(\cos)}{q(f_j) w_n(\cos)} + \RePart \ip{w_n(\sin)}{q(f_j) w_n(\sin)}\) divided by \(\abs{D_n} p^2\), which proves~\eqref{eq:moment-order}. Positivity \(W_T(E) \ge 0\) and monotonicity \(W_{1/\nu}(E) \le W_{1/\mu}(E)\) for \(0 < \nu \le \mu\) then imply \(0 \le F_\nu(u) \le F_\mu(u)\).
\end{proof}

\subsection{Direct comparison with a uniform Peierls field}\label{subsec:peierls}

To rule out any ambiguity between longitudinal extrapolation and direct zero-momentum driving, we now equate \(\lim_{n \to \infty} \calP_n(\nu, u)\) directly to \(F_\nu(u)\) without assuming translation invariance of individual current correlations.

\begin{proof}[Proof of Theorem~\ref{thm:uniform-kernel}]
Lemma~\ref{lem:longitudinal} already establishes absolute convergence of \(F_\nu(u)\), the longitudinal limit, and~\eqref{eq:F-order}. It remains to prove \(\lim_{n \to \infty} \calP_n(\nu, u) = F_\nu(u)\) for fixed \(\nu > 0\) and \(u \in \R^2\).

For anchors \(z, w \in \Z^2\) and sites \(x, y \in \Z^2\), put \(J_{zx} = [h_z, -\ii n_x]\) and define the elementary current--contact entry
\begin{equation}\label{eq:entry-def}
  b_{zw}(x, y)
  = \ind{z = w} \RePart \omega\bigl([\ii n_x, J_{wy}]\bigr)
    - \RePart \ip{J_{zx}\Omega}{q(G_\nu) J_{wy}\Omega}.
\end{equation}
Because \([h_z, n_x] = 0\) outside \(B_R(z)\) and \([n_x, n_y] = 0\), the entry \(b_{zw}(x, y)\) vanishes unless \(x \in B_R(z)\) and \(y \in B_R(w)\). Moreover, termwise charge conservation \([h_z, \sum_{x \in B_R(z)} n_x] = 0\) gives
\begin{equation}\label{eq:entry-neutral}
  \sum_{x \in B_R(z)} b_{zw}(x, y) = 0,
  \qquad
  \sum_{y \in B_R(w)} b_{zw}(x, y) = 0
\end{equation}
for all \(z, w, x, y \in \Z^2\).

Consider on \(D_{n + R}\) the bilinear combination of three longitudinal Kubo tests~\eqref{eq:kubo-def} cut to \(D_n\):
\begin{equation}\label{eq:curv-comb}
  \mathcal{C}_\nu(n, u)
  = \mathcal{K}_\nu(n, d) - \frac{1}{4}\Bigl(\mathcal{K}_\nu(n, d^2 + 1) - \mathcal{K}_\nu(n, d^2 - 1)\Bigr),
\end{equation}
where \(d_x = u \cdot x\). On the density side, substituting~\eqref{eq:ward-form} into~\eqref{eq:curv-comb} simplifies the coefficient of \(D_{W_{1/\nu}}(y - x)\) to
\begin{equation*}
  d_x d_y - \frac{1}{4}\Bigl((d_x^2 + 1)(d_y^2 + 1) - (d_x^2 - 1)(d_y^2 - 1)\Bigr)
  = -\frac{1}{2}(d_y - d_x)^2.
\end{equation*}
Dividing \(\mathcal{C}_\nu(n, u)\) by \(\abs{D_{n + R}}\), the overlap weights \(\abs{D_n \cap (D_n - z)} / \abs{D_{n + R}}\) are bounded by \(1\) and converge to \(1\) for every fixed \(z \in \Z^2\), so dominated convergence against \((u \cdot z)^2 \abs{D_{W_{1/\nu}}(z)}\) yields
\begin{equation}\label{eq:curv-limit}
  \lim_{n \to \infty} \frac{\mathcal{C}_\nu(n, u)}{\abs{D_{n + R}}} = F_\nu(u).
\end{equation}

On the current side, expanding~\eqref{eq:curv-comb} via~\eqref{eq:kubo-def} expresses \(\mathcal{C}_\nu(n, u)\) as a double sum over anchors \(z, w \in D_{n + R}\) of the block terms
\begin{equation*}
  \widetilde{\mathcal{P}}_{zw}^{(n)} = \sum_{x \in D_n} \sum_{y \in D_n} \left(-\frac{1}{2}(d_y - d_x)^2\right) b_{zw}(x, y),
\end{equation*}
whereas \(\abs{D_{n + R}}\,\calP_{n + R}(\nu, u)\) is the double sum over the identical set \(z, w \in D_{n + R}\) of
\begin{equation*}
  \mathcal{P}_{zw} = \sum_{x \in B_R(z)} \sum_{y \in B_R(w)} (d_x - d_z)(d_y - d_w)\, b_{zw}(x, y).
\end{equation*}
For \(n \ge R\), whenever both \(z\) and \(w\) lie in the interior box \(D_{n - R}\), we have \(B_R(z) \subseteq D_n\) and \(B_R(w) \subseteq D_n\). Because the difference
\begin{equation*}
  -\frac{1}{2}(d_y - d_x)^2 - (d_x - d_z)(d_y - d_w)
\end{equation*}
is a sum of a function of \(x\) alone (holding \(z, w\) fixed) and a function of \(y\) alone, the neutrality relations~\eqref{eq:entry-neutral} force \(\widetilde{\mathcal{P}}_{zw}^{(n)} = \mathcal{P}_{zw}\) identically for all \(z, w \in D_{n - R}\).

Every remaining pair \((z, w) \in D_{n + R}^2 \setminus D_{n - R}^2\) has at least one anchor in the boundary rim \(D_{n + R} \setminus D_{n - R}\). Since \(G_\nu = \nu^{-2} W_{1/\nu}\) and \(\norm{J_{zx}} \le 2 J^2\), the spatial estimate~\eqref{eq:im-far} combined with~\eqref{eq:ward-signal-bound} supplies a rapidly summable function \(g_0 : \Z^2 \to [0, \infty)\) depending only on \(w - z\) (at fixed \(\nu, u\)) such that \(\abs{b_{zw}(x, y)} \le g_0(w - z)\) uniformly in \(z, w, x, y\). Because \(b_{zw}(x, y) = 0\) outside \(B_R(z) \times B_R(w)\), both quadratic weights on the support are bounded by a constant times \((1 + d_\infty(z, w))^2\), producing a single summable majorant \(g(w - z) \ge 0\) with \(\abs{\mathcal{P}_{zw} - \widetilde{\mathcal{P}}_{zw}^{(n)}} \le g(w - z)\). Taking \(n = k + R\) gives
\begin{equation}\label{eq:rim-bound}
  \left\lvert \calP_{k + 2 R}(\nu, u) - \frac{\mathcal{C}_\nu(k + R, u)}{\abs{D_{k + 2 R}}} \right\rvert
  \le 2\,\frac{\abs{D_{k + 2 R}} - \abs{D_k}}{\abs{D_{k + 2 R}}} \sum_{z \in \Z^2} g(z) \xrightarrow[k \to \infty]{} 0.
\end{equation}
Combining~\eqref{eq:curv-limit} and~\eqref{eq:rim-bound} proves \(\lim_{n \to \infty} \calP_n(\nu, u) = F_\nu(u)\).
\end{proof}

%% file: upper_window.tex
\section{Infrared Bounds on Planar Charge Fluctuations}\label{sec:upper-window}

In this section we remain entirely in the infinite plane (\(L = 0\)) under~\eqref{eq:uniform} and the one-site low-energy vector bound \(\norm{P_s v_x} \le C_0 s^2\) (\(s > 0\)). First we prove Theorem~\ref{thm:upper} by a dyadic inverse-frequency halving recursion that needs no cylinder geometry or filling hypothesis. Second we construct an explicit discrete piecewise-quartic window whose autocorrelation has a controlled fourth-order remainder, and prove that if the trace slope \(T \tr F_{1/T}(0)\) vanishes along a filter, then the six-fold filtered square charge vanishes uniformly over all window centers.

\subsection{Dyadic inverse-frequency halving recursion}\label{subsec:upper-bound}

For \(T > 0\) and \(u \in \R^2\), set \(H_u(T) = F_{1/T}(u) = \calM(D_{W_T}, u)\) and \(H_u^{\mathrm{av}}(T) = \calM(D_{L_T}, u)\). Since \((u \cdot z)^2 \le (\abs{u_1} + \abs{u_2})^2 (1 + d_\infty(0, z))^2\), Proposition~\ref{prop:rapid-moments}(2) at \(k = 2\) bounds the compact-time second moment by \(H_u^{\mathrm{av}}(T) \le b(u) / T\) for all \(T \ge 1\), where \(b(u) = (\abs{u_1} + \abs{u_2})^2 B_2\) (which conservatively drops the factor \(1/2\) in~\eqref{eq:moment-func}). To pass this decay to the full Ward kernel \(W_T\) without approximating the resolvent uniformly at high energy, we split the spectrum at the threshold \(T E = 4\).

\begin{lemma}[Pointwise spectral inequalities]\label{lem:spectral-split}
For all \(T > 0\), \(M \ge 1\), and \(E \ge 0\),
\begin{equation}\label{eq:ward-split}
  L_T(E) \le 9^6 W_T(E), \qquad
  W_{T/M}(E) \le M^2 W_T(E), \qquad
  W_T(E) \le 64 L_{T/4}(E) + \frac{1}{3} W_{T/2}(E).
\end{equation}
\end{lemma}

\begin{proof}
For the first inequality,~\eqref{eq:pulse-bounds} gives \((1 + (T E)^2) \abs{p_T(E)}^{12} \le (1 + (T E)^2)^6 \abs{p_T(E)}^{12} \le 9^6\); multiplying by \(2 E / (1 + (T E)^2)\) yields \(L_T(E) \le 9^6 W_T(E)\). For the second, \(M^2 (1 + (T E / M)^2) = M^2 + (T E)^2 \ge 1 + (T E)^2\) because \(M \ge 1\). For the third, if \(T E \le 4\) then \(((T / 4) E)^2 \le 1\), so~\eqref{eq:pulse-bounds} gives \(\abs{p_{T/4}(E)}^2 \ge 1/2\) and hence \(64 \abs{p_{T/4}(E)}^{12} \ge 1\), yielding \(W_T(E) \le 2 E \le 64 L_{T/4}(E)\). If instead \(T E \ge 4\), then \((T E)^2 \ge 16\), so \(3(1 + (T E / 2)^2) = 3 + \frac{3}{4}(T E)^2 \le 1 + (T E)^2\), which gives \(W_T(E) \le \frac{1}{3} W_{T/2}(E)\).
\end{proof}

Figure~\ref{fig:multipliers}(a) displays the proof splitting threshold \(T E = 4\) in the third inequality of~\eqref{eq:ward-split} (note that the curves \(T W_T\) and \(\frac{1}{3} T W_{T/2}\) cross earlier at \(T E = \sqrt{8}\)), together with the discrete piecewise-quartic window profile and localization collars of Sections~\ref{subsec:window} and~\ref{sec:transfer}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Log-log spectral multiplier comparison (APS Style C2)
% Plot frame: x in [1.10, 7.95] for log10(TE) in [-1, 2]
%             y in [0.90, 5.55] for log10(val) in [-2, 3]
% =========================================================================
\begin{scope}
  \clip (1.10,0.90) rectangle (7.95,5.55);
  \fill[white] (1.10,0.90) rectangle (7.95,5.55);

  % Vertical proof splitting threshold at TE = 4 (x = 4.76)
  \draw[prlslate!70,line width=0.6pt,densely dotted] (4.76,0.90) -- (4.76,5.55);

  % 64 * T * L_{T/4}(E) (vermilion dashed, exact exit at y=10^-2: t=18.713, x=6.288)
  \draw[prlverm,line width=1.05pt,densely dashed]
    (1.100,3.790) -- (1.328,3.883) -- (1.557,3.975) -- (1.785,4.068) -- (2.013,4.161)
    -- (2.242,4.254) -- (2.470,4.346) -- (2.698,4.438) -- (2.927,4.529) -- (3.155,4.619)
    -- (3.383,4.708) -- (3.612,4.794) -- (3.840,4.875) -- (4.068,4.951) -- (4.297,5.016)
    -- (4.525,5.064) -- (4.753,5.086) -- (4.982,5.066) -- (5.210,4.977) -- (5.438,4.777)
    -- (5.667,4.393) -- (5.847,3.875) -- (5.895,3.694) -- (6.000,3.204) -- (6.133,2.360)
    -- (6.222,1.601) -- (6.288,0.900);

  % Exact (1/3) * T * W_{T/2}(E) (plum dash-dot)
  \draw[prlpurple,line width=1.05pt,dash dot]
    (1.10,1.67) -- (1.44,1.80) -- (1.79,1.94) -- (2.13,2.08) -- (2.47,2.21)
    -- (2.81,2.33) -- (3.16,2.44) -- (3.50,2.53) -- (3.84,2.59) -- (4.18,2.59)
    -- (4.52,2.56) -- (4.87,2.48) -- (5.21,2.37) -- (5.55,2.25) -- (5.89,2.12)
    -- (6.24,1.99) -- (6.58,1.85) -- (6.92,1.71) -- (7.27,1.57) -- (7.61,1.44)
    -- (7.95,1.30);

  % Exact T * W_T(E) (PRL blue solid)
  \draw[prlblue,line width=1.2pt]
    (1.10,2.11) -- (1.44,2.24) -- (1.79,2.37) -- (2.13,2.50) -- (2.47,2.61)
    -- (2.81,2.70) -- (3.16,2.75) -- (3.50,2.76) -- (3.84,2.72) -- (4.18,2.64)
    -- (4.52,2.54) -- (4.87,2.42) -- (5.21,2.29) -- (5.55,2.15) -- (5.89,2.01)
    -- (6.24,1.88) -- (6.58,1.74) -- (6.92,1.60) -- (7.27,1.46) -- (7.61,1.32)
    -- (7.95,1.18);

  % Crossover point dot at TE = 4 on T*W_T
  \fill[prlblue] (4.76,2.46) circle (1.6pt);
  \node[anchor=west,font=\scriptsize,text=prlslate] at (4.84,1.16) {\(T E = 4\)};

  % Borderless inline legend in empty upper-right pocket (clear of red curve and right ticks)
  \draw[prlverm,densely dashed,line width=1.05pt] (5.78,5.24) -- (6.12,5.24);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlverm,inner sep=0pt]
    at (6.18,5.24) {\(64\,T L_{T/4}(E)\)};
  \draw[prlblue,line width=1.2pt] (5.78,4.90) -- (6.12,4.90);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlblue,inner sep=0pt]
    at (6.18,4.90) {\(T W_T(E)\)};
  \draw[prlpurple,dash dot,line width=1.05pt] (5.78,4.56) -- (6.12,4.56);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlpurple,inner sep=0pt]
    at (6.18,4.56) {\(\frac{1}{3}T W_{T/2}(E)\)};
\end{scope}

% 4-sided 0.7pt black frame with inward ticks on all 4 sides
\draw[black,line width=0.7pt] (1.10,0.90) rectangle (7.95,5.55);
\foreach \tx/\tl in {1.10/-1, 3.38/0, 5.67/1, 7.95/2} {
  \draw[black,line width=0.55pt] (\tx,0.90) -- (\tx,1.03);
  \draw[black,line width=0.55pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.90) {\(10^{\tl}\)};
}
\foreach \tx in {2.24,4.53,6.81} {
  \draw[black,line width=0.4pt] (\tx,0.90) -- (\tx,0.98);
  \draw[black,line width=0.4pt] (\tx,5.55) -- (\tx,5.47);
}
\foreach \ty/\tl in {0.90/-2, 1.83/-1, 2.76/0, 3.69/1, 4.62/2, 5.55/3} {
  \draw[black,line width=0.55pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.55pt] (7.95,\ty) -- (7.82,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(10^{\tl}\)};
}
\foreach \ty in {1.365, 2.295, 3.225, 4.155, 5.085} {
  \draw[black,line width=0.4pt] (1.10,\ty) -- (1.18,\ty);
  \draw[black,line width=0.4pt] (7.95,\ty) -- (7.87,\ty);
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.16,5.51) {(a)};
\node[font=\footnotesize] at (4.52,0.28) {Dimensionless energy \(T E\)};
\node[rotate=90,font=\footnotesize] at (0.28,3.22) {Scaled multiplier};

% =========================================================================
% PANEL (b): Frameless pure-white discrete bump & nested localization collars
% Area: x in [8.55, 15.65], y in [0.55, 5.55] (NO outer box)
% =========================================================================
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.55,5.51) {(b)};

% Top sub-schematic: Exact bump w(s) = (1 - s^2)_+^2 on [-1, 1]
\begin{scope}[shift={(8.85,3.55)}]
  % Axes
  \draw[prlslate,line width=0.65pt,->] (-0.15,0.00) -- (5.35,0.00);
  \draw[prlslate,line width=0.65pt,->] (2.60,-0.08) -- (2.60,1.58);
  % Fill under bump
  % Map s in [-1, 1] -> x = 2.60 + 2.10*s; val in [0, 1] -> y = 1.32*val
  \fill[prlbluefill]
    (0.50,0.00) -- (0.71,0.05) -- (0.92,0.17) -- (1.13,0.34) -- (1.34,0.54)
    -- (1.55,0.74) -- (1.76,0.93) -- (1.97,1.09) -- (2.18,1.22) -- (2.39,1.29)
    -- (2.60,1.32) -- (2.81,1.29) -- (3.02,1.22) -- (3.23,1.09) -- (3.44,0.93)
    -- (3.65,0.74) -- (3.86,0.54) -- (4.07,0.34) -- (4.28,0.17) -- (4.49,0.05)
    -- (4.70,0.00) -- cycle;
  \draw[prlblue,line width=1.1pt]
    (0.50,0.00) -- (0.71,0.05) -- (0.92,0.17) -- (1.13,0.34) -- (1.34,0.54)
    -- (1.55,0.74) -- (1.76,0.93) -- (1.97,1.09) -- (2.18,1.22) -- (2.39,1.29)
    -- (2.60,1.32) -- (2.81,1.29) -- (3.02,1.22) -- (3.23,1.09) -- (3.44,0.93)
    -- (3.65,0.74) -- (3.86,0.54) -- (4.07,0.34) -- (4.28,0.17) -- (4.49,0.05)
    -- (4.70,0.00);
  % Ticks at -2r, -r, 0, r, 2r
  \foreach \sx/\sl in {0.50/{-2r}, 1.55/{-r}, 3.65/{r}, 4.70/{2r}} {
    \draw[prlslate,line width=0.5pt] (\sx,-0.06) -- (\sx,0.06);
    \node[below=1.5pt,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate] at (\sx,-0.04) {\(\sl\)};
  }
  \node[anchor=south,font=\scriptsize,text=prlblue] at (2.60,1.58)
    {\(w_r(j) = \max\bigl(1 - (j/(2r))^2, 0\bigr)^2\)};
\end{scope}

% Subtle divider
\draw[prlslate!30,line width=0.45pt] (8.75,3.06) -- (15.55,3.06);

% Bottom sub-schematic: Nested squares B_{2r} c B_{4r} c B_{4r+R} inside band
\begin{scope}[shift={(8.70,0.72)}]
  % Outer band strip |j| <= b0
  \draw[prlslate!60,line width=0.65pt,densely dashed] (0.08,0.00) -- (0.08,2.10);
  \draw[prlslate!60,line width=0.65pt,densely dashed] (2.82,0.00) -- (2.82,2.10);
  % B_{4r+R}(x) algebra box (plum dashed)
  \draw[prlpurple,line width=0.85pt,densely dashed] (0.42,0.15) rectangle (2.48,1.95);
  % B_{4r}(x) anchor box (blue solid)
  \fill[prlbluefill!50] (0.66,0.36) rectangle (2.24,1.74);
  \draw[prlblue,line width=0.95pt] (0.66,0.36) rectangle (2.24,1.74);
  % B_{2r}(x) window support (vermilion solid)
  \fill[white] (1.00,0.66) rectangle (1.90,1.44);
  \draw[prlverm,line width=1.0pt] (1.00,0.66) rectangle (1.90,1.44);
  \fill[prlverm] (1.45,1.05) circle (1.3pt);
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlverm] at (1.45,0.84) {\(B_{2r}(x)\)};

  % Clean labels on right side
  \node[anchor=west,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=prlverm] at (3.08,1.78)
    {Window support \(B_{2r}(x)\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=prlblue] at (3.08,1.38)
    {Anchor box \(B_{4r}(x)\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=prlpurple] at (3.08,0.98)
    {Algebra \(\calA_{x,\,4r+R}\) (side \(\le \delta L\))};
  \node[anchor=west,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=prlslate] at (3.08,0.54)
    {Horizon \(6 c L \le r / (v_R(M) + 1)\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=prlslate] at (3.08,0.16)
    {Collar fit \(6 r + R \le b_0\)};
\end{scope}
\end{tikzpicture}
\caption{Spectral-multiplier splitting threshold and discrete localization scales.
\textbf{(a)}~Log-log plot of the dimensionless Ward multiplier \(T W_T(E) = 2 T E / (1 + (T E)^2)\) (blue solid curve) against the two terms of the pointwise upper bound~\eqref{eq:ward-split}: the compact-time six-fold filter \(64\,T L_{T/4}(E)\) (vermilion dashed curve) dominates for \(T E \le 4\) before decaying with a \((T E)^{-11}\) envelope, while the halved-inverse-frequency Ward kernel \(\frac{1}{3} T W_{T/2}(E)\) (plum dash-dotted curve) crosses above \(T W_T(E)\) at \(T E = \sqrt{8}\) and remains strictly above \(T W_T(E)\) for all \(T E \ge 4\) (vertical dotted proof splitting threshold), closing the dyadic recursion~\eqref{eq:halving-rec}.
\textbf{(b)}~Top: profile of the discrete piecewise-quartic weight \(w_r(j) = \max(1 - (j/(2r))^2, 0)^2\) supported on \([-2 r, 2 r]\). Bottom: nested localization collars \(B_{2r}(x) \subseteq B_{4r}(x) \subseteq B_{4r+R}(x)\); under the light-cone horizon \(6 c L \le r / (v_R(M) + 1)\), the geometric bounds \(2(4 r + R) + 1 \le \delta L\) and \(4(4 r + 2 R) < L\) keep the localized square inside a cuttable contiguity window, while the center bound \(\abs{x_1} + 4 r + R \le b_0\) (for example \(\abs{x_1} \le 2 r\) and \(6 r + R \le b_0\)) confines it inside the first winding band \(\abs{j} \le b_0\).}
\label{fig:multipliers}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Fix a direction \(u \in \R^2\). By Lemma~\ref{lem:longitudinal} and Lemma~\ref{lem:spectral-split}, \(H_u(T) \ge 0\) is nonincreasing in \(T > 0\) and obeys
\begin{equation}\label{eq:halving-rec}
  H_u(T) \le 64 H_u^{\mathrm{av}}(T / 4) + \frac{1}{3} H_u(T / 2)
  \qquad (\forall T > 0).
\end{equation}
For \(T \ge 4\), we have \(T / 4 \ge 1\), so Proposition~\ref{prop:rapid-moments}(2) gives \(H_u^{\mathrm{av}}(T / 4) \le 4 b(u) / T\). Multiplying~\eqref{eq:halving-rec} by \(T\) produces
\begin{equation}\label{eq:TH-rec}
  T H_u(T) \le 256 b(u) + \frac{2}{3} \cdot \frac{T}{2} H_u(T / 2)
  \qquad (\forall T \ge 4).
\end{equation}
Set \(B(u) = 1 + 4 H_u(1) + 768 b(u) > 0\). For \(T \in [1, 4]\), monotonicity gives \(T H_u(T) \le 4 H_u(1) \le B(u)\). For \(T \ge 4\),~\eqref{eq:TH-rec} gives \(T H_u(T) \le B(u)/3 + (2/3)(T/2)H_u(T/2)\). By induction on \(\lceil T \rceil\), every \(T \ge 1\) obeys \(T H_u(T) \le B(u)\). Setting \(T = \nu^{-1}\) yields \(0 \le F_\nu(u) \le B(u)\nu\) for all \(\nu \in (0, 1]\), and letting \(\nu \downarrow 0\) proves \(D_u = \lim_{\nu \downarrow 0} F_\nu(u) = 0\).
\end{proof}

\needspace{7\baselineskip}
\subsection{Discrete piecewise-quartic window}\label{subsec:window}

To control large square charges from the trace of the second moment without introducing uncontrolled finite-wavelength errors, we construct a discrete window whose autocorrelation matches its second-order expansion up to an explicit fourth-order remainder. For any integer \(r \ge 1\), define
\begin{equation}\label{eq:window-def}
  w_r(j) = \max\left(1 - \left(\frac{j}{2 r}\right)^2,\; 0\right)^2,
  \qquad
  f_r(z) = w_r(z_1) w_r(z_2),
  \qquad
  V_r = \sum_{z \in B_{2 r}(0)} f_r(z),
\end{equation}
and the centered window charge at site \(x \in \Z^2\),
\begin{equation}\label{eq:panel-def}
  X_{r, x} = \sum_{z \in B_{2 r}(0)} f_r(z)\bigl(n_{x + z} - \rho\,\Id\bigr) \in \calA_{x, 2 r}.
\end{equation}
Because \(w_r(j) \in [0, 1]\) vanishes for \(\abs{j} > 2 r\) and satisfies \(w_r(j) \ge 9/16 \ge 1/2\) for \(\abs{j} \le r\), its one-dimensional mass lies in \([r, 5 r]\), giving
\begin{equation}\label{eq:V-bounds}
  r^2 \le V_r \le 25 r^2, \qquad \abs{B_{2 r}(0)} = (4 r + 1)^2 \le 25 r^2.
\end{equation}

For any finitely supported sequence \(w : \Z \to \R\), denote its forward difference by \((\Delta w)(j) = w(j + 1) - w(j)\), its central second difference by \((\Delta_{\mathrm{c}}^2 w)(j) = w(j + 1) - 2 w(j) + w(j - 1)\), and its discrete autocorrelation by \(a_w(k) = \sum_{j \in \Z} w(j) w(j + k)\). Discrete summation by parts yields
\begin{equation}\label{eq:ac-ibp}
  \Delta_{\mathrm{c}}^2 a_w(k) = -a_{\Delta w}(k),
  \qquad
  \abs{a_w(k)} \le a_w(0).
\end{equation}
By elementary summation of increments, any even sequence \(g : \Z \to \R\) with \(\abs{\Delta_{\mathrm{c}}^2 g(j)} \le C\) for all \(j \in \Z\) satisfies \(\abs{g(k) - g(0)} \le C k^2 / 2\) for all \(k \in \Z\). Applying this once to \(a_w\) gives \(\abs{a_w(k) - a_w(0)} \le a_{\Delta w}(0) k^2 / 2\), and applying it first to \(a_{\Delta w}\) (getting \(\abs{a_{\Delta w}(j) - a_{\Delta w}(0)} \le a_{\Delta^2 w}(0) j^2 / 2\)) and summing twice yields the fourth-order Taylor bound
\begin{equation}\label{eq:1d-fourth}
  \left\lvert a_w(k) - a_w(0) + \frac{k^2}{2}\, a_{\Delta w}(0) \right\rvert
  \le \frac{k^4}{4}\, a_{\Delta^2 w}(0)
  \qquad (\forall k \in \Z).
\end{equation}

For the quartic bump \(b(s) = \max(1 - s^2, 0)^2\), direct case analysis inside \(\abs{s} + h \le 1\) and near the boundary \(\abs{s} \ge 1 - 2 h\) shows \(\abs{b(s + h) - b(s)} \le 32 h\) and \(\abs{b(s + h) - 2 b(s) + b(s - h)} \le 64 h^2\) for all \(h \in [0, 1]\). Setting \(h = 1 / (2 r)\) and noting that \(w_r\), \(\Delta w_r\), and \(\Delta^2 w_r\) each have at most \(4 r + 5 \le 9 r\) nonzero entries yields
\begin{equation}\label{eq:ac-constants}
  a_{w_r}(0) \le 9 r, \qquad
  a_{\Delta w_r}(0) \le \frac{9{,}216}{r}, \qquad
  a_{\Delta^2 w_r}(0) \le \frac{36{,}864}{r^3},
\end{equation}
and hence the gradient coefficient \(\gamma_r := a_{w_r}(0) a_{\Delta w_r}(0)\) satisfies \(0 \le \gamma_r \le 82{,}944\).

\begin{proposition}[Two-dimensional fourth-order window expansion]\label{prop:window-expand}
For every integer \(r \ge 1\) and every rapidly summable neutral kernel \(D : \Z^2 \to \R\) (\(\sum_z D(z) = 0\)),
\begin{equation}\label{eq:2d-expand}
  \left\lvert
    \sum_{x, y \in B_{2 r}(0)} f_r(x) f_r(y) D(y - x)
    - \gamma_r \bigl(\calM(D, e_1) + \calM(D, e_2)\bigr)
  \right\rvert
  \le \frac{22{,}000{,}000}{r^2}\, \calM_4(D).
\end{equation}
In particular, if \(D = D_f\) for a nonnegative admissible \(f\) with \(\calM(D_f, e_j) \ge 0\), then
\begin{equation}\label{eq:window-upper}
  \sum_{x, y \in B_{2 r}(0)} f_r(x) f_r(y) D_f(y - x)
  \le 82{,}944 \bigl(\calM(D_f, e_1) + \calM(D_f, e_2)\bigr)
      + \frac{22{,}000{,}000}{r^2}\, \calM_4(D_f).
\end{equation}
\end{proposition}

\begin{proof}
The two-dimensional autocorrelation factors as \(a_{f_r}(z) = a_{w_r}(z_1) a_{w_r}(z_2)\). Writing \(e_1(j) = a_{w_r}(j) - a_{w_r}(0) + \frac{1}{2} j^2 a_{\Delta w_r}(0)\), we have the exact identity
\begin{align*}
  a_{f_r}(z)
  &- \Biggl(a_{w_r}(0)^2 - \frac{\gamma_r}{2}(z_1^2 + z_2^2)\Biggr) \\
  &= \bigl(a_{w_r}(z_1) - a_{w_r}(0)\bigr)\bigl(a_{w_r}(z_2) - a_{w_r}(0)\bigr)
     + a_{w_r}(0)\bigl(e_1(z_1) + e_1(z_2)\bigr).
\end{align*}
Using~\eqref{eq:1d-fourth} and~\eqref{eq:ac-constants} together with \(\abs{z_j} \le 1 + d_\infty(0, z)\), the first term is bounded by \((4{,}608 / r)^2 (1 + d_\infty(0, z))^4\) and the second by \(9 r \cdot 2(9{,}216 / r^3)(1 + d_\infty(0, z))^4\). Since \(4{,}608^2 + 18 \cdot 9{,}216 = 21{,}399{,}552 \le 22{,}000{,}000\), multiplying by \(D(z)\) and summing over \(z \in \Z^2\) (using neutrality \(\sum_z D(z) = 0\) to drop the constant term \(a_{w_r}(0)^2\)) yields~\eqref{eq:2d-expand}. Bound~\eqref{eq:window-upper} follows immediately from \(\gamma_r \le 82{,}944\).
\end{proof}

\subsection{Uniform vanishing of plane square charges}\label{subsec:plane-quiet}

Introduce the dimensionless trace ratio
\begin{equation}\label{eq:trace-indicator}
  I(T) := T\,\tr F_{1/T}(0) = T\bigl(F_{1/T}(e_1) + F_{1/T}(e_2)\bigr) \ge 0
  \qquad (T > 0).
\end{equation}

\begin{proposition}[Vanishing filtered plane square charges]\label{prop:plane-quiet}
Under~\eqref{eq:uniform} and \(\norm{P_s v_x} \le C_0 s^2\) (\(s > 0\)), let \(\ell_0 > 0\) and \(c > 0\). Let \(\mathcal{F}\) be any filter on an index set \(I\) along which scales \(T_i \to \infty\) and integer radii \(r_i \in \Nat\) satisfy \(\ell_0 T_i \le r_i \le T_i\) eventually along \(\mathcal{F}\) and \(\lim_{\mathcal{F}} I(T_i) = 0\). Then
\begin{equation}\label{eq:plane-quiet}
  \lim_{\mathcal{F}} \sup_{x \in \Z^2} \bigl\lVert \calB_{c T_i}(X_{r_i, x})\Omega \bigr\rVert = 0.
\end{equation}
\end{proposition}

\begin{proof}
Fix any free parameters \(\varepsilon > 0\) and \(M \ge \max(1, 1/c)\), and consider any index \(i\) with \(T = T_i \ge M\) and \(\ell_0 T \le r = r_i \le T\). Set \(s = T / M \le c T\). By~\eqref{eq:blur-vac}, \(\calB_{c T}(X_{r, x})\Omega = q(p_{c T}^6) X_{r, x}\Omega\). Splitting \(X_{r, x}\Omega\) orthogonally at energy threshold \(\varepsilon / T\) via \(P_{\varepsilon / T}\) and \(\Id - P_{\varepsilon / T}\) gives
\begin{equation*}
  \bigl\lVert \calB_{c T}(X_{r, x})\Omega \bigr\rVert^2
  = \bigl\lVert q(p_{c T}^6) P_{\varepsilon / T} X_{r, x}\Omega \bigr\rVert^2
    + \bigl\lVert q(p_{c T}^6)(\Id - P_{\varepsilon / T}) X_{r, x}\Omega \bigr\rVert^2.
\end{equation*}
On the low-energy piece, \(\abs{p_{c T}(E)}^{12} \le 9^6\) by~\eqref{eq:pulse-bounds}, while the triangle inequality,~\eqref{eq:V-bounds}, and \(r \le T\) yield
\begin{equation*}
  \norm{P_{\varepsilon / T} X_{r, x}\Omega}
  \le V_r \cdot C_0 (\varepsilon / T)^2
  \le 25 C_0 \varepsilon^2.
\end{equation*}
On the high-energy piece (\(E > \varepsilon / T\)), since \(s \le c T\),~\eqref{eq:pulse-bounds} implies \(\abs{p_{c T}(E)}^2 \le 9 \abs{p_s(E)}^2\) and hence \(\abs{p_{c T}(E)}^{12} \le 9^6 \abs{p_s(E)}^{12} \le (9^6 T / \varepsilon) L_s(E)\) (as \(2 E \ge \varepsilon / T\)). Combining Proposition~\ref{prop:window-expand} for \(D_{L_s}\), Lemma~\ref{lem:spectral-split} (\(L_s \le 9^6 M^2 W_T\)), and Proposition~\ref{prop:rapid-moments}(2) at \(k = 4\) (\(\calM_4(D_{L_s}) \le B_4 s = B_4 T / M\)) gives, uniformly in \(x \in \Z^2\),
\begin{equation}\label{eq:quiet-master}
  \bigl\lVert \calB_{c T}(X_{r, x})\Omega \bigr\rVert^2
  \le 9^6 (25 C_0 \varepsilon^2)^2
      + \frac{9^6}{\varepsilon}\left(
          82{,}944 \cdot 9^6 M^2 I(T) + \frac{22{,}000{,}000\, B_4}{\ell_0^2 M}
        \right).
\end{equation}
Given any target \(\eta_0 > 0\), choose \(\varepsilon > 0\) so the first term is at most \(\eta_0^2 / 3\), then fix \(M \ge \max(1, 1/c)\) so the last term is at most \(\eta_0^2 / 3\), and finally pass to a set in \(\mathcal{F}\) on which \(T_i \ge M\), \(\ell_0 T_i \le r_i \le T_i\), and the middle term (proportional to \(I(T_i)\)) is at most \(\eta_0^2 / 3\). Since~\eqref{eq:quiet-master} is independent of \(x\), this proves~\eqref{eq:plane-quiet}.
\end{proof}

Keeping \(M\) as an independent intermediate time-scale parameter before taking \(T \to \infty\) is crucial: at fixed \(M\), the fourth-moment remainder \(O(1/M)\) does not vanish with \(T\).

%% file: transfer.tex
\section{Plane-to-Cylinder Transfer on Movable Squares}\label{sec:transfer}

We now pass from a putative vanishing trace ratio \(I(L_i) \to 0\) along a cofinal selection of circumferences to uniform vanishing of the filtered square charges on the cylinders themselves. Because the plane and cylinder representations live in unrelated Hilbert spaces and we assume no uniform spectral identification on growing boxes, the transfer operates through a bounded measurement effect constructed from a unitary rotation, combined with the cylinder fourth-moment bound of Theorem~\ref{thm:density-transfer}(2).

\subsection{Uniform tail threshold from subsequence contiguity}\label{subsec:contiguity-tail}

Hypothesis~\textup{(H3)} states one-sided contiguity on arbitrary strictly increasing subsequences without specifying a rate. The next lemma converts this sequential condition into a uniform tail threshold for squared norms of contractions in cuttable squares.

\begin{lemma}[Uniform tail threshold for movable squares]\label{lem:contiguity-bridge}
Suppose a plane--cylinder system satisfies \textup{(H3)} with constant \(\delta > 0\). Then for every \(\varepsilon > 0\), there exists \(u > 0\) such that for all sufficiently large \(i \in \Nat\), every center \(x \in \Z^2\), every radius \(r \in \Nat\) with \(2 r + 1 \le \delta L_i\) and \(2 r < L_i\), and every \(X \in \calA_{x, r}\) with \(\norm{X} \le 1\),
\begin{equation}\label{eq:bridge}
  \norm{X \Omega}^2 \le u
  \implies
  \bigl\lVert \iota_{i, x, r}(X) \Omega_i \bigr\rVert^2 \le \varepsilon.
\end{equation}
\end{lemma}

\begin{proof}
First we establish the threshold for arbitrary self-adjoint effects \(E \in \calA_{x, r}\) satisfying \(0 \le \RePart\ip{v}{E v} \le \norm{v}^2\): for each \(\varepsilon > 0\) there exists \(u > 0\) such that eventually in \(i\), every allowed effect \(E\) with \(\RePart \omega(E) \le u\) satisfies \(\RePart \omega_{L_i}(\iota_{i, x, r}(E)) \le \varepsilon\). Indeed, if this failed for some \(\varepsilon > 0\), then for every \(n \in \Nat\) we could choose an index \(i_n \ge n\) and an allowed effect \(E_n\) at circumference \(L_{i_n}\) with \(\RePart \omega(E_n) \le (n + 1)^{-1}\) and \(\RePart \omega_{L_{i_n}}(\iota_{i_n, x_n, r_n}(E_n)) > \varepsilon\). Extracting a strictly increasing subsequence \(\sigma(k) = i_{\varphi(k)}\) yields \(\RePart \omega(E_{\varphi(k)}) \to 0\) while the cylinder expectations remain strictly above \(\varepsilon\), contradicting~\textup{(H3)}.

Now given \(X \in \calA_{x, r}\) with \(\norm{X} \le 1\), the element \(E = X^* X \in \calA_{x, r}\) is self-adjoint and satisfies \(\RePart \ip{v}{E v} = \norm{X v}^2 \in [0, \norm{v}^2]\) for all \(v \in \calH\). Since \(\iota_{i, x, r}\) is a \(*\)-homomorphism, \(\RePart \omega(E) = \norm{X \Omega}^2\) and \(\RePart \omega_{L_i}(\iota_{i, x, r}(E)) = \norm{\iota_{i, x, r}(X) \Omega_i}^2\), proving~\eqref{eq:bridge}.
\end{proof}

\subsection{Bounded unitary rotation test}\label{subsec:rotation-test}

For any self-adjoint operator \(X \in \calB(\calH)\) and real parameter \(t > 0\), define the bounded contraction
\begin{equation}\label{eq:meter-def}
  M_t(X) = \frac{1}{2}\bigl(\ee^{\ii t X} - \Id\bigr).
\end{equation}
Because \(\ee^{\ii t X}\) is unitary, \(\norm{M_t(X)} \le 1\). Whenever \(X\) belongs to a finite-dimensional local star subalgebra \(\calA_{x, r}\), we also have \(M_t(X) \in \calA_{x, r}\), and any unital \(*\)-homomorphism \(\iota\) satisfies \(\iota(M_t(X)) = M_t(\iota(X))\). Integrating the derivative \(\frac{\dd}{\dd s} \ee^{\ii s X} v = \ii \ee^{\ii s X} X v\) once and twice yields the elementary vector bounds
\begin{equation}\label{eq:rot-bounds}
  \norm{\ee^{\ii t X} v - v} \le t \norm{X v},
  \qquad
  t \norm{X v} \le \norm{\ee^{\ii t X} v - v} + t^2 \norm{X^2 v}
  \qquad (t \ge 0).
\end{equation}
Moreover, Duhamel comparison of \(\ee^{\ii s Y}\) and \(\ee^{\ii s X}\) for two self-adjoint operators gives \(\norm{\ee^{\ii t Y} - \ee^{\ii t X}} \le t \norm{Y - X}\).

\begin{lemma}[One-sided second-moment transfer]\label{lem:transfer-test}
Let \((\calH_1, \Omega_1)\) and \((\calH_2, \Omega_2)\) be two ground-state representations, let \(X, Y \in \calB(\calH_1)\) and \(B, D \in \calB(\calH_2)\) with \(X^* = X\), \(B^* = B\), \(D^* = D\), and let \(u, \varepsilon, t > 0\) and \(C_4 \ge 0\) satisfy \(C_4 t \le \varepsilon / 2\). Assume:
\begin{enumerate}
  \item \(\norm{Y \Omega_1} \le \sqrt{u} / t\) and \(\norm{Y - X} \le \sqrt{u} / t\);
  \item \(\norm{D - B} \le \varepsilon / 4\) and \(\norm{D^2 \Omega_2} \le C_4\);
  \item \(\norm{M_t(X) \Omega_1}^2 \le u \implies \norm{M_t(B) \Omega_2}^2 \le (\varepsilon t / 8)^2\).
\end{enumerate}
Then \(\norm{D \Omega_2} \le \varepsilon\).
\end{lemma}

\begin{proof}
By~\eqref{eq:rot-bounds} and assumption~(1),
\begin{equation*}
  \norm{M_t(X) \Omega_1}
  \le \frac{t}{2} \norm{X \Omega_1}
  \le \frac{t}{2}\bigl(\norm{Y \Omega_1} + \norm{Y - X}\bigr)
  \le \sqrt{u},
\end{equation*}
so assumption~(3) yields \(2 \norm{M_t(B) \Omega_2} \le \varepsilon t / 4\). Applying the second inequality of~\eqref{eq:rot-bounds} to \(D\) and comparing \(\ee^{\ii t D}\) with \(\ee^{\ii t B}\) via Duhamel gives
\begin{equation}\label{eq:meter-high}
  t \norm{D \Omega_2}
  \le 2 \norm{M_t(B) \Omega_2} + t \norm{D - B} + t^2 \norm{D^2 \Omega_2}
  \le \frac{\varepsilon t}{4} + \frac{\varepsilon t}{4} + C_4 t^2
  \le \varepsilon t.
\end{equation}
Dividing by \(t > 0\) yields \(\norm{D \Omega_2} \le \varepsilon\).
\end{proof}

Crucially, Lemma~\ref{lem:transfer-test} uses the fourth-moment bound \(\norm{D^2 \Omega_2} \le C_4\) only for the full (unlocalized) time-averaged operator \(D\) in the receiving cylinder representation, completely avoiding perturbative control of discontinuous spectral projections or fourth moments of localized approximants.

\subsection{Vanishing cylinder square fluctuations}\label{subsec:cylinder-quiet}

To control localization errors cleanly on growing squares, introduce for \(M \ge J\) and \(r \in \Nat\) the light-cone condition and residual error
\begin{equation}\label{eq:slow-residue}
  \bigl(v_R(M) + 1\bigr) t \le r,
  \qquad
  \mathcal{R}_R(M, r) = (4 R + 9)^2\, 2 M^2 \ee^{2 R} (r + 1)^3 \ee^{-r}.
\end{equation}
Whenever \(t \ge 0\) obeys \((v_R(M) + 1) t \le r\) and \(k \le 2 r\), we have \(t \le r + 1\), \(2(4 r + 2 R) + 1 \le (4 R + 9)(r + 1)\), and \(v_R(M) t - (4 r - (k + 2 R)) \le 2 R - r\), so Proposition~\ref{prop:localize} gives \(\mathcal{E}_{R, k, 4 r}(M, t) \le \mathcal{R}_R(M, r)\). Applying this termwise to each charge in the square window \(X_{r, x}\) of~\eqref{eq:panel-def} (using \(V_r \le 25 r^2 \le 25(r + 1)^2\)) yields, on both the plane and any cylinder with \(4(4 r + 2 R) < L\),
\begin{equation}\label{eq:panel-cut}
  \bigl\lVert \calB_s(X_{r, x}) - \calB_{s, 6}^{x, 4 r}(X_{r, x}) \bigr\rVert
  \le 25 (r + 1)^2 \mathcal{R}_R(J + \abs{\rho}, r)
  \qquad \bigl(0 \le 6 s \le r / (v_R(J + \abs{\rho}) + 1)\bigr).
\end{equation}

\begin{proposition}[Uniform vanishing on movable cylinder squares]\label{prop:detected-small}
Assume \textup{(H2)}, \textup{(H3)} (with constant \(\delta > 0\)), and~\eqref{eq:uniform}. Fix \(\ell_0 > 0\) and \(c > 0\). Let \(\mathcal{F}\) be a filter on \(\Nat\) refining the cofinite filter (\(\mathcal{F} \le \mathrm{atTop}\), for instance the image of the cofinite filter under a subsequence \(i_k \to \infty\)) along which integer radii \(r_i \to \infty\) satisfy eventually:
\begin{enumerate}
  \item \(\ell_0 L_i \le r_i \le L_i\);
  \item \(4(4 r_i + 2 R) < L_i\) and \(2(4 r_i + R) + 1 \le \delta L_i\);
  \item \(6 c L_i \le r_i / (v_R(J + \abs{\rho}) + 1)\);
  \item \(I(L_i) \to 0\) along \(\mathcal{F}\).
\end{enumerate}
Then, denoting by \(X_{r_i, x}^{(i)}\) the square window~\eqref{eq:panel-def} on cylinder \(L_i\),
\begin{equation}\label{eq:cylinder-quiet}
  \lim_{\mathcal{F}} \sup_{x \in \Z^2} \bigl\lVert \calB_{c L_i}\bigl(X_{r_i, x}^{(i)}\bigr)\Omega_i \bigr\rVert = 0.
\end{equation}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:density-transfer}(1) and Proposition~\ref{prop:plane-quiet}, the filtered plane square charges obey \(\sup_x \norm{\calB_{c L_i}(X_{r_i, x})\Omega} \to 0\) along \(\mathcal{F}\). Because \(V_{r_i} \le 25 r_i^2 \le 25 L_i^2\), Theorem~\ref{thm:density-transfer}(2) (with \(a_0 = 25\)) yields a single constant \(C_4 \ge 0\) such that eventually along \(\mathcal{F}\), every center \(x \in \Z^2\) obeys \(\norm{\calB_{c L_i}(X_{r_i, x}^{(i)})^2 \Omega_i} \le C_4\).

Fix any target \(\varepsilon > 0\). First choose \(t > 0\) so small that \(C_4 t \le \varepsilon / 2\). Next apply Lemma~\ref{lem:contiguity-bridge} with target probability \((\varepsilon t / 8)^2\) to obtain a threshold \(u > 0\) valid on a tail of circumferences. Since \(25 (r_i + 1)^2 \mathcal{R}_R(J + \abs{\rho}, r_i) \to 0\) exponentially as \(r_i \to \infty\), eventually along \(\mathcal{F}\) this localization error is at most \(\min(\sqrt{u} / t, \varepsilon / 4)\), while the plane fluctuation norm is at most \(\sqrt{u} / t\) uniformly in \(x\).

For each center \(x \in \Z^2\), put \(Y = \calB_{c L_i}(X_{r_i, x})\), \(X = \calB_{c L_i, 6}^{x, 4 r_i}(X_{r_i, x}) \in \calA_{x, 4 r_i + R}\), \(D = \calB_{c L_i}(X_{r_i, x}^{(i)})\), and \(B = \calB_{c L_i, 6}^{x, 4 r_i}(X_{r_i, x}^{(i)})\). Because \(\iota_{i, x, 4 r_i + R}\) commutes with finite-box evolution, six-fold averaging, and \(M_t\), we have \(M_t(X) \in \calA_{x, 4 r_i + R}\), \(\norm{M_t(X)} \le 1\), and \(\iota_{i, x, 4 r_i + R}(M_t(X)) = M_t(B)\). Moreover, hypothesis~(2) ensures \(B_{4 r_i + R}(x)\) is a cuttable square of side at most \(\delta L_i\). Applying Lemma~\ref{lem:transfer-test} yields \(\norm{D \Omega_i} \le \varepsilon\) for every \(x \in \Z^2\), establishing~\eqref{eq:cylinder-quiet}.
\end{proof}

%% file: obstruction.tex
\section{Two-Width Winding Obstruction}\label{sec:obstruction}

We now complete the proof of Theorem~\ref{thm:main}. On a cylinder of circumference \(L\), summing the movable square windows around the circle and across \(n\) consecutive columns yields the centered strip charge plus two identical boundary corrections. Localizing the boundary current and prefix produces a single self-adjoint correction \(B\) inside the first winding band that works simultaneously for every strip width \(n\). Exact \(2\pi\) phase factorization and the two-width inequality (Theorem~\ref{thm:two-widths}) then contradict~\textup{(H4)} whenever \(I(L_i)\) approaches zero, establishing a uniform positive lower bound along the circumference sequence; first-upcrossing interpolation finally fills the inter-circumference gaps.

\subsection{Exact circumferential averaging}\label{subsec:circum-avg}

Fix a cylinder system of circumference \(L > 0\) with wrap structure~\eqref{eq:wrap-cov}, a window radius \(r \ge 1\), and a strip width \(n \in \Nat\). Define the strip charge over columns \(1, \dots, n\) and the convolved window charge
\begin{equation}\label{eq:strip-blend}
  Q_n = \sum_{j = 1}^n N_j,
  \qquad
  A_n = \frac{1}{V_r} \sum_{j = 1}^n \sum_{y = 0}^{L - 1} X_{r, (j, y)},
\end{equation}
where \(X_{r, x}\) is the square window~\eqref{eq:panel-def}. Define also the signed column-charge prefix \(C_k\) and horizontal edge operator \(E_r\) by
\begin{equation}\label{eq:prefix-edge}
  C_k = \begin{cases}
    -\sum_{j = 1}^k N_j, & k \ge 0, \\
    \sum_{j = k + 1}^0 N_j, & k < 0,
  \end{cases}
  \qquad
  E_r = \frac{1}{V_r} \sum_{z \in B_{2 r}(0)} f_r(z)\, C_{z_1}.
\end{equation}

\begin{lemma}[Exact cylindrical winding identity]\label{lem:winding}
On any cylinder of circumference \(L > 0\) with wrap structure~\eqref{eq:wrap-cov},
\begin{equation}\label{eq:blend-eq}
  A_n = Q_n - \rho L n\,\Id + E_r - S_n(E_r)
  \qquad (\forall n \in \Nat,\; \forall r \ge 1).
\end{equation}
Moreover, if \(2 r + R\) is cuttable, \(T \ge 0\), \(\ell_0 L \le r\) (\(\ell_0 > 0\)), \(n \le a_1 L\) (\(a_1 \ge 0\)), and \(\sup_{x \in \Z^2} \norm{\calB_T(X_{r, x})\Omega_L} \le \varepsilon\), then
\begin{equation}\label{eq:winding-norm}
  \bigl\lVert \calB_T(A_n)\Omega_L \bigr\rVert \le \frac{a_1}{\ell_0^2}\,\varepsilon.
\end{equation}
\end{lemma}

\begin{proof}
For each fixed displacement \(z = (z_1, z_2) \in B_{2 r}(0)\), periodicity \(n_{(k, y + L)} = n_{(k, y)}\) makes \(y \mapsto y + z_2 \bmod L\) a bijection of \(\{0, \dots, L - 1\}\), so
\begin{equation*}
  \sum_{y = 0}^{L - 1} \bigl(n_{(j + z_1, y + z_2)} - \rho\,\Id\bigr)
  = N_{j + z_1} - \rho L\,\Id.
\end{equation*}
Summing \(N_{j + z_1}\) over \(j = 1, \dots, n\) shifts the interval \([1, n]\) by \(z_1\), giving the exact telescoping identity \(\sum_{j = 1}^n N_{j + z_1} = Q_n + C_{z_1} - S_n(C_{z_1})\). Weighting by \(f_r(z) / V_r\) and summing over \(z \in B_{2 r}(0)\) cancels \(\sum_z f_r(z) / V_r = 1\) and produces~\eqref{eq:blend-eq} with zero rounding error. Finally, applying the triangle inequality to the \(n L\) summands in~\eqref{eq:strip-blend} and using \(V_r \ge r^2 \ge \ell_0^2 L^2\) gives \(\norm{\calB_T(A_n)\Omega_L} \le (n L / V_r)\varepsilon \le (a_1 / \ell_0^2)\varepsilon\).
\end{proof}

\subsection{Separation-independent boundary correction}\label{subsec:boundary-corr}

Boundary corrections to the charge of a region also enter the local charge-fluctuation condition in the many-body charge-transport index construction~\cite{Bachmann2020}. Here we construct a single boundary correction \(B\) that works simultaneously for adjacent strip widths by differentiating \(\tau_t(Q_n)\) via the Heisenberg equation~\eqref{eq:heisenberg} and approximating the time-integrated edge current and prefix \(E_r\) inside the first winding band \(\calA_{\mathrm{band}}(0, b_0)\).

For \(j, k \in \Z\), define the column-to-column flux \(\Phi_{jk} = [\ii H_j, N_k]\) and the right-crossing cut current at column \(0\),
\begin{equation}\label{eq:cut-current}
  I_0 = \sum_{j \in I_R(0)} \sum_{\substack{k \in I_R(j) \\ k > 0}} \Phi_{jk}.
\end{equation}
Assume \(2 R < L\). For any anchor \((j, u)\) and site \((k, y)\), finite range together with the antipodal commutation endpoint in the wrap structure ensures \([h_{(j, u)}, n_{(k, y)}] = 0\) unless \(k \in I_R(j)\) and \(y\) lies within \(R\) of \(u\) modulo \(L\). Hence each \(\Phi_{jk}\) reduces to a sum of at most \(L(2 R + 1)\) local atoms \([\ii h_{(j, u)}, n_{(k, y)}] \in \calA_{(j, u), R}\) of norm at most \(2 J^2\), and termwise charge conservation gives \(\sum_{k \in I_R(j)} \Phi_{jk} = 0\). By~\eqref{eq:heisenberg}, \(\frac{\dd}{\dd t} \tau_t(N_k)|_{t = 0} = \sum_{j \in I_R(k)} \Phi_{jk}\). Summing over \(k = 1, \dots, n\) and writing \(\ind{1 \le k \le n} = \ind{k > 0} - \ind{k > n}\) (which holds for every \(n \in \Nat\), including \(n \le 2 R\) where the boundary collars overlap) cancels all terms with \(\abs{j} > R\) and \(\abs{j - n} > R\) by local conservation \(\sum_{k \in I_R(j)} \Phi_{jk} = 0\), leaving
\begin{equation}\label{eq:strip-deriv}
  \frac{\dd}{\dd t} \tau_t(Q_n) = \tau_t\bigl(I_0 - S_n(I_0)\bigr)
  \qquad (\forall t \in \R,\; \forall n \in \Nat).
\end{equation}
Whenever \(4 R < L\) (so \(2 R\) is cuttable, and in particular under the stronger geometric hypotheses of Proposition~\ref{prop:ends}), each radius-\(R\) atom \([\ii h_{(j, u)}, n_{(k, y)}] \in \calA_{(j, u), R}\) in \(I_0\) and each charge \(n_{(j, y)}\) in \(E_r\) has a norm-continuous Heisenberg orbit by~\eqref{eq:heisenberg}, so \(s \mapsto \tau_s(I_0)\) and \(t \mapsto \tau_t(E_r)\) are norm-continuous. Integrating~\eqref{eq:strip-deriv} from \(0\) to \(t\) in operator norm and substituting~\eqref{eq:blend-eq} therefore yields
\begin{equation}\label{eq:blend-time}
  \tau_t(A_n) = Q_n - \rho L n\,\Id + G(t) - S_n(G(t)),
  \qquad
  G(t) = \int_0^t \tau_s(I_0)\,\dd s + \tau_t(E_r),
\end{equation}
where the self-adjoint boundary trajectory \(G(t)\) is \emph{completely independent of \(n\)}.

\begin{proposition}[Single self-adjoint correction for all widths]\label{prop:ends}
Let \(2 R < L\), \(r \ge \max(1, R)\), \(b_0 \ge 6 r + R\), \(4(4 r + 2 R) < L\), \(T \ge 0\), and \(M = J + 2 J^2\). Suppose the light-cone bound \((v_R(M) + 1) \cdot 6 T \le r\) holds. Then there exists a single self-adjoint operator \(B \in \calA_{\mathrm{band}}(0, b_0)\) (independent of \(n\)) such that for every \(n \in \Nat\),
\begin{equation}\label{eq:ends-bound}
  \bigl\lVert \calB_T(A_n) - \bigl(Q_n - \rho L n\,\Id + B - S_n(B)\bigr) \bigr\rVert
  \le \mathcal{L}(L, R, r, M)
  := 2\bigl((2 R + 1)^3 + 2\bigr) L r\,\mathcal{R}_R(M, r),
\end{equation}
where \(\mathcal{R}_R(M, r)\) is given by~\eqref{eq:slow-residue}.
\end{proposition}

\begin{proof}
Each of the at most \((2 R + 1)^3 L\) local self-adjoint atoms \([\ii h_{(j, u)}, n_{(k, y)}]\) in \(I_0\) has anchor column \(\abs{j} \le R \le r\), radius at most \(R \le 2 r\), and norm at most \(2 J^2 \le M\). Evolving each atom locally by \(\tau_s^{(j, u), 4 r}\) stays inside \(\calA_{(j, u), 4 r + R} \subseteq \calA_{\mathrm{band}}(0, 6 r + R) \subseteq \calA_{\mathrm{band}}(0, b_0)\) and incurs norm error at most \(\mathcal{R}_R(M, r)\) uniformly for \(s \in [0, 6 T]\). Similarly, each charge \(n_{(j, y)}\) appearing in \(E_r\) has \(\abs{j} \le 2 r\), norm at most \(J \le M\), and at most \(2 r L\) charges enter each signed prefix \(C_{z_1}\); evolving each locally by \(\tau_s^{(j, y), 4 r}\) again stays inside \(\calA_{\mathrm{band}}(0, 6 r + R) \subseteq \calA_{\mathrm{band}}(0, b_0)\) with error at most \(\mathcal{R}_R(M, r)\) per site.

Let \(G_{\mathrm{loc}}(t) \in \calA_{\mathrm{band}}(0, b_0)\) be the resulting localized self-adjoint approximation to \(G(t)\). Because \(6 T \le r\) (as \(v_R(M) > 0\)), integrating the cut-current error over \([0, t] \subseteq [0, 6 T]\) yields
\begin{equation*}
  \norm{G(t) - G_{\mathrm{loc}}(t)}
  \le \bigl((2 R + 1)^3 L \cdot r + 2 r L\bigr) \mathcal{R}_R(M, r)
  = \bigl((2 R + 1)^3 + 2\bigr) L r\,\mathcal{R}_R(M, r)
\end{equation*}
for all \(t \in [0, 6 T]\). By \(y\)-periodicity, \(\calA_{\mathrm{band}}(0, b_0)\) is generated by a finite patch and is therefore finite-dimensional and norm-closed, so applying the six-fold average \(\beta_T^6\) to \(G_{\mathrm{loc}}\) defines a self-adjoint operator \(B = \beta_T^6(G_{\mathrm{loc}})(0) \in \calA_{\mathrm{band}}(0, b_0)\). Since \(S_n\) is an isometric \(*\)-automorphism commuting with \(\tau_t\) and hence with \(\beta_T^6\),~\eqref{eq:blend-time} gives
\begin{equation*}
  \calB_T(A_n) - \bigl(Q_n - \rho L n\,\Id + B - S_n(B)\bigr)
  = (\Id - S_n)\bigl(\beta_T^6(G - G_{\mathrm{loc}})(0)\bigr),
\end{equation*}
whose norm is at most \(2 \sup_{t \in [0, 6 T]} \norm{G(t) - G_{\mathrm{loc}}(t)} \le \mathcal{L}(L, R, r, M)\).
\end{proof}

\subsection{Noncommuting phase factorization}\label{subsec:factorization}

A delicate point in exponentiating \(Q_n + B - S_n(B)\) is that \(B \in \calA_{\mathrm{band}}(0, b_0)\) generally fails to commute with the half-band charge \(Q_{b_0} = \sum_{j = 1}^{b_0} N_j\), even though \(B\) commutes with the full band charge \(Q_{\mathrm{band}} = \sum_{j = -b_0}^{b_0} N_j\). The following lemma avoids assuming \([Q_{b_0}, B] = 0\) by shifting the bulk integer charge entirely outside the left band so that it encloses the whole translated band.

\begin{lemma}[Exact \(2\pi\) phase factorization]\label{lem:factorization}
Suppose \(2 R < L\), \(n > 2 b_0 + 2 R\), and \(B \in \calA_{\mathrm{band}}(0, b_0)\) is self-adjoint.
\begin{enumerate}
  \item Every operator \(Y \in \calA_{\mathrm{band}}(0, b_0)\) commutes with \(Q_{\mathrm{band}} = \sum_{j \in I_{b_0}(0)} N_j\).
  \item Defining \(X = Q_{b_0} + B \in \calA_{\mathrm{band}}(0, b_0)\) and the unitary \(U = \ee^{2\pi\ii X} \in \calA_{\mathrm{band}}(0, b_0)\), we have
  \begin{equation}\label{eq:factor-ends}
    \ee^{2\pi\ii (Q_n + B - S_n(B))} = U S_n(U)^*,
  \end{equation}
  and consequently, with \(z = \ee^{2\pi\ii \rho L}\),
  \begin{equation}\label{eq:twist-action}
    \bigl\lVert S_n(U)^*\Omega_L - z^n U^*\Omega_L \bigr\rVert
    \le 2\pi \bigl\lVert \bigl(Q_n - \rho L n\,\Id + B - S_n(B)\bigr)\Omega_L \bigr\rVert.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every generator \(n_{(k, y)}\) of \(\calA_{\mathrm{band}}(0, b_0)\) commutes with \(Q_{\mathrm{band}}\) because site charges commute. Every generator \(h_{(j, u)}\) of \(\calA_{\mathrm{band}}(0, b_0)\) has \(B_R((j, u)) \subseteq I_{b_0}(0) \times \Z\), so every column \(k \in I_R(j)\) lies in \(I_{b_0}(0)\); by periodicity, finite range, the antipodal endpoint, and termwise charge conservation, \([h_{(j, u)}, Q_{\mathrm{band}}] = [h_{(j, u)}, \sum_{x \in B_R((j, u))} n_x] = 0\). Commutation with \(Q_{\mathrm{band}}\) therefore holds on the entire generated \(*\)-subalgebra \(\calA_{\mathrm{band}}(0, b_0)\).

(2) Write the shifted bulk charge \(Q_{\mathrm{mid}} = \sum_{j = b_0 + 1}^{b_0 + n} N_j\). By column covariance \(S_n(Q_{b_0}) = \sum_{j = n + 1}^{n + b_0} N_j\), we have the exact algebraic rearrangement
\begin{equation}\label{eq:offset-split}
  Q_n + B - S_n(B) = Q_{\mathrm{mid}} + X - S_n(X).
\end{equation}
Because \(n > 2 b_0 + 2 R\), the column intervals \(I_{b_0}(0) = [-b_0, b_0]\) and \(I_{b_0}(n) = [n - b_0, n + b_0]\) are separated by more than \(2 R\), so \(\calA_{\mathrm{band}}(0, b_0)\) and \(\calA_{\mathrm{band}}(n, b_0)\) commute; in particular \([X, S_n(X)] = 0\). Moreover, \(Q_{\mathrm{mid}}\) is supported strictly in columns \(j > b_0\), which avoids the entire first band \(I_{b_0}(0)\) and therefore commutes with \(X\) (for any term \(h_w\) wholly inside \(\calA_{\mathrm{band}}(0, b_0)\), every site of \(B_R(w)\) has first coordinate \(\le b_0 < j\)). Simultaneously, \(Q_{\mathrm{mid}}\) includes every column \(j \in [n - b_0, n + b_0]\) because \(n - b_0 > b_0 + 2 R \ge b_0\), so applying part~(1) to the translated band gives \([Q_{\mathrm{mid}}, S_n(X)] = 0\). Since \(Q_{\mathrm{mid}}\) is a sum of commuting integer charges, \(\ee^{2\pi\ii Q_{\mathrm{mid}}} = \Id\). All three summands in~\eqref{eq:offset-split} commute pairwise, yielding
\begin{equation*}
  \ee^{2\pi\ii(Q_n + B - S_n(B))}
  = \ee^{2\pi\ii Q_{\mathrm{mid}}}\, \ee^{2\pi\ii X}\, \ee^{-2\pi\ii S_n(X)}
  = U S_n(U)^*,
\end{equation*}
where we used \(S_n(\ee^{2\pi\ii X}) = \ee^{2\pi\ii S_n(X)}\) and \(X^* = X\).

Finally, set \(H_n = Q_n - \rho L n\,\Id + B - S_n(B)\). Then \(H_n\) is self-adjoint and \(H_n + \rho L n\,\Id = Q_n + B - S_n(B)\), so \(\ee^{2\pi\ii H_n} \cdot z^n = U S_n(U)^*\). Multiplying on the left by \(U^*\) (which is isometric) and applying~\eqref{eq:rot-bounds} to \(\ee^{2\pi\ii H_n}\Omega_L - \Omega_L\) yields
\begin{equation*}
  \bigl\lVert S_n(U)^*\Omega_L - z^n U^*\Omega_L \bigr\rVert
  = \bigl\lVert U S_n(U)^*\Omega_L - z^n \Omega_L \bigr\rVert
  = \bigl\lVert \ee^{2\pi\ii H_n}\Omega_L - \Omega_L \bigr\rVert
  \le 2\pi \norm{H_n \Omega_L},
\end{equation*}
proving~\eqref{eq:twist-action}.
\end{proof}

\subsection{Two-width contradiction on the circumference sequence}\label{subsec:contradiction}

We first prove the abstract two-width inequality (Theorem~\ref{thm:two-widths}), which uses two consecutive strip widths \(m\) and \(m + 1\) to force the one-band expectation to vanish as both phase errors tend to zero, even when \(z^m = 1\).

\begin{proof}[Proof of Theorem~\ref{thm:two-widths}]
For any \(a \in \calH\) and \(k \in \Nat\) with \(\ip{\Omega}{a} = \ip{\Omega}{x}\), Cauchy--Schwarz and \(\norm{\Omega} = 1\) give
\begin{equation*}
  \abs{1 - z^k}\,\abs{\ip{\Omega}{x}}
  = \abs{\ip{\Omega}{a - z^k x}}
  \le \norm{a - z^k x}.
\end{equation*}
Applying this to \((a, k) = (y, m)\) and \((w, m + 1)\), subtracting the two complex numbers \((1 - z^{m + 1})\ip{\Omega}{x} - (1 - z^m)\ip{\Omega}{x} = z^m (1 - z)\ip{\Omega}{x}\), and using \(\abs{z^m(1 - z)} = \abs{1 - z} \ge \eta\) yields
\begin{equation*}
  \eta \abs{\ip{\Omega}{x}} \le \norm{y - z^m x} + \norm{w - z^{m + 1} x} = \eta b,
\end{equation*}
proving \(\abs{\ip{\Omega}{x}} \le b\). Next, since \(\norm{x} = 1\), Cauchy--Schwarz gives \(\abs{\ip{x}{y} - z^m} = \abs{\ip{x}{y - z^m x}} \le e\), while \(\abs{\ip{x}{\Omega}\ip{\Omega}{y}} = \abs{\ip{\Omega}{x}}^2 \le b^2\). By the reverse triangle inequality and \(\abs{z^m} = 1\),
\begin{equation*}
  \bigl\lvert \abs{\ip{x}{y} - \ip{x}{\Omega}\ip{\Omega}{y}} - 1 \bigr\rvert
  \le \abs{\ip{x}{y} - z^m} + \abs{\ip{x}{\Omega}\ip{\Omega}{y}}
  \le e + b^2. \qedhere
\end{equation*}
\end{proof}

\begin{theorem}[Cofinal trace lower bound]\label{thm:cofinal}
Under the full cylinder hypotheses \textup{(H1)--(H4)} of Definition~\ref{def:hypotheses}, there exists \(c_* > 0\) such that for all sufficiently large \(i \in \Nat\),
\begin{equation}\label{eq:cofinal}
  c_* \le L_i\,\tr F_{1/L_i}(0) = I(L_i).
\end{equation}
\end{theorem}

\begin{proof}
Suppose toward a contradiction that no such \(c_* > 0\) exists. Then for every \(k \in \Nat\) there exists \(i_k \ge k\) with \(0 \le I(L_{i_k}) < (k + 1)^{-1}\), defining a cofinal filter \(\mathcal{F}\) (the pushforward of the cofinite filter along \(k \mapsto i_k\)) along which \(I(L_i) \to 0\).

Let \(\eta > 0\) come from~\textup{(H1)}, \(\delta > 0\) from~\textup{(H3)}, and \(d > 0\), \(a > 4 d\) from~\textup{(H4)}. Because the \(\limsup\) in~\eqref{eq:H4} is strictly less than \(1\), there exists \(q < 1\) such that for all sufficiently large \(i\) (with \(2 R < L_i\), where Lemma~\ref{lem:factorization}(1) makes every unitary in \(\calA_{\mathrm{band}}^{(i)}(0, b_i)\) automatically neutral),
\begin{equation}\label{eq:q-tail}
  \bigl\lvert \omega_{L_i}\bigl(U S_{m_i}(U)^*\bigr) - \omega_{L_i}(U)\omega_{L_i}\bigl(S_{m_i}(U)^*\bigr) \bigr\rvert \le q
  \qquad \bigl(\forall U \in \calA_{\mathrm{band}}^{(i)}(0, b_i)\text{ unitary}\bigr).
\end{equation}
Choose common scale ratios (independent of \(i\)) with \(M_1 = J + \abs{\rho}\) and \(M_2 = J + 2 J^2\):
\begin{equation}\label{eq:scales-choice}
\begin{aligned}
  p_0 &= \frac{\min(1, d, \delta)}{200}, &
  r_i &= \lfloor 2 p_0 L_i \rfloor, &
  b_i &= \lfloor d L_i \rfloor, \\
  m_i &= \lfloor a L_i \rfloor, &
  c &= \frac{p_0}{6\bigl(v_R(M_1) + v_R(M_2) + 1\bigr)}.
\end{aligned}
\end{equation}
On a single tail of large indices \(i\), all geometric and light-cone inequalities hold simultaneously:
\begin{equation*}
  p_0 L_i \le r_i \le L_i, \quad
  R < r_i, \quad
  100 r_i \le \min(L_i, b_i, \delta L_i), \quad
  2 b_i + 2 R < m_i, \quad
  m_i + 1 \le (a + 1) L_i,
\end{equation*}
together with \(4(4 r_i + 2 R) < L_i\), \(2(4 r_i + R) + 1 \le \delta L_i\), \(6 r_i + R \le b_i\), and \((v_R(M_\alpha) + 1) \cdot 6 c L_i \le r_i\) for \(\alpha \in \{1, 2\}\).

Since \(q < 1\), pick \(\varepsilon > 0\) so small that
\begin{equation}\label{eq:eps-contradict}
  q + e_\varepsilon + \left(\frac{2 e_\varepsilon}{\eta}\right)^2 < 1,
  \qquad
  e_\varepsilon := 2\pi \left(\frac{a + 1}{p_0^2}\,\varepsilon + \varepsilon\right).
\end{equation}
By Proposition~\ref{prop:detected-small}, along \(\mathcal{F}\) we eventually have \(\sup_x \norm{\calB_{c L_i}(X_{r_i, x}^{(i)})\Omega_i} \le \varepsilon\). Also \(\mathcal{L}(L_i, R, r_i, M_2) \to 0\) exponentially along \(\mathcal{F}\) (since \(r_i \ge p_0 L_i\)), so eventually \(\mathcal{L}(L_i, R, r_i, M_2) < \varepsilon\).

Select an index \(i\) where the scale tail,~\eqref{eq:q-tail}, the cylinder square bound \(\le \varepsilon\), and \(\mathcal{L}(L_i, R, r_i, M_2) < \varepsilon\) hold simultaneously. Proposition~\ref{prop:ends} supplies a single self-adjoint \(B \in \calA_{\mathrm{band}}^{(i)}(0, b_i)\), and Lemma~\ref{lem:factorization}(2) constructs the unitary \(U = \ee^{2\pi\ii(Q_{b_i} + B)} \in \calA_{\mathrm{band}}^{(i)}(0, b_i)\). For both adjacent separations \(n = m_i\) and \(n = m_i + 1\), combining~\eqref{eq:winding-norm} (with \(a_1 = a + 1\), \(\ell_0 = p_0\)),~\eqref{eq:ends-bound}, and~\eqref{eq:twist-action} gives
\begin{equation*}
  \bigl\lVert S_n(U)^*\Omega_i - z_i^n U^*\Omega_i \bigr\rVert
  \le 2\pi\left(\frac{a + 1}{p_0^2}\,\varepsilon + \mathcal{L}(L_i, R, r_i, M_2)\right)
  \le e_\varepsilon,
\end{equation*}
where \(z_i = \ee^{2\pi\ii \rho L_i}\) satisfies \(\abs{1 - z_i} \ge \eta\) by~\textup{(H1)}. Apply Theorem~\ref{thm:two-widths} to \(\Omega = \Omega_i\), \(x = U^*\Omega_i\), \(y = S_{m_i}(U)^*\Omega_i\), and \(w = S_{m_i + 1}(U)^*\Omega_i\) (noting \(\ip{\Omega_i}{S_n(U)^*\Omega_i} = \omega_{L_i}(S_n(U)^*) = \omega_{L_i}(U^*) = \ip{\Omega_i}{U^*\Omega_i}\) by state covariance~\eqref{eq:wrap-cov}, \(\ip{x}{y} = \omega_{L_i}(U S_{m_i}(U)^*)\), and \(\ip{x}{\Omega_i} = \omega_{L_i}(U)\)). We obtain
\begin{equation*}
  1 \le \bigl\lvert \omega_{L_i}\bigl(U S_{m_i}(U)^*\bigr) - \omega_{L_i}(U)\omega_{L_i}\bigl(S_{m_i}(U)^*\bigr) \bigr\rvert
        + e_\varepsilon + \left(\frac{2 e_\varepsilon}{\eta}\right)^2
    \le q + e_\varepsilon + \left(\frac{2 e_\varepsilon}{\eta}\right)^2,
\end{equation*}
contradicting~\eqref{eq:eps-contradict}. Hence~\eqref{eq:cofinal} holds.
\end{proof}

\subsection{First-upcrossing interpolation across circumference gaps}\label{subsec:interpolation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) is given by Theorem~\ref{thm:uniform-kernel}. Combining Theorem~\ref{thm:density-transfer}(1) with Theorem~\ref{thm:upper} yields part~(2) (vanishing Drude weight \(D_u = 0\) in every direction) and linear upper bounds \(F_\nu(e_1) \le B(e_1)\nu\) and \(F_\nu(e_2) \le B(e_2)\nu\) for all \(\nu \in (0, 1]\), giving the upper bound in~\eqref{eq:trace-linear} with \(b' = B(e_1) + B(e_2)\).

For the lower bound in~\eqref{eq:trace-linear}, Theorem~\ref{thm:cofinal} yields \(c_* > 0\) and an index \(N \in \Nat\) such that \(I(L_i) \ge c_*\) for all \(i \ge N\). Let \(b \ge 1\) be the consecutive ratio bound~\eqref{eq:ratios}. Given any inverse frequency \(T > L_N\), because \(L_i \to \infty\), there is a \emph{least} index \(i \ge N\) with \(L_i \ge T\). Since \(L_N < T\), we have \(i > N\), so minimality gives \(L_{i - 1} < T\), and~\eqref{eq:ratios} gives
\begin{equation}\label{eq:upcrossing}
  L_{i - 1} < T \le L_i \le b L_{i - 1} < b T.
\end{equation}
Using frequency monotonicity~\eqref{eq:F-order} (\(F_{1/L_i}(e_j) \le F_{1/T}(e_j)\) because \(1/L_i \le 1/T\)) together with \(L_i \le b T\),
\begin{equation}\label{eq:interp-bound}
  c_* \le L_i \tr F_{1/L_i}(0) \le b T \tr F_{1/T}(0) = b I(T).
\end{equation}
Thus \(\tr F_\nu(0) \ge (c_* / b)\nu\) for every \(0 < \nu < L_N^{-1}\), proving part~(3) with \(a = c_* / b > 0\). Notice that~\eqref{eq:upcrossing} never requires the sequence \(\{L_i\}\) to be monotone.

Finally, for part~(4), if \(F_\nu(e_1) = F_\nu(e_2)\) for all \(\nu > 0\), then \(F_\nu(v) = \frac{1}{2}\tr F_\nu(0)\) for each \(v \in \{e_1, e_2\}\), so \((a / 2)\nu \le F_\nu(v) \le (b' / 2)\nu\) for all sufficiently small \(\nu > 0\). Dividing by \(\nu > 0\) and taking the extended-real lower and upper limits as \(\nu \downarrow 0\) establishes~\eqref{eq:axial-linear}.
\end{proof}

%% file: discussion.tex
\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} reverses the usual direction of rigorous two-dimensional Bose-metal analysis. Rather than assuming linear imaginary-frequency optical response and deducing constraints on spectral weights, structure factors, or low-temperature thermodynamics, we show that spacetime translation invariance of the plane density correlator (with constant mean density) together with four structural locality and filling properties on infinite cylinders are already sufficient to force both a vanishing Drude weight and a two-sided linear infrared response in the infinite plane.

\subsection{Physical interpretation}\label{subsec:physics-context}

In classical Lieb--Schultz--Mattis arguments~\cite{Lieb1961,Oshikawa2000,Hastings2004,Nachtergaele2007,Bachmann2021}, fractional filling per unit cell obstructs a unique gapped ground state, while flux insertion along a cylinder or torus probes whether low-lying states carry shifted momenta~\cite{Oshikawa2003,Yao2020}. In our theorem, the circumference \(L_i\) enters as an effective infrared frequency scale \(\nu_i = L_i^{-1}\): fractional filling per column~\textup{(H1)} ensures that the scalar winding phase \(z_i = \ee^{2\pi\ii \rho L_i}\) relating adjacent strip widths is uniformly separated from unity. On its own, however, fractional filling is compatible with a gapped topologically ordered insulator (where neutral winding unitaries carry long-range order along the cylinder), a symmetry-broken charge-density wave, or a superfluid with nonzero Drude weight \(D_u > 0\).

Each of the three remaining cylinder constraints plays a transparent physical role in separating a metallic imaginary-frequency response from these alternatives:
\begin{itemize}
  \item \emph{Low-energy density compression}~\textup{(H2)} quantifies how strongly the low-energy subspace below scale \(s\) suppresses single-site charge fluctuations, scaling as \(C s^2\) down to the finite-circumference scale \(s = L_i^{-1}\). In the plane alone (Theorem~\ref{thm:upper}), the resulting one-site vector bound \(\norm{P_s v_x} \le C_0 s^2\) together with spacetime translation invariance~\eqref{eq:uniform} of the plane density correlator already eliminates any nonzero Drude weight (\(D_u = 0\) in all directions) and enforces the linear upper bound \(F_\nu(u) \le B(u)\nu\). On cylinders, the two-sided compression bound additionally controls the fourth moment of arbitrary area-normalized density profiles after six-fold compact time filtering (Theorem~\ref{thm:density-transfer}(2)), supplying the uniform integrability needed to convert bounded rotation measurement bounds back into norm bounds.
  \item \emph{Movable-square contiguity}~\textup{(H3)} ensures that any localized charge fluctuation whose probability vanishes in the infinite plane on sub-circumference squares of side \(\le \delta L_i\) cannot suddenly acquire macroscopic weight on the cylinders. Because the square center \(x\) is allowed to move freely, summing over all centers around the cylinder circumference produces an exact interior cancellation without assuming rotational or circular translation invariance.
  \item \emph{Non-maximal winding-band correlations}~\textup{(H4)} excludes asymptotically perfect connected correlations (in modulus) between neutral unitary operators supported in winding bands of half-width \(\lfloor d L_i \rfloor\) (total width \(2\lfloor d L_i \rfloor + 1\)) and their translates by \(\lfloor a L_i \rfloor\) columns. Note that~\textup{(H4)} does not require correlations to decay to zero with distance; rather, along any cofinal circumference selection with \(L_i \tr F_{1/L_i}(0) \to 0\), Proposition~\ref{prop:ends} and Lemma~\ref{lem:factorization} construct neutral winding unitaries \(U_i\) whose translated action satisfies the two-width phase relation with vanishing errors, so Theorem~\ref{thm:two-widths} forces \(\abs{\omega_{L_i}(U_i)} \to 0\) and pushes the connected-correlation modulus with \(S_{m_i}(U_i)\) to \(1\), directly violating~\textup{(H4)}.
\end{itemize}

From a numerical and physical perspective, quantum Monte Carlo simulations provide finite-size access to the response at nonzero Matsubara frequencies~\cite{Wallin1994,Smakov2005}, although finite-size corrections require care in transport estimators~\cite{Mondaini2012}; imaginary-time density correlations likewise yield direct physical diagnostics~\cite{Dornheim2023}, whereas inverting noisy imaginary-time data to reconstruct real-frequency spectra remains an ill-posed inverse problem~\cite{Jarrell1996}. On the cylinder side, infinite-cylinder density-matrix renormalization group calculations have resolved distinct flux sectors in two-dimensional hard-core boson models~\cite{Cincio2013}, while the exciton Bose liquid and the \(d\)-wave correlated Bose liquid provide prominent theoretical proposals for correlated two-dimensional bosonic phases~\cite{Paramekanti2002,Motrunich2007}; whether microscopic realizations of such models satisfy~\textup{(H1)--(H4)} remains open. Notably, our proof requires neither a spectral gap, nor ground-state uniqueness, nor time-reversal symmetry, nor circular translation invariance, nor separate translation invariance of current--current correlators; even the equal-axes condition \(F_\nu(e_1) = F_\nu(e_2)\) in Theorem~\ref{thm:main}(4) is strictly weaker than full rotational isotropy.

\subsection{Role of individual hypotheses}\label{subsec:counterexamples}

The following elementary examples illustrate individual failure mechanisms behind the structural hypotheses; they do not establish logical independence of all four hypotheses, nor do they construct full infinite plane--cylinder realizations:
\begin{enumerate}
  \item \emph{Dropping fractional filling}~\textup{(H1)}: A unique gapped empty vacuum (\(\rho = 0\)) with a positive local excitation gap \(\Delta > 0\) has rank-one low-energy projection \(P_s v = \ip{\Omega}{v}\Omega\) for \(0 \le s < \Delta\) and \(v_x = n_x \Omega = 0\), giving trivial compression and \(F_\nu(u) = 0\) identically, while \(1 - \ee^{2\pi\ii \rho L_i} = 0\) violates~\textup{(H1)}.
  \item \emph{Dropping low-energy compression}~\textup{(H2)}: For binary charges \(n_x \in \{0, 1\}\) at half filling (\(\rho = 1/2\)) on odd circumferences \(L_i\) with vanishing Hamiltonian \(H = 0\) and a maximally mixed product state (realized via purification in a ground representation with \(K = 0\) and the normal calculus \(q(f) = f(0)\Id\)), \(P_s = \Id\) for every \(s \ge 0\), so \(\norm{P_s (n_x - 1/2) P_s} = 1/2\) fails~\eqref{eq:H2} at \(s = L_i^{-1}\); indeed the current vanishes identically and \(F_\nu(u) = 0\).
  \item \emph{Dropping the non-maximal correlation condition}~\textup{(H4)}: An equal-weight mixture of two orientation-ordered diagonal dimer configurations at half filling carries a neutral orientation-sign unitary \(U\) supported in a winding band with \(\omega_L(U) = 0\) and \(\abs{\omega_L(U S_m(U)^*)} = 1\) at arbitrary separation \(m\) (even when \(S_m\) flips the sign), violating~\textup{(H4)} while remaining insulating.
  \item \emph{Role of two-sided vs. one-sided compression}: Theorem~\ref{thm:upper} needs only the one-sided plane vector bound \(\norm{P_s v_x} \le C_0 s^2\) together with spacetime translation invariance~\eqref{eq:uniform} of the plane density correlator, whereas our proof of the cylinder fourth moment (Theorem~\ref{thm:density-transfer}(2)) genuinely uses the two-sided compression \(\norm{P_{L_i, s}(n_x^{(i)} - \rho) P_{L_i, s}} \le C s^2\) to control excited-to-excited matrix elements in the intermediate spectral shell expansion.
\end{enumerate}

\subsection{Open problems}\label{subsec:limitations}

Several fundamental questions lie strictly outside the scope of Theorem~\ref{thm:main} and remain open:
\begin{itemize}
  \item \emph{Model realization:} Theorem~\ref{thm:main} is a general implication from the plane density assumptions and~\textup{(H1)--(H4)} to metallic imaginary-frequency optical response. Deriving~\textup{(H2)--(H4)} from fractional filling alone is impossible in general (as the failure mechanisms above illustrate), and constructing a concrete interacting two-dimensional bosonic lattice Hamiltonian whose infinite-plane and infinite-cylinder ground representations satisfy~\textup{(H1)--(H4)} remains an open problem.
  \item \emph{Compressibility and static transverse stiffness:} Theorem~\ref{thm:main} constrains only the zero-momentum imaginary-frequency Peierls response \(F_\nu(u)\) (\(\nu > 0\)) and its \(\nu \downarrow 0\) limit. It makes no claim regarding nonvanishing thermodynamic compressibility \(\kappa = \partial \rho / \partial \mu\) or the static zero-frequency transverse (Meissner / superfluid) stiffness~\cite{Scalapino1993,Pollock1987}. Indeed, the Bose glass provides a standard example of a compressible insulating phase~\cite{Fisher1989}, underscoring the distinction between compressibility and dissipative conductivity.
  \item \emph{Limiting slope and real-frequency DC conductivity:} The two-sided linear envelope~\eqref{eq:trace-linear} allows bounded oscillations of \(\tr F_\nu(0) / \nu\) as \(\nu \downarrow 0\); neither existence of the limit \(\lim_{\nu \downarrow 0} F_\nu(u) / \nu\), nor pointwise real-frequency optical conductivity \(\sigma(\omega)\) as \(\omega \downarrow 0\), nor finite-temperature DC transport is asserted here.
\end{itemize}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

All seven theorems underlying Theorems~\ref{thm:main}--\ref{thm:two-widths} and Theorem~\ref{thm:cofinal} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} over Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{bm_cylinder_z} of the accompanying standalone Apache-2.0 repository \code{bm-cylinder-z-lean}, hosted at \url{https://github.com/takkyu2/bm-cylinder-z-lean} (commit \code{ad06b48}; archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25695899}). No external mathematical-physics theorem is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof. Three auxiliary modules (\code{CylinderZ/Cone.lean}, \code{CylinderZ/Dynamics.lean}, and the extended-real conversion in \code{CylinderZ/Interpolation.lean}), together with the operator, gauge, and two-axis \code{BM4} conventions in \code{Challenge.lean} / \code{CylinderZ/Statement.lean}, adapt conventions and propagation lemmas from the companion repositories \code{holsm-counting-lean} (\url{https://github.com/takkyu2/holsm-counting-lean}, Zenodo \url{https://doi.org/10.5281/zenodo.25667914}) and \code{master-pinch-lean} (\url{https://github.com/takkyu2/master-pinch-lean}, Zenodo \url{https://doi.org/10.5281/zenodo.25613878}), with no Lake package dependency and no circular use of optical-input theorems.

\subsection{Repository structure}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (473 physical lines, 20,118 bytes) imports only pinned \code{Mathlib}, shares its entire public definition preamble verbatim with the proof-side specification module \code{CylinderZ/Statement.lean}, and places one private specification postulate \code{private axiom spec_*} of exact target type at each of the seven named theorem slots listed in \code{comparator.json}. The proof entry point \code{Solution.lean} imports no part of \code{Challenge.lean} and proves all seven comparison targets across 92 project modules (\code{Solution.lean} and 91 modules under \code{CylinderZ/}; 94 Lean \code{module} files total including \code{Challenge.lean} and \code{Axioms.lean}, totaling 9,278 physical lines across the 94 Lean files, within 118 repository files and 515,153 bytes overall), with zero \code{sorry} placeholders and sole reliance on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance} maps all seven verified comparison targets in \code{Challenge.lean} / \code{Solution.lean} to the theorems in this manuscript and their proof files. Table~\ref{tab:defs-concordance} maps the principal mathematical definitions, hypotheses, and proof stages of Sections~\ref{sec:intro}--\ref{sec:obstruction} to their exact Lean declarations and all 91 proof modules under \code{CylinderZ/}.

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between all seven verified comparison targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{CylinderZ}) and the theorems in this manuscript.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Paper result & Verified Lean target (\code{CylinderZ.*}) & Proof file \\
\midrule
Thm.~\ref{thm:two-widths} & \code{two_widths} & \code{CylinderZ/Phase.lean} \\
Thm.~\ref{thm:uniform-kernel} & \code{uniform_kernel} & \code{Solution.lean} \\
Thm.~\ref{thm:density-transfer}(1) & \code{density_transfer} & \code{Solution.lean} \\
Thm.~\ref{thm:density-transfer}(2) & \code{filtered_fourth} & \code{CylinderZ/FourthSquare.lean} \\
Thm.~\ref{thm:upper} & \code{upper_from_density} & \code{Solution.lean} \\
Thm.~\ref{thm:cofinal} & \code{cofinal_trace} & \code{Solution.lean} \\
Thm.~\ref{thm:main} & \code{theorem_Z} & \code{Solution.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between principal mathematical definitions, hypotheses, and proof stages in Sections~\ref{sec:intro}--\ref{sec:obstruction} and their Lean declarations and modules in \code{Challenge.lean} / \code{CylinderZ/}.}
\label{tab:defs-concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Section & Mathematical concept or proof step & Lean declarations / modules \\
\midrule
Sec.~\ref{subsec:setup}--\ref{subsec:main} & Energy calculus, local lattice systems, cylinder wrap, plane--cylinder world, hypotheses \textup{(H1)--(H4)}, Kubo / Peierls responses, infrared criteria, compact time average & \code{Statement} (\code{Op}, \code{rot}, \code{bracket}, \code{Test}, \code{Energy}, \code{Site}, \code{Direction}, \code{distZ}, \code{cols}, \code{box}, \code{inside}, \code{patch}, \code{Sheet}, \code{Space}, \code{Sheet.Uniform}, \code{Sheet.Wrap}, \code{twist}, \code{World}, \code{Control}, \code{Window}, \code{World.Contiguous}, \code{World.coherence}, \code{Rules}, \code{ward}, \code{moment}, \code{Sheet.F}, \code{Sheet.kubo}, \code{Sheet.probe}, \code{Sheet.Longitudinal}, \code{Sheet.peierls}, \code{Sheet.UniformField}, \code{traceF}, \code{LinearBounds}, \code{BM3}, \code{BM4}, \code{EqualAxes}, \code{damp}, \code{roll}, \code{Energy.blur}) \\
Sec.~\ref{subsec:propagation} & Lattice geometry, finite-dimensional local algebra closure, Lieb--Robinson cone, unitary dynamics, Duhamel localization & \code{Geometry}, \code{SpecOps}, \code{Cone}, \code{Dynamics}, \code{Move}, \code{LocalCone}, \code{Localize} \\
Sec.~\ref{subsec:compact-filter}--\ref{subsec:fourth-transfer} & Borel calculus, truncated generators, compact filter \(p_T\), off-diagonal shell suppression, dyadic exhaustion, cylinder fourth moments, plane low-energy transfer & \code{Spectrum}, \code{Levels}, \code{Order}, \code{Time}, \code{Blur}, \code{Pulse}, \code{Link}, \code{Corners}, \code{Shells}, \code{Fourth}, \code{Match}, \code{Low}, \code{FourthPanel}, \code{FourthSquare} \\
Sec.~\ref{subsec:commutator-func}--\ref{subsec:rapid-moments} & Real-time commutator functional, resolvent and compact-filter expansions, rapid spatial decay and row-sum neutrality (both kernels), uniform \(T^{k-3}\) moments for \(L_T\) & \code{Signal}, \code{Resolvent}, \code{Lamp}, \code{Separation}, \code{BoxCharge}, \code{Decay}, \code{Radial}, \code{Envelope}, \code{Fence}, \code{Rows}, \code{DecayFilter}, \code{Near}, \code{Mass}, \code{Moments} \\
Sec.~\ref{subsec:ward}--\ref{subsec:peierls} & Energy-cutoff Ward identity, overlap bulk limit, longitudinal limit, spectral monotonicity; bilinear curvature test, interior cancellation, perimeter majorant & \code{Ward}, \code{Overlap}, \code{Harmonic}, \code{LongWave}, \code{Quadratic}, \code{Kubo}, \code{Comparison}; \code{Coupling}, \code{Entry}, \code{Curvature}, \code{Center}, \code{EntryBounds}, \code{Dominate}, \code{Majorant}, \code{Flat}, \code{Perimeter}, \code{Drive} \\
Sec.~\ref{subsec:upper-bound}--\ref{subsec:plane-quiet} & Spectral splitting bound, dyadic inverse-frequency halving recursion, discrete piecewise-quartic window, fourth-order autocorrelation remainder, vanishing plane square variance & \code{Weigh}, \code{Upper}; \code{Bump}, \code{Difference}, \code{Line}, \code{Sequence}, \code{Square}, \code{Expand}; \code{Panel}, \code{PanelEnergy}, \code{Variance}, \code{Quiet} \\
Sec.~\ref{sec:transfer} & Square localization error, uniform contiguity threshold, bounded unitary rotation test, plane-to-cylinder transfer & \code{Cut}, \code{Contiguity}, \code{Rotation}, \code{Transfer} \\
Sec.~\ref{subsec:circum-avg}--\ref{subsec:interpolation} & Exact circumferential averaging, column fluxes, separation-independent band correction, automatic neutrality, noncommuting \(2\pi\) factorization, two-width obstruction, scale alignment, first-upcrossing interpolation, axial conversion & \code{Circle}, \code{Blend}, \code{Winding}, \code{Band}, \code{Column}, \code{Strip}, \code{Accum}, \code{ChargeTime}, \code{BandTime}, \code{Collar}, \code{Ends}, \code{Neutral}, \code{Offset}, \code{Factor}, \code{Twist}, \code{Phase}, \code{Obstruction}, \code{BandLimit}, \code{Scales}, \code{Contradiction}, \code{Interpolation}, \code{Optics} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Mechanical verification record}\label{subsec:verif-record}

Full single-pass mechanical verification was executed on an \code{x86_64} Linux host on 2026-12-27 UTC from a clean project build directory after restoring the pinned Mathlib~v4.36.0 cache via \code{scripts/verify.sh} with two parallel workers (outputs preserved in \code{docs/verification/verification.log} and \code{docs/verification/build.log}):
\begin{enumerate}
  \item \emph{Clean build and static audit:} All 93 project modules (\code{Solution}, \code{Challenge}, and 91 modules under \code{CylinderZ/}) compiled in 270.15~s (18,437 Lake jobs) with zero errors and zero warnings; static source and dependency audits confirmed all 94 \code{module} files, exact preamble agreement between \code{Challenge.lean} and \code{CylinderZ/Statement.lean}, 7 matched comparison slots, zero forbidden primitives, and 9 clean pinned dependencies.
  \item \emph{Axiom audit:} \code{Axioms.lean} checked {\ttfamily\#check} on all 7 comparison targets and {\ttfamily\#print axioms} on 48 declarations (1.87~s), reporting exclusively \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay:} The comparison wrapper \code{scripts/compare.sh} verified that \code{comparator.json} omits \code{external_kernels}, enabled \texttt{con-ron -\/-jobs=2 -\/-verified} (release \code{v4.37.0-rc2}) via a temporary configuration file, and ran \code{lake comparator}~\cite{LeanReference} inside Linux \code{bubblewrap} namespaces (132.65~s total, peak sampled tree RSS 6.88~GiB). Both \code{con-ron} (58,117 exported declarations; 10.01~s sampled first-to-last observation span) and Lean's default kernel (73.05~s sampled first-to-last observation span) accepted the solution (\code{Your solution is okay!}). Total single-pass wall time was 405~s (6~min 45~s).
  \item \emph{Independent rational stress tests:} \code{scripts/finite.py} (Python standard library only, exact integer and rational arithmetic, zero floating point or randomness) checked 243 two-site one-particle dimer Peierls/Ward identities, 3 noncommuting half-band \(2\pi\) rotation factorizations via spectral polynomials, 281 discrete window autocorrelation remainders across 5 radii, 10 horizontal winding-coefficient identities, odd-circumference phase checks for \(L = 3, 5, \dots, 49\), and separate elementary vacuum, mixed-charge, and shared-sign checks in 0.11~s.
\end{enumerate}

Packaging the standalone repository updated English documentation and Palomar v0.4 metadata, added the preflight workflow \code{.github/workflows/palomar-preflight.yml} and offline manifest checker \code{scripts/check.py}, updated two script comment headers (\code{scripts/audit.py} and \code{scripts/verify.sh}), and performed comment-only cleanup in 15 Lean files (removing private monorepo commit hashes and internal note numbers), while leaving every non-comment Lean token across all 94 files byte-for-byte identical to the verified build (non-comment Lean SHA-256 \code{14beb164...}, current Lean SHA-256 \code{d42197df...}, 110-input manifest SHA-256 \code{7fc48d07...}), checked offline via \texttt{python3 -B scripts/check.py -\/-manifest} alongside the \code{PalomarSubmission} static checks recorded in \code{docs/verification/registry.log}. Local mechanical verification constitutes self-assessment rather than hosted registry execution or independent peer review; the English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

%% file: main.bbl
\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0.16\baselineskip}
\interlinepenalty=10000

\bibitem{Lieb1961}
E.~Lieb, T.~Schultz and D.~Mattis,
\emph{Two soluble models of an antiferromagnetic chain}.
Annals of Physics \textbf{16}, 407--466 (1961).
\href{https://doi.org/10.1016/0003-4916(61)90115-4}{doi:10.1016/0003-4916(61)90115-4}.

\bibitem{Oshikawa2000}
M.~Oshikawa,
\emph{Commensurability, excitation gap, and topology in quantum many-particle systems on a periodic lattice}.
Physical Review Letters \textbf{84}, 1535--1538 (2000).
\href{https://doi.org/10.1103/PhysRevLett.84.1535}{doi:10.1103/PhysRevLett.84.1535}.

\bibitem{Hastings2004}
M.~B.~Hastings,
\emph{Lieb--Schultz--Mattis in higher dimensions}.
Physical Review B \textbf{69}, 104431 (2004).
\href{https://doi.org/10.1103/PhysRevB.69.104431}{doi:10.1103/PhysRevB.69.104431}.

\bibitem{Nachtergaele2007}
B.~Nachtergaele and R.~Sims,
\emph{A multi-dimensional Lieb--Schultz--Mattis theorem}.
Communications in Mathematical Physics \textbf{276}, 437--472 (2007).
\href{https://doi.org/10.1007/s00220-007-0342-z}{doi:10.1007/s00220-007-0342-z}.

\bibitem{Fisher1990}
M.~P.~A.~Fisher, G.~Grinstein and S.~M.~Girvin,
\emph{Presence of quantum diffusion in two dimensions: Universal resistance at the superconductor--insulator transition}.
Physical Review Letters \textbf{64}, 587--590 (1990).
\href{https://doi.org/10.1103/PhysRevLett.64.587}{doi:10.1103/PhysRevLett.64.587}.

\bibitem{Cha1991}
M.-C.~Cha, M.~P.~A.~Fisher, S.~M.~Girvin, M.~Wallin and A.~P.~Young,
\emph{Universal conductivity of two-dimensional films at the superconductor-insulator transition}.
Physical Review B \textbf{44}, 6883--6902 (1991).
\href{https://doi.org/10.1103/PhysRevB.44.6883}{doi:10.1103/PhysRevB.44.6883}.

\bibitem{Das1999}
D.~Das and S.~Doniach,
\emph{Existence of a Bose metal at \(T = 0\)}.
Physical Review B \textbf{60}, 1261--1275 (1999).
\href{https://doi.org/10.1103/PhysRevB.60.1261}{doi:10.1103/PhysRevB.60.1261}.

\bibitem{Phillips2003}
P.~Phillips and D.~Dalidovich,
\emph{The elusive Bose metal}.
Science \textbf{302}, 243--247 (2003).
\href{https://doi.org/10.1126/science.1088253}{doi:10.1126/science.1088253}.

\bibitem{Ephron1996}
D.~Ephron, A.~Yazdani, A.~Kapitulnik and M.~R.~Beasley,
\emph{Observation of quantum dissipation in the vortex state of a highly disordered superconducting thin film}.
Physical Review Letters \textbf{76}, 1529--1532 (1996).
\href{https://doi.org/10.1103/PhysRevLett.76.1529}{doi:10.1103/PhysRevLett.76.1529}.

\bibitem{Kapitulnik2019}
A.~Kapitulnik, S.~A.~Kivelson and B.~Spivak,
\emph{Colloquium: Anomalous metals: Failed superconductors}.
Reviews of Modern Physics \textbf{91}, 011002 (2019).
\href{https://doi.org/10.1103/RevModPhys.91.011002}{doi:10.1103/RevModPhys.91.011002}.

\bibitem{Kohn1964}
W.~Kohn,
\emph{Theory of the insulating state}.
Physical Review \textbf{133}, A171--A181 (1964).
\href{https://doi.org/10.1103/PhysRev.133.A171}{doi:10.1103/PhysRev.133.A171}.

\bibitem{Scalapino1993}
D.~J.~Scalapino, S.~R.~White and S.~Zhang,
\emph{Insulator, metal, or superconductor: The criteria}.
Physical Review B \textbf{47}, 7995--8007 (1993).
\href{https://doi.org/10.1103/PhysRevB.47.7995}{doi:10.1103/PhysRevB.47.7995}.

\bibitem{Wallin1994}
M.~Wallin, E.~S.~S{\o}rensen, S.~M.~Girvin and A.~P.~Young,
\emph{Superconductor-insulator transition in two-dimensional dirty boson systems}.
Physical Review B \textbf{49}, 12115--12139 (1994).
\href{https://doi.org/10.1103/PhysRevB.49.12115}{doi:10.1103/PhysRevB.49.12115}.

\bibitem{Hastings2005}
M.~B.~Hastings,
\emph{Sufficient conditions for topological order in insulators}.
Europhysics Letters \textbf{70}, 824--830 (2005).
\href{https://doi.org/10.1209/epl/i2005-10046-x}{doi:10.1209/epl/i2005-10046-x}.

\bibitem{Oshikawa2003}
M.~Oshikawa,
\emph{Insulator, conductor, and commensurability: A topological approach}.
Physical Review Letters \textbf{90}, 236401 (2003).
\href{https://doi.org/10.1103/PhysRevLett.90.236401}{doi:10.1103/PhysRevLett.90.236401}.
Erratum: Physical Review Letters \textbf{91}, 109901 (2003).
\href{https://doi.org/10.1103/PhysRevLett.91.109901}{doi:10.1103/PhysRevLett.91.109901}.

\bibitem{Cincio2013}
L.~Cincio and G.~Vidal,
\emph{Characterizing topological order by studying the ground states on an infinite cylinder}.
Physical Review Letters \textbf{110}, 067208 (2013).
\href{https://doi.org/10.1103/PhysRevLett.110.067208}{doi:10.1103/PhysRevLett.110.067208}.

\bibitem{Kubo1957}
R.~Kubo,
\emph{Statistical-mechanical theory of irreversible processes. I. General theory and simple applications to magnetic and conduction problems}.
Journal of the Physical Society of Japan \textbf{12}, 570--586 (1957).
\href{https://doi.org/10.1143/JPSJ.12.570}{doi:10.1143/JPSJ.12.570}.

\bibitem{ShastrySutherland1990}
B.~S.~Shastry and B.~Sutherland,
\emph{Twisted boundary conditions and effective mass in Heisenberg-Ising and Hubbard rings}.
Physical Review Letters \textbf{65}, 243--246 (1990).
\href{https://doi.org/10.1103/PhysRevLett.65.243}{doi:10.1103/PhysRevLett.65.243}.

\bibitem{WatanabeOshikawa2020}
H.~Watanabe and M.~Oshikawa,
\emph{Generalized \(f\)-sum rules and Kohn formulas on nonlinear conductivities}.
Physical Review B \textbf{102}, 165137 (2020).
\href{https://doi.org/10.1103/PhysRevB.102.165137}{doi:10.1103/PhysRevB.102.165137}.

\bibitem{HastingsWen2005}
M.~B.~Hastings and X.-G.~Wen,
\emph{Quasiadiabatic continuation of quantum states: The stability of topological ground-state degeneracy and emergent gauge invariance}.
Physical Review B \textbf{72}, 045141 (2005).
\href{https://doi.org/10.1103/PhysRevB.72.045141}{doi:10.1103/PhysRevB.72.045141}.

\bibitem{Bachmann2012}
S.~Bachmann, S.~Michalakis, B.~Nachtergaele and R.~Sims,
\emph{Automorphic equivalence within gapped phases of quantum lattice systems}.
Communications in Mathematical Physics \textbf{309}, 835--871 (2012).
\href{https://doi.org/10.1007/s00220-011-1380-0}{doi:10.1007/s00220-011-1380-0}.

\bibitem{Lieb1972}
E.~H.~Lieb and D.~W.~Robinson,
\emph{The finite group velocity of quantum spin systems}.
Communications in Mathematical Physics \textbf{28}, 251--257 (1972).
\href{https://doi.org/10.1007/BF01645779}{doi:10.1007/BF01645779}.

\bibitem{NachtergaeleSims2006}
B.~Nachtergaele and R.~Sims,
\emph{Lieb--Robinson bounds and the exponential clustering theorem}.
Communications in Mathematical Physics \textbf{265}, 119--130 (2006).
\href{https://doi.org/10.1007/s00220-006-1556-1}{doi:10.1007/s00220-006-1556-1}.

\bibitem{Nachtergaele2018}
B.~Nachtergaele, R.~Sims and A.~Young,
\emph{Lieb--Robinson bounds, the spectral flow, and stability of the spectral gap for lattice fermion systems}.
Contemporary Mathematics \textbf{717}, 93--115 (2018).
\href{https://doi.org/10.1090/conm/717/14443}{doi:10.1090/conm/717/14443}.

\bibitem{Bachmann2020}
S.~Bachmann, A.~Bols, W.~De Roeck and M.~Fraas,
\emph{A many-body index for quantum charge transport}.
Communications in Mathematical Physics \textbf{375}, 1249--1272 (2020).
\href{https://doi.org/10.1007/s00220-019-03537-x}{doi:10.1007/s00220-019-03537-x}.

\bibitem{Bachmann2021}
S.~Bachmann, A.~Bols, W.~De Roeck and M.~Fraas,
\emph{Rational indices for quantum ground state sectors}.
Journal of Mathematical Physics \textbf{62}, 011901 (2021).
\href{https://doi.org/10.1063/5.0021511}{doi:10.1063/5.0021511}.

\bibitem{Yao2020}
Y.~Yao and M.~Oshikawa,
\emph{Generalized boundary condition applied to Lieb--Schultz--Mattis-type ingappabilities and many-body Chern numbers}.
Physical Review X \textbf{10}, 031008 (2020).
\href{https://doi.org/10.1103/PhysRevX.10.031008}{doi:10.1103/PhysRevX.10.031008}.

\bibitem{Smakov2005}
J.~\v{S}makov and E.~S{\o}rensen,
\emph{Universal scaling of the conductivity at the superfluid--insulator phase transition}.
Physical Review Letters \textbf{95}, 180603 (2005).
\href{https://doi.org/10.1103/PhysRevLett.95.180603}{doi:10.1103/PhysRevLett.95.180603}.

\bibitem{Mondaini2012}
R.~Mondaini, K.~Bouadim, T.~Paiva and R.~R.~dos Santos,
\emph{Finite-size effects in transport data from quantum Monte Carlo simulations}.
Physical Review B \textbf{85}, 125127 (2012).
\href{https://doi.org/10.1103/PhysRevB.85.125127}{doi:10.1103/PhysRevB.85.125127}.

\bibitem{Dornheim2023}
T.~Dornheim, Z.~A.~Moldabekov, P.~Tolias, M.~B\"ohme and J.~Vorberger,
\emph{Physical insights from imaginary-time density--density correlation functions}.
Matter and Radiation at Extremes \textbf{8}, 056601 (2023).
\href{https://doi.org/10.1063/5.0149638}{doi:10.1063/5.0149638}.

\bibitem{Jarrell1996}
M.~Jarrell and J.~E.~Gubernatis,
\emph{Bayesian inference and the analytic continuation of imaginary-time quantum Monte Carlo data}.
Physics Reports \textbf{269}, 133--195 (1996).
\href{https://doi.org/10.1016/0370-1573(95)00074-7}{doi:10.1016/0370-1573(95)00074-7}.

\bibitem{Paramekanti2002}
A.~Paramekanti, L.~Balents and M.~P.~A.~Fisher,
\emph{Ring exchange, the exciton Bose liquid, and bosonization in two dimensions}.
Physical Review B \textbf{66}, 054526 (2002).
\href{https://doi.org/10.1103/PhysRevB.66.054526}{doi:10.1103/PhysRevB.66.054526}.

\bibitem{Motrunich2007}
O.~I.~Motrunich and M.~P.~A.~Fisher,
\emph{\(d\)-wave correlated critical Bose liquids in two dimensions}.
Physical Review B \textbf{75}, 235116 (2007).
\href{https://doi.org/10.1103/PhysRevB.75.235116}{doi:10.1103/PhysRevB.75.235116}.

\bibitem{Pollock1987}
E.~L.~Pollock and D.~M.~Ceperley,
\emph{Path-integral computation of superfluid densities}.
Physical Review B \textbf{36}, 8343--8352 (1987).
\href{https://doi.org/10.1103/PhysRevB.36.8343}{doi:10.1103/PhysRevB.36.8343}.

\bibitem{Fisher1989}
M.~P.~A.~Fisher, P.~B.~Weichman, G.~Grinstein and D.~S.~Fisher,
\emph{Boson localization and the superfluid-insulator transition}.
Physical Review B \textbf{40}, 546--570 (1989).
\href{https://doi.org/10.1103/PhysRevB.40.546}{doi:10.1103/PhysRevB.40.546}.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{LeanReference}
The Lean Developers,
\emph{The Lean Language Reference}, version 4.36.0 (2026),
\href{https://lean-lang.org/doc/reference/4.36.0/External-Kernels/}{Chapter~27, External Kernels}, and
\href{https://lean-lang.org/doc/reference/4.36.0/ValidatingProofs/}{Validating a Lean Proof}.

\end{thebibliography}
